\documentclass[a4paper,11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,pdfencoding=auto,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Target subspaces and operational rates for three Gaussian sensors},
  pdfauthor={Haibo Lu},pdfsubject={Distributed computation from one Gaussian sample}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\PP}{\mathbf P}
\newcommand{\cX}{\mathcal X}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cS}{\mathcal S}
\newcommand{\cH}{\mathcal H}
\newcommand{\cD}{\mathcal D}

\newcommand{\seq}{\mathrm{seq}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\inn}{\mathrm{in}}

\newcommand{\one}{\mathbf 1}
\newcommand{\mi}{\mathsf I}
\newcommand{\HH}{\mathsf H}
\newcommand{\diffh}{\mathsf h}
\newcommand{\KL}{\mathsf D}
\newcommand{\ind}{\mathbf 1}

\newcommand{\pa}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\partp}[1]{\par\noindent\textup{(#1)}\enspace}
\newcommand{\sm}{\smallsetminus}
\newcommand{\eps}{\varepsilon}
\newcommand{\equalc}{\mathrel{\doteq}}
\newcommand{\loe}{\mathrel{\lesssim}}
\newcommand{\goe}{\mathrel{\gtrsim}}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\diag}{diag}

\title[Three Gaussian sensors]{Target subspaces and operational rates for three Gaussian sensors}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}
\begin{abstract}
We study separate prefix descriptions of one draw of three jointly
Gaussian vectors for estimating a linear target. We prove ten
inequalities for expected lengths normalized by the logarithm of
inverse root mean squared error. The region is strictly smaller
than this outer polyhedron if and only if a rational coefficient
other than zero or one occurs on more than half of a target quotient.
Even then we determine the attainable part of every proper face
of the polyhedron. General interior membership remains open.
We characterize when the known inner bound is exact for almost
sure accuracy. The same test holds for mean squared error when
the target map has rank or nullity at most eight. In higher
dimensions two targets on the same observations can have identical
polyhedral bounds yet differ in whether the inner bound is exact
for mean squared error.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
How much must each of three sensors transmit if a decoder needs
one linear function of their readings? Consider the single-sample
Gaussian problem of \cite[Definition~2.1]{Lu}. The readings can
satisfy arbitrary real linear relations. Each sensor sees only
its own vector and sends one binary prefix word. The terminals
can use independent private randomness. At root mean squared
error $2^{-b}$ we seek all triples $a$ for which the three
expected lengths are at most $a_i b+o(b)$ for every sufficiently
large $b$.

A cut bound gives the decoder all readings outside a subset
of sensors. The remaining variation of the target has a dimension,
and that dimension is a lower bound on the sum of the corresponding
$a_i$. Inside the polyhedron given by the seven cuts, the
eight-weight program of \cite[Definition~2.3 and Theorem~2.4]{Lu}
gives an achievable polyhedron. The converse there decides
attainability at every coordinatewise minimal cut point and
whenever one budget is zero or at least the dimension of its
reading. It also leads to a test for sharpness of the cuts
at prescribed prices \cite[Corollary~2.5]{Lu}. Elsewhere the
program can exclude attainable points \cite[Section~3.3]{Lu}.

Which points on a cut face are attainable if some budgets can
still be reduced? We answer this question by giving a second
outer polyhedron. The test in \cite[Proposition~B.1]{Lu} uses
one common auxiliary weight for ten price directions. The same
test appears in the unpublished manuscript
\cite[Corollary~9.10]{Singular}. We eliminate that weight and obtain
explicit bounds in the three budget coordinates. In the same
ten directions we prove bounds for all policies. Only the
total-length bound can differ. We determine exactly when the
new outer polyhedron is the operational region and, in every
case, which points of its boundary and of the cut boundary are
attainable. The answers also hold along subsequences of precisions.

\subsection{Two examples and the general test}
For an example with a gap above cuts, take four independent
standard Gaussians $x,y,z,w$ with readings and target
\[
                (x,y),\quad(z,w),\quad(x+z,y+w),
                \qquad x+w .
\]
Nonnegativity and the pair cuts $a_i+a_j\ge1$ give a minimum
total of $3/2$. The exact region adds $a_1+a_2+a_3\ge2$.
This example already follows from \cite[Theorem~2.4 and
Proposition~2.6]{Lu}. Indeed the changes $(t,-t,0,0)$ and
$(0,0,t,-t)$ in $(x,y,z,w)$ vanish at sensors 2 and 1,
respectively. They give the same third reading and opposite
targets $t,-t$, so \cite[(2.12) and (2.14)]{Lu} give the
total bound. Each pair can supply two scalars whose sum is
$x+w$, namely $(x,w)$, $(x-y,y+w)$ or $(w-z,x+z)$ for
pairs $12,13,23$. Quantizing them gives the permutations of
$(1,1,0)$. By the zero-budget converse these belong to the
earlier achievable polyhedron. Their convex hull and all larger
budgets fill the stated region, since $\sum_i\min(a_i,1)\ge2$
under the pair and total bounds.

For comparison consider independent standard real $X,Y$ with
readings $X,Y,X+Y$ and target $X+3Y$. The same pair cuts give
our outer polyhedron, and adding the total bound two gives
the earlier achievable polyhedron. Figure~\ref{fig:slice}
shows a section. The base-$13$ construction of
\cite[Section~3.3]{Lu} gives a point strictly between the two
boundaries. We exclude every point
on a pair face that fails the inner total bound, even if one
could reduce another budget without violating any cut. At
unit prices Proposition~\ref{prop:three} gives a lower bound
$5/3$, compared with $21/13$ from \cite[Proposition~3.2]{Lu}.
The exact scalar optimum remains open.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=8cm,y=6.4cm,>=Stealth]
 \definecolor{inkblue}{RGB}{17,81,159}
 \definecolor{deeporange}{RGB}{173,68,9}
 \definecolor{sea}{RGB}{0,104,84}
 \fill[blue!6] (0,1) -- (1,.5) -- (1.17,.5) -- (1.17,1.08) -- (0,1.08) -- cycle;
 \fill[orange!10] (0,1) -- (1,.5) -- (.5,.5) -- cycle;
 \draw[->] (0,.37) -- (1.21,.37) node[right] {$t$};
 \draw[->] (0,.37) -- (0,1.13) node[above] {$u$};
 \foreach \x/\lab in {0/0,.5/{\frac12},1/1}
   \draw (\x,.38)--(\x,.36) node[below] {$\lab$};
 \foreach \y/\lab in {.5/{\frac12},1/1}
   \draw (.009,\y)--(-.009,\y) node[left] {$\lab$};
 \draw[deeporange,thick] (0,1) -- (.5,.5) -- (1.17,.5);
 \draw[inkblue,thick] (0,1) -- (1,.5);
 \draw[inkblue,thick,dashed] (1,.5) -- (1.17,.5);
 \draw[black!70,dashed] ({1/3},{2/3}) -- ({2/3},.5);
 \node[inkblue] at (.73,.92) {Inner region};
 \node[deeporange,anchor=east] at (.321,.60) {Outer bound};
 \draw[deeporange,->] (.323,.604) -- (.368,.629);
 \node[anchor=east] at (.38,.463) {$t+2u=5/3$};
 \draw[->] (.39,.473) -- (.53,.564);
 \coordinate (P) at ({1-ln(4)/ln(13)},{1-ln(2)/ln(13)});
 \fill[sea] (P) circle (2.1pt) node[left] {$P$};
 \draw[black,very thick] (.74,.4875)--(.76,.5125) (.74,.5125)--(.76,.4875);
 \node[below] at (.75,.495) {$Q$};
\end{tikzpicture}
\caption{Budgets $(t,u,u)$ for the scalar target $X+3Y$.}
\label{fig:slice}
\end{figure}

In Figure~\ref{fig:slice}, $P=(1-\log_{13}4,1-\log_{13}2)$
is attainable with error at most $2^{-b}$ throughout the support.
The point $Q$ represents $(3/4,1/2,1/2)$. Its first budget
can decrease to $1/2$ without violating a cut, and its total
$7/4$ exceeds $5/3$. With pair slacks $0,1/4,1/4$ the bound
of \cite[Proposition~3.2, (3.6)]{Lu} reads
$2-7/4\le 1/4+\min\{1/2,3/4\}$ after normalization.
Thus $Q$ passes this test as well. Yet the last two budgets
sum to one. We prove that on this face the first budget must
be at least one.

To describe the general test, write $F$ for the target map
and $T$ for its image. Let $S_I$ be the subspace of target
changes possible by varying only readings in $I$. Let $K\le T^2$
consist of pairs $(u,v)$ for which three local vectors $w_i$
give a supported input
\[
                  (xw_1,yw_2,(x+y)w_3)
                 \quad\text{with target }xu+yv
                           \quad\text{for all }x,y\in\R .
\]
The six $S_I$ for nonempty proper subsets, together with $K$,
are our seven subspaces. Put $C=S_{12}\cap S_{13}\cap S_{23}$
and let $J$ consist of $z$ with both $(z,0),(0,z)\in K$.
For $\lambda\ne0,1$ set $A_\lambda=\{z:(z,\lambda z)\in K\}$.
Then $J\subseteq A_\lambda\subseteq C$. The sole exception to
outer equality occurs when
\begin{equation}\label{eq:intro}
             \dim(A_\lambda/J)>\tfrac12\dim(C/J)
                 \quad\text{for some }\lambda\in\Q\sm\{0,1\}.
\end{equation}
For distinct coefficients the two quotient subspaces meet only at
zero, so such a coefficient is unique. In the four-variable
example, taking the first two readings to be $x'(u,v)$ and
$y'(u,v)$ gives target $x'u+y'v$ for every $(u,v)\in\R^2$.
Hence $K=T^2$ and $J=C=T$. For the scalar target $X+3Y$ we
have $J=0$, $A_3=C=T$.

In the vector example $X,Y,X+Y$ with target $X+\Gamma Y$,
suppose $(X,Y)$ has full Gaussian support and $\Gamma,\Gamma-I$
are invertible. Here $K$ is the graph of $\Gamma$, $C=T$,
$J=0$. Thus \eqref{eq:intro} reduces to the rational eigenspace
test of \cite[Corollary~3.1]{Lu}. In the general Gaussian
model our outer polyhedron can be strictly smaller than the cut
polyhedron, as the first example illustrates. At an exception
the part of the region strictly inside the outer polyhedron
and outside the achievable polyhedron remains open in general.

Fix instead the three observations and vary the target of a given
rank. Almost every target has exact outer bounds. We also compute
the largest possible difference of the inner and outer total
bounds from the observations and the target rank
(Theorem~\ref{th:fixedreadings}). Both results follow by counting
the copies of $x,y,x+y$ that can occur with separate scalar
outputs $x+\lambda y$ under invertible local and output changes.

\subsection{What the coefficient leaves undecided}
Under \eqref{eq:intro}, any improvement on the minimum inner
total requires slack in every outer inequality.
A proof using ordinary cut converses would lose the information
needed to bound that slack. We compare the words along
zero-target changes and then vary two readings independently,
completing them at the third. After observing the individual words,
a difference of the two changes has small entropy relative to
the sum of their entropies. A second combination with coefficients
determined by $\lambda$ has large entropy. Integer relations
between the combinations give the price bounds. Separately,
we couple possible readings at a single sensor. If every word
there has a cell given measurably by a union of $2^{o(b)}$ convex
sets at fixed random seed, no leading improvement is possible.

Call the error requirement \emph{uniform} when the error norm
must be at most $2^{-b}$ almost surely. At an exception the
inner polyhedron is the entire uniform region exactly for
$\lambda\in\{-1,1/2,2\}$. These three harmonic coefficients
are equivalent under permutations and rescalings of the
readings. For mean squared error the same test holds whenever
the rank or the nullity of the target map on the observation
support is at most eight. Proposition~\ref{prop:fixedchi} gives
a more general sufficient condition using the observation spaces
and the target rank.
In particular for $X,Y,X+Y$ with $(X,Y)$ of full support and target $X-Y$ in
dimension $m$, the inequalities
\[
        a_i\ge0,\qquad a_i+a_j\ge m\quad(i\ne j),\qquad
                              a_1+a_2+a_3\ge2m
\]
are exact for mean squared error through $m=8$, extending
the range $m\le2$ in \cite[Proposition~2.6 and Corollary~3.1]{Lu}.
We count how many distant alternatives at the same words can
survive exchanges of readings.

For this difference target the earlier manuscript
\cite[Theorem~14.1]{Singular} gives the uniform region in every
dimension and a strict
saving in total length under mean squared error for $m\ge7000$.
The digit construction for rational nonharmonic coefficients
also appears in \cite[Theorem~13.1(3)]{Singular}.

Here we use a common real projection and a ternary measurement
to code fine digits jointly across scalar summands. With enough
such summands we obtain a strict saving in mixed systems even
when the inner and outer total bounds
differ by only $1/2$. We construct two targets on the same
observations with identical polyhedral bounds. Under mean squared
error only one admits a total below the minimum over the inner
polyhedron. For the pure difference target our construction
suffices for $m\ge6000$. Both $7000$ and $6000$ depend on the
choice of coding parameters.

The seven subspaces have a second role. They determine whether
one system can simulate another by local linear substitutions
(Theorem~\ref{th:simulation}). Given the exceptional coefficient
and the values of the ten inner and ten outer bounds, which
budgets occur for at least one system with these data?
Theorem~\ref{th:catalogue} reduces this union to finitely many
products from a list of $41$ labelled systems, with one common
scalar added. Each system in the list has target dimension at
most five. When only six dimensions are prescribed along with
the coefficient, a single explicit product suffices
(Theorem~\ref{th:six}).

Even for one fixed exceptional coefficient, however, the degree
needed for a polynomial equation on the graph of the optimal
cost can grow without bound. To prove Theorem~\ref{th:degree}
we compare upper and lower estimates for the saving when one
sensor is much cheaper than the other two.

\subsection{Related models}
In networked control, Li, Tanaka and Kim \cite[Theorem~1]{LTK}
give directed-information lower bounds on rates with several
sensors and a causal decoder. The one-decision comparison in
\cite[Section~2.2]{Lu} shows why cut information alone can miss
the prefix cost. Krithivasan and Pradhan give achievable
rate-distortion regions for a linear combination of jointly
Gaussian sources under squared error, first for two sources
\cite[Theorem~3.1]{KP} and then for any number of sources
\cite[Theorem~4.1]{KP}. Their block length grows. Misra, Goyal
and Varshney \cite{MGV} analyze high-resolution distributed
scalar quantizers for computing functions. Here the precision
increases on a single draw in fixed dimension and all measurable
local encoding maps are allowed.

For readings $a,b,a+b$ and demand $a+\lambda b$ over $\F_q$,
$\lambda\ne0,1$, Sun \cite[Theorem~4 and Section~4.2]{Sun}
shows that at a harmonic coefficient in odd characteristic the
three messages of any zero-error code determine both inputs.
The proof exchanges readings. For fixed $q$, uniform inputs and
vanishing block error probability, the optimal sum rate is $3/2$ field
symbols per instance exactly when $\lambda$ lies outside the
prime subfield \cite[Theorem~7]{Sun}. For real Gaussian inputs
a small mean squared error still allows large errors on some
exchanged pairs.

For three sensors in Sun's symmetric model
\cite[Sections~2.1--2.2 and Theorem~1]{Generic} the observation
and demand matrices have the same fixed size $\nu\times\mu$,
where $1\le\nu\le\mu\le3\nu$.
All entries are drawn independently and uniformly over the field.
One conditions on full row rank of each matrix and full column
rank of the stacked observation matrix. For each draw the matrices
stay fixed as the block length grows and the error probability
for uniform data tends to zero. The generic capacity is the limit in probability
over these draws as the field size grows. In
Theorem~\ref{th:fixedreadings} we fix the real observation spaces
and vary only the target of a given rank.

\pa{Organization}
Section~\ref{sec:rates} states the rate theorems.
Section~\ref{sec:simulation} uses the seven spaces to classify local
substitutions, separate scalar summands and compare targets of
a given rank.
Sections~\ref{sec:graph}--\ref{sec:construction} establish the
outer and inner bounds. Sections~\ref{sec:rational}
and~\ref{sec:posterior} analyze the information required to
improve the inner total. Sections~\ref{sec:harmonic}
and~\ref{sec:separation} give the crossing argument, the codes
using rare errors, and the price complexity theorem.
Section~\ref{sec:extrema} constructs the extremal representatives.

\pa{Conventions and notation}
All vector spaces are finite-dimensional over the reals unless
otherwise stated. We use fixed Euclidean coordinates and write
$\le$ for subspace inclusion when the operands are spaces.
We use base two for unsubscripted logarithms and measure
entropies in bits. We write $\ln$ for the natural logarithm
and $\HH,\diffh,\mi,\KL$ for discrete entropy, differential entropy, mutual information
and relative entropy, respectively, and $x_+=\max(x,0)$ for
a scalar. In asymptotic estimates the system is fixed before
the precision tends to infinity. Numbered bibliographic locators
refer to the linked versions when given.

\section{The model and the rate inequalities}\label{sec:rates}

We first give the tests in the space of target values. These tests can be
small even when a sensor observes a long vector. We shall give a bound
on the dimension of an equivalent problem in Section~\ref{sec:simulation}.

\subsection{One sample at increasing precision}
Let $x=(x_1,x_2,x_3)$ be a centered Gaussian vector of support
$\cX\le W_1\oplus W_2\oplus W_3$. The covariance on $\cX$ is positive
definite. We take $W_i=\pr_i\cX$ and allow zero dimensions. The target
$F x$ has its given Euclidean norm. We use its actual image
$T=F\cX$, of dimension $k$, as codomain of the linear map $F$.
Projection of an estimate onto $T$ does not increase the error.

\begin{definition}\label{def:policy}
At real precision $b\ge0$ a policy specifies a prefix-free set of nonempty finite
binary strings at each of the three sensors. Sensor $i$ transmits one
word $M_i$ from its set, of length $\ell_i$, using only $x_i$ and its
private seed. The decoder estimates $Fx$ by $\widehat v$ from
$M=(M_1,M_2,M_3)$ and its own seed. All four seeds have a product
law independent of $x$. At each precision the policy can choose
new alphabets and measurable maps. We require $R_i=\E\ell_i<\infty$
and
\begin{equation}\label{eq:mse}
                    \E\|\widehat v-Fx\|^2\le 2^{-2b}.
\end{equation}
For \emph{uniform accuracy} we require
$\|\widehat v-Fx\|\le 2^{-b}$ almost surely.
\end{definition}

The countable word alphabets allow arbitrary stochastic kernels at
the sensors. We may use independent uniform seeds on $[0,1]$.
Indeed a cumulative distribution samples a countable alphabet,
and one may use successive conditional distributions to sample
the real coordinates of an estimate. There is no communication between sensors, feedback,
or external shared randomness. All terminals know the policy.
In particular a finite random construction of a policy below
is fixed before sampling.

\begin{definition}\label{def:budgets}
A budget $a\in[0,\infty)^3$ belongs to $\cR$ if, at every sufficiently
large $b$, there is a policy satisfying \eqref{eq:mse} with
\[
                       R_i\le a_i b+o(b)\qquad(1\le i\le3).
\]
For $\cR_{\seq}$ this is required along some sequence $b\to\infty$.
We write $\cU,\cU_{\seq}$ for the two versions with uniform accuracy.
For prices $p\in[0,\infty)^3$ write $L_b(p)$ and $L_b^{\mathrm u}(p)$
for the infima of $p\cdot R$ under the two error requirements.
We use $\one=(1,1,1)$ for unit prices and $\ind_E$ for
the indicator of an event $E$.
\end{definition}

Passing from real to integer precision or changing the target norm
costs at most a bounded shift in $b$, which preserves the four regions
and each normalized lower and upper price limit. Quantizing all readings
on a sufficiently fine mesh gives $O(b)$ expected lengths. For example,
one can send signed integer parts in unary and the fractional indices
in fixed width. Each region is upward closed. We will use neither
convexity of these regions nor a time sharing assumption.

\subsection{Changes of the target}
Write $[3]=\{1,2,3\}$. For each $I\subseteq[3]$ set
\begin{equation}\label{eq:cuts}
        S_I=F\{x\in\cX:x_l=0\text{ for }l\notin I\}.
\end{equation}
The six spaces for nonempty proper subsets, denoted by $S_i,S_{ij}$,
describe changes supported at one or two sensors. The cut polyhedron
has inequalities $\sum_{i\in I}a_i\ge\dim S_I$.

A further space records changes parametrized by two scalars. We call
the triple of readings $x',y',x'+y'$ a \emph{scalar cycle}. The
condition in the following definition is linear in the unknowns.

\begin{definition}\label{def:K}
The \emph{coefficient relation} $K\le T\oplus T$ consists of $(u,v)$
for which there exist $w_i\in W_i$ such that for all $x',y'\in\R$,
\begin{equation}\label{eq:lift}
 z=(x'w_1,y'w_2,(x'+y')w_3)\in\cX,\qquad Fz=x'u+y'v .
\end{equation}
For $\xi=[s:t]\in\PP^1(\R)$ set
\[
 Z_\xi=\{z\in T:(sz,tz)\in K\}.
\]
We denote the points $[1:0],[0:1],[1:1]$ by $\xi_1,\xi_2,\xi_3$,
and abbreviate $Z_{\xi_i}$ to $Z_i$. These are the coordinate
points since the three forms are the local readings.
\end{definition}

We will use the following intersections and dimensions.
\begin{equation}\label{eq:spaces}
\begin{aligned}
 P_0&=S_1\cap S_2\cap S_3, & J&=Z_1\cap Z_2,&
 C&=S_{12}\cap S_{13}\cap S_{23},\\
 \tau&=\dim P_0, & f&=\dim J,& c&=\dim C,\qquad
 \mu_\xi=\dim (C\cap Z_\xi).
\end{aligned}
\end{equation}
Write $\mu_i=\mu_{\xi_i}$. Every vector in $P_0$ can be supplied
at either of the first two sensors, so $P_0\subseteq J$.
For distinct $\xi,\xi'$, inverting their two coefficient rows gives
$Z_\xi\cap Z_{\xi'}=J$. Setting one of the readings in \eqref{eq:lift}
to zero shows that $Z_\xi\subseteq C$ at every noncoordinate point.
Thus $J\subseteq C$ and
\begin{equation}\label{eq:majority}
             \mu_\xi+\mu_{\xi'}\le c+f\qquad(\xi\ne\xi').
\end{equation}
The intersection with $C$ in \eqref{eq:spaces} matters at the coordinate
points.

\begin{definition}\label{def:exception}
Set
\[
 m_{\out}=\max\{(c+f)/2,\mu_1,\mu_2,\mu_3\},\qquad
 m_{\inn}=\max\{m_{\out},\max_{\xi\in\PP^1(\Q)}\mu_\xi\}.
\]
An \emph{exception} is a noncoordinate rational point
$\xi=[1:\lambda]$ with $2\mu_\xi>c+f$. When it exists, write
\[
   A=Z_\xi,\qquad \mu=\dim A,\qquad h=2\mu-c-f.
\]
The coefficient is \emph{harmonic} if $\lambda\in\{-1,1/2,2\}$.
\end{definition}

There is at most one exception by \eqref{eq:majority}. In the quotient
$C/J$ the condition is simply
\begin{equation}\label{eq:twohalves}
                  \dim(A/J)>\dim(C/A).
\end{equation}
In particular $m_{\inn}-m_{\out}=h/2$ at an exception and the two
parameters agree in every other case. For algebraic input data the
test is effective. In bases, $\mu_{[1:t]}$ is the nullity on $C$ of
$z\mapsto(z,tz)\bmod K$. The generic nullity is at most $(c+f)/2$
by \eqref{eq:majority}. It suffices to test the rational zeros of
a nonzero minor of generic maximal size and the point at infinity.
For a number field one may take common rational zeros of the rational
coordinate polynomials. The zero-rank case has constant nullity.
For fixed real observation and target maps the criterion is a
statement about their exact coefficients. Approximations alone
need not decide whether a slope is rational.

\subsection{Ten inequalities and their prices}
For a real parameter $m$ let $\cP(m)$ be the set of $a\in\R^3$
satisfying Table~\ref{tab:rows} in every order $i,j,l$ of the sensors.
Write $a_\Sigma=\sum_i a_i$. A normal in the table lists coefficients
in the order $i,j,l$. In particular $211$ means $2a_i+a_j+a_l$.
The bounds imply nonnegativity. The subscripts on $b_z(m)$
refer to these ordered normals, with the order understood.

\begin{table}[htb]
\caption{The lower bounds defining $\cP(m)$.}\label{tab:rows}
\centering
\begin{tabular}{@{}cll@{}}
\toprule
Normal & Quantity & Lower bound $b_z(m)$\\
\midrule
$100$ & $a_i$ & $\dim S_i$\\
$110$ & $a_i+a_j$ & $\dim S_{ij}+\dim(S_i\cap S_j)$\\
$211$ & $a_\Sigma+a_i$ &
$k+\tau+\max\left\{\begin{aligned}
 &\dim(S_{ij}\cap S_{il})+\dim(S_i\cap J),\\[-2pt]
 &\dim Z_i+\dim(S_i\cap C)
\end{aligned}\right\}$\\
$111$ & $a_\Sigma$ & $k+\tau+m$\\
\bottomrule
\end{tabular}
\end{table}

We use $\cP_{\out}=\cP(m_{\out})$ and $\cP_{\inn}=\cP(m_{\inn})$.
Both are contained in the cut polyhedron. The singleton and
pair bounds already follow from \cite[Proposition~2.6, (2.13)]{Lu}.
For a pair, partitioning it into singletons adds
$\dim S_i+\dim S_j-\dim(S_i+S_j)=\dim(S_i\cap S_j)$.
All ten normals occur in the inner test of
\cite[Proposition~B.1]{Lu}. Proposition~\ref{prop:eliminate}
computes the bounds after elimination, and Theorem~\ref{th:charges}
proves the outer inequalities for the stochastic encoders.

The second term in the maximum for $211$ cannot be omitted. Let
$x,y,u,v,w$ be independent standard Gaussians with readings
$(x,u,w),(y,v,w),(x+y,v,w)$ and target $(x,u+v,w)$.
Writing $E=\operatorname{span}(e_1,e_2)$ in target coordinates, we get
\[
 S_1=S_{23}=\R e_2,\qquad S_2=S_3=0,\qquad
 S_{12}=S_{13}=E,\qquad K=E\times\{0\}.
\]
Indeed the repeated coordinates $v,w$ vanish in any scalar
cycle, leaving $x=\alpha x'$, $y=\alpha y'$, $u=\beta x'$
with arbitrary $\alpha,\beta$. Thus $J=0$, $C=S_1$ and
$\mu_1=1$. The two terms at $i=1$ are $2$ and $3$.
In sensor order the singleton bounds are $(1,0,0)$ and the
doubled bounds are $(6,4,4)$. The pairs $12,13,23$ require
$(2,2,1)$ and both polyhedra require total $4$.
The budget $(1,3/2,3/2)$ satisfies every row except the first
doubled bound. It gives $a_\Sigma+a_1=5$, enough for the
first term alone.

In decreasing price order
$p_i\ge p_j\ge p_l\ge0$ put
\begin{equation}\label{eq:price}
\begin{aligned}
 C_m(p)={}&(p_i-p_j-p_l)_+ b_{100}(m)+(p_j-p_l)b_{110}(m)\\
          &+\min\{p_l,p_i-p_j\}\,b_{211}(m)
                         +(p_j+p_l-p_i)_+ b_{111}(m).
\end{aligned}
\end{equation}
We use subscripts $\inn,\out$ also for $C_m$. The four multipliers
in \eqref{eq:price} express $p$ as a nonnegative combination of
the corresponding normals. As in \cite[Proposition~B.1]{Lu},
the cone $p_i\ge p_j+p_l$ uses $100,110,211$ and the cone
$p_i\le p_j+p_l$ uses $110,211,111$.
Thus $C_m(p)$ is a lower bound on
$p\cdot a$ throughout $\cP(m)$. The total has multiplier
$\alpha(p)=(\sum_i p_i-2\max_i p_i)_+$. We call $p$
\emph{strictly balanced} if $\alpha(p)>0$.

Our first result gives the two polyhedra and shows that the
price calculation is exact on each. It also identifies every
attainable point on the outer boundary.

\begin{theorem}\label{th:rates}
In the model of Definitions~\ref{def:policy} and~\ref{def:budgets}
the following hold.
\begin{enumerate}
\item $\cP_{\inn}\subseteq\cU\subseteq\cR\subseteq\cR_{\seq}
       \subseteq\cP_{\out}$, and $\cU\subseteq\cU_{\seq}
       \subseteq\cR_{\seq}$. Every inner budget has deterministic
       codes with the error bound on the entire support.
       The inner set equals the region in \cite[Definition~2.3]{Lu}.
\item For $m=m_{\out},m_{\inn}$ the minimum of $p\cdot a$
       over $\cP(m)$ is \eqref{eq:price}. Uniformly over admissible
       policies, for every fixed $p\ge0$,
\begin{equation}\label{eq:cost}
 b C_{\out}(p)-O_p(1)\le L_b(p)\le L_b^{\mathrm u}(p)
                          \le b C_{\inn}(p)+o(b).
\end{equation}
       The upper remainder can be taken bounded unless some
       irrational point satisfies $2\mu_\xi>c+f$.
\item In the absence of an exception the four regions coincide
       with $\cP_{\out}$. At an exception all four are proper subsets
       of $\cP_{\out}$, and
\begin{equation}\label{eq:strictclaim}
        \liminf_{b\to\infty} L_b(p)/b>C_{\out}(p)
                       \qquad\text{if }\alpha(p)>0 .
\end{equation}
       For every model, the intersection of any of the four regions
       with $\partial\cP_{\out}$ is exactly
       $\cP_{\inn}\cap\partial\cP_{\out}$. This equality also holds
       with the boundary of the cut polyhedron in place of
       $\partial\cP_{\out}$.
\end{enumerate}
\end{theorem}

Thus the price limits are $C_{\inn}(p)$ at all prices in the
nonexceptional case and whenever $\alpha(p)=0$ in the exceptional
case. At an exception $C_{\inn}(p)-C_{\out}(p)=\alpha(p)h/2$.
Section~\ref{sec:rational} also gives a range of strictly balanced
prices with exact inner cost.

The remaining question is whether a code can improve on
$\cP_{\inn}$. For an exception define
\begin{equation}\label{eq:rdef}
   D_\lambda=\{v-\lambda u:(u,v)\in K\},\qquad
   r=\dim A-\dim(A\cap D_\lambda).
\end{equation}
We shall see that $r$ is the largest number of scalar cycles with
separate demands $x'+\lambda y'$ that split off simultaneously
by invertible changes at the sensors and the target.
In particular $r\ge h$. At a harmonic point a permutation and
rescaling of the local readings reduces the coefficient to $-1$.
For the next test we compute all spaces after this permutation. Define
\begin{equation}\label{eq:private}
\begin{aligned}
 \cD&=\{(u_1,u_2,u_3)\in S_1\times S_2\times S_3:\textstyle\sum_i u_i=0\},
         &d_0&=\dim\cD,\\
 P_i&=\pr_i\cD,\qquad P_{\mathrm s}=P_1+P_2+P_3,&
 L_0&=\{(u_1-u_2)/2:u\in\cD\}.
\end{aligned}
\end{equation}
Here $P_{\mathrm s}=P_1+P_2$ and similarly for the other two pairs.
Since $u_1+u_3/2=(u_1-u_2)/2$, the cycle contributions using the
three private directions $u_1,u_2,u_3/2$ give $L_0\subseteq A$.
The kernel of $u\mapsto(u_1-u_2)/2$ on $\cD$ consists of
$(z,z,-2z)$ for $z\in P_0$. Thus $\dim L_0=d_0-\tau$. Put
\begin{equation}\label{eq:chi}
        m_0=\dim(A/L_0),\qquad
        j_0=\dim((A+P_{\mathrm s})/P_{\mathrm s}),\qquad
        \chi=2m_0-j_0 .
\end{equation}
These are ranks in the target, with $0\le j_0\le m_0$.
In the absence of singleton changes, $\chi=\mu$.

\begin{theorem}\label{th:threshold}
Suppose there is an exception.
\begin{enumerate}
\item Both uniform regions equal $\cP_{\inn}$ if and only if the
coefficient is harmonic. At every other coefficient there is an
all-precision uniform budget of total strictly less than $k+\tau+\mu$.
\item At a harmonic coefficient with $\chi\le 8$, all four regions
equal $\cP_{\inn}$. For all fixed $p\ge0$,
\[
          b C_{\inn}(p)-O_p(\log(2+b))\le L_b(p)
                            \le b C_{\inn}(p)+O_p(1).
\]
\item At a harmonic coefficient with $r\ge6000$, there is an
all-precision mean squared error budget of total strictly less than
$k+\tau+\mu$. This is a sufficient condition.
\end{enumerate}
\end{theorem}

For (1), Section~\hyperlink{subsection.6.5}{6.5} gives the
nonharmonic construction and Section~\hyperlink{subsection.9.2}{9.2}
proves the harmonic converse by restricting the input to cycles.
The mean squared error converse in (2) uses the same restriction
and concludes in Section~\hyperlink{subsection.9.5}{9.5}.
The construction for (3) requires cycles that split off.
We apply Lemmas~\ref{lem:pack} and~\ref{lem:score} in
Section~\hyperlink{subsection.10.4}{10.4}.
Section~\hyperlink{subsection.10.5}{10.5} gives two targets on
the same observations with the same cut ranks, polyhedra and
exception. Under mean squared error only one admits a total
below $k+\tau+\mu$.

\section{Local simulation and representatives of bounded dimension}
\label{sec:simulation}

The spaces in \eqref{eq:cuts} and Definition~\ref{def:K} describe
which linear substitutions can be performed separately at the
sensors. We prove this statement first for supports. We then compare
the rates under arbitrary nonsingular Gaussian laws on these supports.
Finally we count the scalar summands that can occur as the
target varies.

\subsection{The seven subspaces}
Let $\iota_1z=(z,0)$, $\iota_2z=(0,z)$ and $\iota_3z=(z,z)$.
Setting a reading to zero in \eqref{eq:lift} gives the necessary
conditions
\begin{equation}\label{eq:compatible}
\begin{aligned}
 S_i+S_j&\subseteq S_{ij}\subseteq T,\\
 K_0:=\sum_i\iota_iS_i&\subseteq K\subseteq
       \{(u,v):u\in S_{13},\ v\in S_{23},\ u-v\in S_{12}\}.
\end{aligned}
\end{equation}
For the first inclusion involving $K$, only a single sensor needs
to vary at a time. We use the notation
\[
 P_{13}=\pr_1K,\qquad P_{23}=\pr_2K,\qquad
 P_{12}=(\pr_1-\pr_2)K .
\]
In particular $S_i+S_j\subseteq P_{ij}\subseteq S_{ij}$.

We recall the elementary three-subspace decomposition
of Brenner \cite{Brenner} (see \cite[Theorem~1.1]{EW}) in the form needed for the
observations. A coordinate repeated at a subset of sensors means
that exactly those sensors observe that coordinate. A product of
supports allows all the displayed parameters to vary freely.
The Gaussian coordinates of such a product can be correlated.

\begin{lemma}\label{lem:triple}
Up to invertible changes of local coordinates the support of three
readings is a product of scalar coordinates repeated at nonempty
subsets of $[3]$ and scalar cycles.
\end{lemma}

\begin{proof}
Let $B_i\le\cX^*$ be the subspace of forms observable at $i$.
These three subspaces span $\cX^*$. In
$B=\sum_{i<j}(B_i\cap B_j)$, take a basis of the common
intersection and extend it in each pair intersection.
The resulting list with the common basis counted once is
independent. Indeed in a relation the contribution from each
pair belongs also to the third space. Moreover,
$B_i\cap B=\sum_{j\ne i}(B_i\cap B_j)$.

Consider the kernel of addition from $\prod_i B_i$ to $\cX^*$.
Factor out the span of the two-coordinate relations
$(b,-b,0)$ and their permutations. The projections of a basis of a
complement are independent at each sensor modulo $B$. In fact,
if a component of a relation lies in $B$, we can subtract
two-coordinate relations to cancel it, leaving a two-coordinate
relation. The first and second projected lists are also jointly
independent modulo $B$. To see this, write a dependence as
$x_1+x_2\in B$, with $x_i$ in the corresponding projected span.
Express the right side using the three pair intersections and
move it to the left. The resulting relation has third component
in $B$, so each of its components lies in $B$. Hence $x_1,x_2\in B$
and both lists have zero coefficients. Changing the signs at the
third sensor gives precisely the sum reading in each cycle.
After completion to local bases there are no further relations,
by the description of the addition kernel. The combined free
coordinates are a basis of $\cX^*$.
\end{proof}

For another system use primes for its spaces and target map. A
linear map $B:T\to T'$ is \emph{realized locally} if there are
linear maps $G_i:W_i\to W'_i$ whose product $G$ carries
$\cX$ into $\cX'$ with $F'G=BF$ on $\cX$.

\begin{theorem}\label{th:simulation}
The map $B$ is realized locally if and only if
\begin{equation}\label{eq:simulate}
 BS_i\subseteq S'_i,\qquad BS_{ij}\subseteq S'_{ij},\qquad
                          (B\oplus B)K\subseteq K'.
\end{equation}
Conversely, every choice of the seven subspaces satisfying
\eqref{eq:compatible} occurs. There is a representative of minimum
support dimension
\begin{equation}\label{eq:minimal}
   n_{\min}=\sum_i\dim S_i+2\dim(K/K_0)
           +\sum_{i<j}\dim(S_{ij}/P_{ij})
           +\dim\big(T/\textstyle\sum_{i<j}S_{ij}\big).
\end{equation}
It also minimizes each local dimension. One has $n_{\min}\le4k$
and each of its local dimensions is at most $2k$.
\end{theorem}

\begin{proof}
Composition with a supported change or a cycle proves necessity
in \eqref{eq:simulate}. For sufficiency decompose the source
observations as in Lemma~\ref{lem:triple}. A scalar coordinate
repeated on $I$ contributes an element of $S_I$ to the target
per unit change. Choose a lift of its $B$-image supported at $I$
in the destination, using surjectivity of $F'$ if $I=[3]$.
For a cycle choose the lift \eqref{eq:lift} of the image of its
coefficient pair. Adding the chosen maps at each sensor realizes
$B$.

To construct the representative we take the following product
and add its target contributions in $T$.
\begin{itemize}
\item A private coordinate for each basis vector of $S_i$ is
observed at $i$ and contributes that vector per unit.
\item For each basis pair $(u,v)$ of a complement of $K_0$ in
$K$, a cycle contributes $x'u+y'v$.
\item A coordinate repeated at $i,j$ contributes each basis vector
of a complement of $P_{ij}$ in $S_{ij}$. Finally coordinates
repeated at all three sensors supply a complement of $\sum S_{ij}$
in $T$.
\end{itemize}
Here and below one independent linear parameter is used per basis
vector in such a list. A cycle can vary with one reading zero,
but two zero readings determine both parameters. Consequently
the private coordinates and cycles alone give the stated single
spaces and the pair spaces $P_{ij}$. A local map from a cycle
to a coordinate repeated at least twice must vanish since any
two of the three forms are independent. A local map from one
cycle to another has the same scalar multiplier on the three
readings. Thus the relation of the product is precisely $K$.
These arguments also give minimality. In any decomposition by
Lemma~\ref{lem:triple} only the private coordinates contribute
to the single spaces, and only the cycles can supplement $K_0$.
Only coordinates repeated at $i,j$ can supply the rest of $S_{ij}$,
and only those common to all three can supply the last quotient
in \eqref{eq:minimal}.

Put $s=\sum_i\dim S_i$, $n=\dim K$, and $d=\dim\sum S_{ij}$.
Since $\dim K_0=s-\tau$ and any two of the projections defining the
$P_{ij}$ determine the pair, $\sum_{i<j}\dim P_{ij}\ge3n/2$.
Hence
\[
             n_{\min}\le k+2d+n/2-s+2\tau\le4k .
\]
For the local bound at $i$ we use
$\dim P_{ij}+\dim P_{il}\ge n$. The local dimension is at most
$\dim S_i+n-s+\tau+2d-n+k-d\le2k$.
Both bounds are attained for $S_i=0,\ S_{ij}=T,\ K=T^2$.
\end{proof}

There is also a uniqueness assertion. A \emph{direct sum} of
systems means a product of supports with separate output spaces,
after invertible local and output changes. We allow a summand
whose target is zero. Removing such a summand leaves the seven
spaces unchanged.

\begin{corollary}\label{cor:unique}
After removing direct summands with zero target, systems with
isomorphic data \eqref{eq:compatible} are isomorphic by local linear
changes and the given target isomorphism.
\end{corollary}

\begin{proof}
On a system with no nontrivial zero-target summand let $G$ be a
local endomorphism inducing the identity on $T$. For a sufficiently
large power of $G$ the kernel and image on the support are
complementary. This also holds for each local map. Projection of
the support kernel and image into the respective local kernel and
image is onto because each marginal is full. These splittings
therefore give a direct sum. The kernel has zero target since
$FG^n=F$. Thus $G$ is invertible. For two systems as in the
statement apply Theorem~\ref{th:simulation} to the target
isomorphism and its inverse. Both compositions are invertible,
so the two systems are isomorphic.
\end{proof}

\subsection{Comparing policies with different Gaussian laws}
A linear substitution may have image of Gaussian measure zero
in the destination. We use translations to apply a measured
error bound to the substituted inputs. Write $c^-(p),c^+(p)$
for $\liminf$ and $\limsup$ of $L_b(p)/b$, respectively, and use
the same notation with a superscript $\mathrm u$ for uniform accuracy.

\begin{proposition}\label{prop:compare}
Suppose \eqref{eq:simulate} holds and $B$ is injective.
For every $p\ge0$ and either error convention,
\[
                  c^-(p)\le (c')^-(p),\qquad
                  c^+(p)\le (c')^+(p).
\]
If the source has a nonconstant linear observation available to
all three sensors, each of its four regions contains the corresponding
region of the destination.
\end{proposition}

\begin{proof}
Use a realization $G$ from Theorem~\ref{th:simulation} and let
$D_B$ be a left inverse of $B$. Choose a fixed $\delta>0$ small
enough that one can write the destination draw in law as
\[
                     x'=t+\delta Gx
\]
with $t$ an independent Gaussian on $\cX'$. Indeed the difference of
the two covariances is positive definite there for small $\delta$.
For a fixed $t$ the sensors use the destination policy at the
translated readings. The decoder subtracts $F't$ and applies
$D_B/\delta$. Averaging over $t$ gives the original destination
lengths and squared error at most $C2^{-2b}$.

For the price comparison we can exclude translations with conditional
squared error exceeding $Cb^2 2^{-2b}$, of probability at most
$b^{-2}$. Among the rest some translation has price at most
$L_b'(p)/(1-b^{-2})+O_p(1)$, using a policy within one bit of
the infimal price. All three expected lengths are finite almost
everywhere. For uniform accuracy it suffices to exclude a null set.
Thus the comparison holds with a loss of $O(\log(2+b))$ in precision
and $O_p(1)$ in price, since the infimal price is $O_p(b)$.
For the lower limit use a sequence approaching the destination lower
limit. For the upper limit use destination precision
$b+\lceil 2\log(2+b)\rceil+C'$ at each desired precision $b$.

For the simultaneous comparison use the three expected lengths and
the mean squared error as a vector of four integrable functions of
$t$. Their mean lies in the closed convex hull of their values on
any set of full measure. Approximate the mean to within one bit
in lengths and $2^{-2b}$ in squared error by a mixture of at most
five translations. Indeed an affine dependence reduces any finite
convex combination to at most five terms. In the uniform case choose
translations valid almost surely and omit the error coordinate.

Let $Z$ be a common nonconstant Gaussian reading in the source.
Partition the unit interval into subintervals with the prescribed
mixing weights and use the fractional part of $nZ$ to select the
translation. For every integrable function of the sample and seeds,
its integral on the event of selecting an interval converges to its
mean times the interval length as $n\to\infty$. After conditioning
on $Z$ and including its density this is the elementary averaging
identity for $L^1(\R)$, first for bounded intervals and then by
approximation. At each precision choose $n$ to give the required
accuracy simultaneously in the finitely many integrals, including
squared error. All sensors know the index and one transmits it
in three bits preceding its word. Each resulting alphabet is
prefix-free, using the original destination alphabet at the other
sensors. The uniform bound holds off a finite union of null sets.
The precision shift for this construction is bounded. This
proves the assertions for budgets at all large precisions and
along sequences.
\end{proof}

Consequently the seven subspaces determine both lower and upper
normalized price limits at every $p$ for both error criteria. A representative in
Theorem~\ref{th:simulation} with one extra zero-target scalar
observed by all sensors has the largest of each of the four regions
among all systems with those data. In particular all realizations
with a common nonconstant linear observation have the same regions.
The price comparison alone would not imply the latter conclusion.

\subsection{Restrictions and direct summands at a coefficient}
Write $\cH_\lambda^s$ for the readings $x',y',x'+y'$ on the
full space of two $s$-vectors with target $x'+\lambda y'$.
Here $\lambda\notin\{0,1\}$ may be any real number. Interchanging
the first two readings replaces $\lambda$ by $1/\lambda$.
Using $x'+y',-y',x'$ as the readings replaces it by $1-\lambda$.
These transformations, with invertible rescalings of the coordinates,
account for all permutations. In particular they preserve the
distinction between rational and irrational coefficients and the
set of harmonic coefficients.

In this subsection $A,\mu,h,r$ are defined at the specified
coefficient as in Definition~\ref{def:exception} and \eqref{eq:rdef},
even if $h\le0$. We say that
$\cH_\lambda^s$ is a \emph{restriction} if a local map from
$\cH_\lambda^s$ to the original system induces an injective map
on targets.

\begin{proposition}\label{prop:factor}
The largest dimension $s$ of a restriction is $\mu$.
The largest $s$ such that $\cH_\lambda^s$ is a direct summand
is $r$, and
\begin{equation}\label{eq:rinterval}
                         \max(0,h)\le r\le\mu-f .
\end{equation}
\end{proposition}

\begin{proof}
The possible target images of restrictions are exactly the
subspaces of $A$, by linearity and \eqref{eq:lift}.
A map $T\to\R^s$ is realized locally into $\cH_\lambda^s$
precisely when it annihilates $D_\lambda$. Indeed the pair
spaces in the destination are full, its relation is the graph of
$\lambda I$, and $D_\lambda$ contains each $S_i$ by
\eqref{eq:compatible}. Thus a restriction with a local retraction
has dimension at most $r$. Conversely choose a complement of
$A\cap D_\lambda$ in $A$ and a left inverse on its coordinates
vanishing on $D_\lambda$. Theorem~\ref{th:simulation} gives both
maps. Their composition on the cycle system is the identity.
In fact a local endomorphism of that system has a common matrix
at all three sensors by the sum reading, and that matrix is the
identity on the target. The resulting projection gives the
required local direct sum.

To prove \eqref{eq:rinterval}, note that
\[
           D_\lambda\cap C=\{v-\lambda u:(u,v)\in K\cap C^2\}.
\]
If $v-\lambda u\in C$, the three pair conditions in
\eqref{eq:compatible} and $\lambda\ne0,1$ give $u,v\in C$.
The map $v-\lambda u\mapsto u\bmod A$ is well defined on this
intersection. On $A\cap D_\lambda$ its kernel is precisely $J$.
Indeed $u\in A$ implies $(0,v-\lambda u)\in K$.
If also $z=v-\lambda u\in A$, then $(z,0)\in K$ as well.
The converse follows from $J^2\subseteq K$. Hence
\[
       \dim(A\cap D_\lambda)-f\le\dim(C/A)=c-\mu .
\]
This proves both bounds.
\end{proof}

There is a useful consequence for a strictly dominant noncoordinate
point, by which we mean $h>0$ without a rationality requirement.
Split off exactly $h$ copies and denote the remaining system
by a prime. The seven spaces add under direct sums, as do the
dimensions in \eqref{eq:spaces} at fixed directions. The cycle
summand contributes $h$ to $c,\mu,k$, zero to $f,\tau$ and zero
to all other $\mu_{\xi'}$. Thus $2\mu'=c'+f'$ at this point,
and no other point in the remainder can exceed this threshold
by \eqref{eq:majority}. Write $\cP'$ for its common polyhedron.

\begin{corollary}\label{cor:split}
At a strictly dominant noncoordinate point,
\[
 \cP_{\out}=\cP'+\{a\ge0:a_i+a_j\ge h\ (i\ne j)\}.
\]
For rational $\lambda$,
\begin{equation}\label{eq:split}
 \cP_{\inn}=\cP'+
      \{a\ge0:a_i+a_j\ge h\ (i\ne j),\ a_\Sigma\ge2h\}.
\end{equation}
For irrational $\lambda$, $\cP_{\inn}=\cP_{\out}$.
\end{corollary}

\begin{proof}
We use the support formula of Theorem~\ref{th:rates}(2), proved
independently in Section~\ref{sec:construction}.
When $2\mu\ge c+f$ the first expression in the maximum at $211$
is at least the second one. In fact $Z_i\subseteq S_{ij}\cap S_{il}$
and $S_i\subseteq Z_i$, so
\begin{align*}
 \dim Z_i-\mu_i&\le\dim(S_{ij}\cap S_{il})-c,\\
 \dim(S_i\cap C)-\dim(S_i\cap J)&\le\mu_i-f,\qquad
 2\mu_i\le c+f .
\end{align*}
This holds also in the remainder. Thus the bounds in the table
add for both decompositions. For the cycle summand the $211$
bounds follow by adding two pair inequalities, and the outer
total follows by adding all three. Formula~\eqref{eq:price}
gives equality of the minima at all nonnegative prices. Separation
of closed upward polyhedra proves the assertions.
\end{proof}

The sums on the right are Minkowski sums of sets. A code for each
summand gives a code for the original system by concatenating prefix
words and increasing the precision by a fixed constant. The marginal
laws on both summands are nonsingular on their supports. No independence
between summands is needed. In Section~\ref{sec:separation} we show
why the reverse comparison for operational costs can fail.

\subsection{Varying the target with the observations fixed}
The splitting rank also gives a test on the observations alone.
Fix the support $\cX$, put $n=\dim\cX$, and let $0\le k\le n$.
We vary the target of rank $k$, identifying it up to an output
isomorphism with its row space $M\le\cX^*$. We use ordinary
Lebesgue null sets in charts of the Grassmannian of $k$-planes.

In Lemma~\ref{lem:triple} let $a_{\rm cyc}$ count the cycles
and $\rho_i$ the private coordinates at $i$. Write $B_{\rm rep}$
for the span of the forms repeated at two or more sensors.
It is the sum of the pairwise intersections of the three
observation spaces in $\cX^*$. The number $\rho_i$ is the
codimension of the sum of the other two observation spaces.
Thus $2a_{\rm cyc}=n-\dim B_{\rm rep}-\sum_i\rho_i$ is intrinsic.
Put $g=\dim B_{\rm rep}+a_{\rm cyc}$.

\begin{theorem}\label{th:fixedreadings}
For fixed observations and target rank $k$, the possible values
of $2(m_{\inn}-m_{\out})$ are precisely
\begin{equation}\label{eq:ggap}
                  0,1,\ldots,\min(a_{\rm cyc},k,n-k).
\end{equation}
Every positive value occurs at each prescribed rational
noncoordinate coefficient. For an integer $h_0\ge1$ the targets
with $2(m_{\inn}-m_{\out})\ge h_0$ are contained in a countable
union of submanifolds of codimension at least
\begin{equation}\label{eq:gcodim}
                         h_0(h_0+|n-k-g|).
\end{equation}
In particular almost every target of rank $k$ has all four
regions equal to $\cP_{\out}$.
\end{theorem}

\begin{proof}
Fix a noncoordinate $\lambda$. Let $G_\lambda\le\cX^*$ consist
of the scalar targets realized by local linear maps of the
observations to readings $x',y',x'+y'$ followed by the output
$x'+\lambda y'$. In the coordinates of Lemma~\ref{lem:triple},
with $X,Y'$ the two vectors of cycle inputs,
\[
  G_\lambda=B_{\rm rep}\oplus
        \{\xi(X+\lambda Y'):\xi\text{ a linear form on }\R^{a_{\rm cyc}}\}.
\]
Indeed no private scalar can contribute, and a repeated scalar
can supply any output by using two sensors. Each cycle has a
common multiplier at the three readings. In particular
$\dim G_\lambda=g$.

On $r$ split cycles at this coefficient both $M$ and $G_\lambda$
restrict to exactly the $r$-space of forms of $X+\lambda Y'$
on these cycles. The $r$ output coordinates there, extended by
zero on the rest, belong to $M\cap G_\lambda$. Thus
\[
 \dim(M\cap G_\lambda)\ge r,\qquad
                         \codim_{\cX^*}(M+G_\lambda)\ge r .
\]
The second inequality follows by restricting to that
$2r$-dimensional support. This gives $r\le\min(k,n-k)$, and
$r\le a_{\rm cyc}$ by additivity of the cycle count.
Proposition~\ref{prop:factor} proves the upper bound in
\eqref{eq:ggap}.

Conversely, prescribe $h$ in \eqref{eq:ggap}. Give $h$ cycles
the separate outputs $x'+\lambda y'$ at the chosen rational
coefficient. On each remaining cycle take no output, $x'$ alone,
or $(x',y')$. Each remaining one-parameter coordinate can be
ignored or demanded. These choices realize any additional rank
between zero and $n-2h$, including $k-h$. Each added piece has
$C=0$. A demanded scalar or $x'$ alone has a zero pair space,
and for $(x',y')$ the pair spaces are three distinct lines. The $h$ chosen
cycles contribute $c=\mu=h$, $f=0$. This proves attainment,
including coincidence when $h=0$.

For the dimension bound, let $d'=\dim(M\cap G_\lambda)$.
At an exception of size at least $h_0$ we have
$d'\ge(k+g-n)_++h_0$ by the two bounds involving $r$.
At fixed $\lambda$ the stratum of intersection dimension $d'$
has codimension $d'(n-k-g+d')$. Indeed choose the intersection,
the projection of $M$ modulo $G_\lambda$, and a lift of that
projection modulo the intersection. In local bases these are
two Grassmannian charts and a free linear map, with total dimension
\[
 d'(g-d')+(k-d')(n-g-k+d')+(k-d')(g-d').
\]
Subtract from $k(n-k)$ to obtain the codimension, which is at
least \eqref{eq:gcodim}. Taking the union over rational
coefficients proves the assertion by Theorem~\ref{th:rates}.
\end{proof}

For harmonic exceptions we can also compute the largest value
of $\chi$ in Theorem~\ref{th:threshold} from the observations
and $k$ alone. We order the sensors so that $\lambda=-1$.

\begin{proposition}\label{prop:fixedchi}
Fix $h_0\ge1$. Among targets of rank $k$ with $h\ge h_0$ at
$-1$, the possible pairs $(t,u)=(j_0,m_0-j_0)$ are exactly the
nonnegative integer pairs satisfying
\begin{equation}\label{eq:grange}
 \begin{gathered}
 t\ge h_0,\qquad t+u\le a_{\rm cyc},\qquad u\le\min_i\rho_i,\\
                  t+2u\le k,\qquad t+3u\le n-k .
 \end{gathered}
\end{equation}
Every such pair occurs with $h=r=t$.
\end{proposition}

\begin{proof}
We have $P_{\mathrm s}\subseteq D_{-1}$ by
\eqref{eq:compatible}, so $t\ge r\ge h$. A pair $(z,-z)$
belongs to $K_0$ precisely when $z\in L_0$. Indeed in a
representation $(z,-z)=(u_1+v_3,u_2+v_3)$ the triple
$(u_1,u_2,2v_3)$ belongs to $\cD$ in \eqref{eq:private}.
The converse uses the same formula. Hence the $m_0$ basis
directions of $A$ modulo $L_0$ give independent pairs modulo
$K_0$. In the decomposition of Lemma~\ref{lem:triple} only the
cycles contribute to $K/K_0$, one pair per cycle. This proves
$m_0\le a_{\rm cyc}$.

Write $r_i'=\dim P_i$. Projection of $\cD$ at $i$ has kernel
of dimension $\dim(S_j\cap S_l)\ge\tau$. Thus
$r_i'\le d_0-\tau$, and $r_i'\le\rho_i$ by the private lift.
Since the sum on $\prod_i P_i$ has kernel $\cD$,
\[
 u=\dim(A\cap P_{\mathrm s})-\dim L_0
 \le\dim(P_{\mathrm s}/L_0)=\sum_i r_i'-2d_0+\tau\le\min_i r_i'.
\]
In particular $k\ge\dim A=m_0+d_0-\tau\ge m_0+u$.

Lift the $m_0$ pairs above to cycles in the support. Their
vectors of cycle multipliers are independent, since a dependence
would put the corresponding combination of pairs in $K_0$.
Their $2m_0$ input directions therefore remain independent on
projection to the original cycle coordinates. Together with
private lifts of bases of $P_i$ they give a subspace of dimension
$2m_0+\sum_i r_i'$ with target image $A+P_{\mathrm s}$ of
dimension $t+\sum_i r_i'-d_0$. Consequently
$n-k\ge2m_0-t+d_0\ge t+3u$.

Conversely use $t$ cycles with difference targets. For each of
$u$ further cycles use one private input at each sensor, with
readings and target
\[
          (x',a_1'),\quad(y',a_2'),\quad(x'+y',a_3'),
              \qquad (x'-y'+a_1'-a_3',\,a_2'-a_3').
\]
The single spaces are the two axes and the diagonal, so
$P_{\mathrm s}=T$ and $L_0$ is the line of $(1,-1)$.
The cycle pair in the first direction supplements the
three-dimensional $K_0$ to $T^2$. Thus $A=J=C=T$, and this
piece contributes one to $m_0$ and zero to $j_0,h,r$.
The rank still needed lies between zero and the remaining
input dimension by \eqref{eq:grange}. Use the choices with
$C=0$ in Theorem~\ref{th:fixedreadings}, which contribute zero
to all four numbers. These dimensions add on direct sums.
\end{proof}

Suppose every pair in \eqref{eq:grange} with $h_0=1$
satisfies $t+2u\le8$. This test is invariant under permutation
and holds in particular when $\min(k,n-k)\le8$. Then for
\emph{every} target of rank $k$ the equality of each region with
either polyhedron is decided. In the absence of
an exception both are exact. At a harmonic exception only
$\cP_{\inn}$ is exact, and at any other exception both
inclusions are strict. This follows from $\chi=t+2u$ and
Theorems~\ref{th:rates} and~\ref{th:threshold}.

\section{Reading the inequalities on the support}\label{sec:graph}

The target description is convenient for comparison of systems.
For the entropy estimates we need to vary readings while keeping the
target fixed. We give the change of coordinates here, including
the relation with the rank of a matrix pencil.

\subsection{The graph of the target}
Regard $\ker F$ as a subspace of $W=W_1\oplus W_2\oplus W_3$.
Use the graph representation of \cite[Section~2.3]{Lu} with
\[
 P=W/\ker F,\qquad T\simeq\cX/\ker F\le P,\qquad
 D:P\longrightarrow P/T,\qquad Q=\dim(P/T).
\]
We identify $T$ with this copy, through $F$. Let $A_i:W_i\to P$
be the restriction of the quotient map, $U_i=\im A_i$ and
$y_i=A_ix_i$. In these coordinates the support, target and
zero-target subspace are
\begin{equation}\label{eq:graph}
 Y=\{y\in\textstyle\prod U_i:D\Sigma y=0\},\qquad
 \Sigma y=\sum_i y_i,\qquad N=\{y\in\textstyle\prod U_i:\Sigma y=0\}.
\end{equation}
Indeed any lifts of such a $y\in Y$ give a point of $\cX$.
Choosing linear sections of the $A_i$ identifies the original
support with $Y\times\prod_i\ker A_i$. We denote the extra
coordinates by $L$. In converses the sensors may use them.
In constructions it suffices to use $y$.

For distinct $i,j,l$ put
\begin{align*}
 C_{ij}&=U_i\cap U_j, & C_0&=U_1\cap U_2\cap U_3,\\
 H_i&=C_{ij}+C_{il}, & H&=C_{12}+C_{13}+C_{23},\\
 N_i&=\pr_iN=U_i\cap(U_j+U_l), & N_+&=N_1+N_2+N_3.
\end{align*}
The subspace $K_i=N\cap\ker\pr_i$ consists of opposite copies of
a vector of $C_{jl}$ at $j,l$. Write $K_H=\sum_iK_i$.
For use below,
\begin{equation}\label{eq:cancel}
 H_i=U_i\cap H,\qquad K_H=N\cap\textstyle\prod_i H_i,\qquad
 N_i+N_j=N_+=\bigcap_{a<b}(U_a+U_b).
\end{equation}
For the first identity subtract the two incident pair terms from
a vector of $H$ in $U_i$. The remaining term belongs to $C_0$.
For the second, one can cancel a component in $H_i$ by adding
elements of $K_j,K_l$, leaving only an element of $K_i$.
Any two $N_i$ span $N_+$ by the zero sum. In the quotient by
$N_+$ the images of the $U_i$ are independent, since from a
relation there one can first subtract terms in the $N_i$ and
then use \eqref{eq:graph}. This proves the last identity.

We will need the following ranks, mostly taken in $P/T$.
\begin{equation}\label{eq:ranks}
\begin{aligned}
 n_i&=\dim U_i,          & V_i&=DU_i,            & v_i&=\dim V_i,\\
 q_{ij}&=\dim DC_{ij}, & q_0&=\dim DC_0,\\
 q_i&=\dim DH_i,        & q&=\dim DH,\\
 \kappa_i&=\dim DN_i,  & \kappa&=\dim DN_+,     & \ell&=\kappa-q,\\
 g_i&=\dim(V_i+DH),     & w_i&=\dim(V_i+DN_+).
\end{aligned}
\end{equation}
We have $V_i+V_j=P/T$, since every reading at $l$ extends
to a supported tuple. For $\xi=[s:t]$ define
\begin{equation}\label{eq:pencil}
    E_\xi=\{D(s\nu_1+t\nu_2):\nu\in N\},\qquad
    e_\xi=\dim(E_\xi+DH)-q .
\end{equation}
In particular $E_{\xi_i}=DN_i$. We write $E_i,e_i$ at
the coordinate points. For noncoordinate $\xi$, the pair
copies $K_i$ give $DH\subseteq E_\xi$. For any two distinct
points,
\begin{equation}\label{eq:pairspan}
              E_\xi+E_{\xi'}=DN_+,\qquad e_\xi+e_{\xi'}\ge\ell.
\end{equation}
This follows by inverting the two coefficient rows.

\subsection{Two equivalent rank calculations}
The rank test in the observation coordinates takes a particularly
simple form. The maps $W_i\to W/\cX$ on a zero-target input are
the three maps $\nu\mapsto D\nu_i$ on $N$, after dropping $L$.
The span generated by zero-target changes with one reading zero
is $DH$ in this calculation. Thus $e_{[1:t]}$ is the rank of the
first map plus $t$ times the second map modulo that span.

\begin{lemma}\label{lem:rank}
For every real projective point,
\begin{equation}\label{eq:rankid}
                     \ell-2e_\xi=2\mu_\xi-c-f .
\end{equation}
If $B_i=n_i-a_i$ and $\beta=\sum_i B_i-Q$, the rows of
Table~\ref{tab:rows} are equivalent to
\begin{equation}\label{eq:savingrows}
\begin{aligned}
 B_i&\le v_i, & B_i+B_j&\le Q+q_{ij},\\
 \beta+B_i&\le q_0+\min(w_i+q_i,g_i+\kappa_i),&
 \beta&\le q+q_0+t,\qquad t=\frac{\ell+c+f}{2}-m .
\end{aligned}
\end{equation}
In particular the values of $t$ for $\out,\inn$ are
\[
 t_{\out}=\min(\ell/2,e_1,e_2,e_3),\qquad
 t_{\inn}=\min\{\ell/2,\min_{\xi\in\PP^1(\Q)}e_\xi\}.
\]
\end{lemma}

\begin{proof}
We first identify the target subspaces, then compute the ranks.
Throughout the proof put $d=\dim N$, $c'_{ij}=\dim C_{ij}$,
$c'_0=\dim C_0$.

\pa{Step 1. The cycle in the graph}
We have $S_i=U_i\cap T$, $S_{ij}=(U_i+U_j)\cap T$,
and
\begin{equation}\label{eq:kgraph}
       K=T^2\cap\{(u_1+u_3,u_2+u_3):u_i\in U_i\}.
\end{equation}
Indeed membership of the two sums in $T$ is precisely the
support condition for all inputs in \eqref{eq:lift}.
It follows that $Z_i=T\cap(U_i+C_{jl})$, including $i=3$
by taking equal sums. Hence
\[
          C=T\cap N_+,\qquad J=T\cap H,\qquad P_0=T\cap C_0 .
\]
For $J$, if $z=u_1+c_{23}=u_2+c_{13}$, then
$u_1-c_{13}=u_2-c_{23}\in C_{12}$. The reverse inclusion follows
from the two representations of any element of $H$.
The identity for $C$ is \eqref{eq:cancel}.

\pa{Step 2. The quotient by pair cancellations}
Write $V=N/K_H$. Projection identifies $V$ with each $N_i/H_i$,
since the kernel on $N$ is $K_i$ and $\pr_iK_H=H_i$.
The three pair copies have as their only dependencies the
cyclic copies of $C_0$, by comparing components. Thus
\begin{equation}\label{eq:dims}
\begin{aligned}
 \dim V&=d-\sum_{i<j}c'_{ij}+c'_0,&
 \dim H&=\sum_{i<j}c'_{ij}-2c'_0,\\
 \dim N_i&=d-c'_{jl},&
 \dim N_+&=2d-\sum_{i<j}c'_{ij}.
\end{aligned}
\end{equation}
The last equality follows by adding $N_1,N_2$ with intersection
$C_{12}$. The formula for $H$ follows by adding $H_i,C_{jl}$
with intersection $C_0$.

Consequently $N_+/H$ is identified with $V^2$ using $N_1,N_2$
as axes. The three components of a relation in $N$ are represented
there by $(v,0),(0,v),(-v,-v)$, where $v$ is its class in $V$.
Let $z\in C$ have image $(u,v)$. Then
\begin{equation}\label{eq:slice}
                       z\in Z_{[s:t]}\quad\Longleftrightarrow\quad
                       sv=tu .
\end{equation}
In fact in \eqref{eq:kgraph} all contributions for $(sz,tz)$
belong to $N_+$, by independence modulo $N_+$. The third
contribution must have first and second coordinates $tu,sv$
and lie on the diagonal. Conversely, equality of these coordinates
gives lifts modulo $H$. Any two residuals in $H$ can be corrected
exactly, since a pair intersection allows either pair of scalar
coefficients using the two independent readings on that pair.

The kernel of $N_+/H\to DN_+/DH$ is the image of $C/J$.
The pencil member is the image of $v\mapsto(sv,tv)$ in this
last quotient. By \eqref{eq:slice},
\[
                \ell=2\dim V-c+f,\qquad
                e_\xi=\dim V-\mu_\xi+f .
\]
This proves \eqref{eq:rankid}.

\pa{Step 3. The length bounds}
The single and pair bounds follow from $V_i+V_j=P/T$ and
$S_i\cap S_j=T\cap C_{ij}$. For the total use
$\sum_i n_i-Q=\dim Y=k+d$ and, by \eqref{eq:dims},
\[
                  d-(\kappa+q)/2-q_0=\tau+(c+f)/2.
\]
For the two expressions at $211$ the required dimensions are
\begin{align*}
 \dim(S_{ij}\cap S_{il})&=n_i+d-c'_{ij}-c'_{il}-w_i,&
 \dim(S_i\cap J)&=c'_{ij}+c'_{il}-c'_0-q_i,\\
 \dim Z_i&=n_i+c'_{jl}-c'_0-g_i,&
 \dim(S_i\cap C)&=d-c'_{jl}-\kappa_i .
\end{align*}
Here $(U_i+U_j)\cap(U_i+U_l)=U_i+N_j=U_i+N_+$,
as is seen by comparing two expressions for a vector in the
intersection. Also $U_i+C_{jl}=U_i+H$.
Substitution gives \eqref{eq:savingrows}.
\end{proof}

\section{A converse for the stochastic encoders}\label{sec:entropy}

A word may distinguish many inputs with the same target. The
converse compares the information spent in these directions with
the information in each of the three words. We retain the stochastic
kernels, so that bits of private randomization are accounted for
separately. We also allow conditioning on an event of small probability.

\subsection{Changes of law and information in a word}
Fix a policy and write $\gamma$ for its joint law, including the
input and decoder output. Let $\nu$ have bounded density relative to
$\gamma$ and write $d_*=\KL(\nu\Vert\gamma)$ in bits. There is no
fixed upper bound on the density in this notation. Fix any order
of the sensors, and let $M_{<i}$ denote the preceding words. Use
\begin{equation}\label{eq:charges}
 \begin{aligned}
   R_i^\nu&=\mi_\nu(y;M_i\mid M_{<i},L),\\
   j_i&=\log\frac{q_i^{\rm enc}(M_i\mid x_i)}
                       {\gamma(M_i\mid M_{<i},L)},
 \end{aligned}
\end{equation}
where $q_i^{\rm enc}$ is the original encoding kernel. In particular
$\sum_i R_i^\nu=\mi_\nu(y;M\mid L)$ and $\E_\gamma j_i=R_i^\gamma$.
The arguments allow the decoder to use any independent private
randomness in the original experiment.

We first record how divergence controls each error term.
For a nonnegative variable $Z$ with $\E_\gamma 2^Z<\infty$,
\begin{equation}\label{eq:tilt}
               \E_\nu Z\le d_*+\log\E_\gamma 2^Z ,
\end{equation}
by Jensen's inequality with the density ratio.
All fixed Gaussian coordinates have second moments $O(1+d_*)$
under $\nu$. Every fixed linear image of the input, expressed on
its support, has differential entropy of absolute value
$O(1+d_*)$. For the lower bound subtract the divergence from the
Gaussian cross entropy, and for the upper bound use the second
moment. The same bounds hold on linear fibers given other linear
images, using linear coordinates there. When Gaussian conditional
covariances are nonsingular we use Lebesgue measure on the
variable coordinates. A space of dimension zero contributes zero
entropy.

Under \eqref{eq:mse} the expected value of
$\log(1+2^b\|\widehat v-Fx\|)$ under $\nu$ is $O(1+d_*)$ by
\eqref{eq:tilt}. Consequently in $s$ variable coordinates the
differential entropy of the projected estimation error, also
conditionally on any available data, is at most
\begin{equation}\label{eq:errorent}
                         -sb+O(1+d_*) .
\end{equation}
Indeed nonnegativity of divergence to the trial density
proportional to $2^{sb}(1+2^b\|z\|)^{-s-1}$ gives this bound.
For this upper bound a singular conditional law contributes
$-\infty$. For an integer error in mesh units,
the corresponding trial masses give an entropy bound $O(1+d_*)$.
Whenever the actual estimate is used under $\nu$ we allow a further
cost $d_*$ for its conditional information about the input given
the words and any input data. Indeed its design kernel depends
only on the words, and the conditional divergence from that
kernel is at most $d_*$ on average. In particular
\begin{equation}\label{eq:targetinfo}
                \mi_\nu(Fx;M\mid L)\ge kb-O(1+d_*).
\end{equation}

\begin{theorem}\label{th:charges}
For all $z$ in Table~\ref{tab:rows} and every order in
\eqref{eq:charges},
\begin{equation}\label{eq:robust}
                     z\cdot R^\nu\ge b\,b_z(m_{\out})-O(1+d_*).
\end{equation}
There are constants $C,\eta>0$ depending only on the fixed model
such that for all $u\ge0$
\begin{equation}\label{eq:tails}
 \Prb_\gamma\{z\cdot j<b\,b_z(m_{\out})-u\}
   +\Prb_\gamma\{z\cdot(\ell_i)_i<b\,b_z(m_{\out})-u\}
                                  \le C2^{-\eta u}.
\end{equation}
\end{theorem}

We give the proof in the next two subsections. In this section
$X\loe Y$ means $X\le Y+O(1+d_*)$, $X\goe Y$ means $Y\loe X$,
and $X\equalc Y$ means both inequalities. With the original law they allow $O(1)$, uniformly in
the policy and $b$. All subspaces in this calculation are fixed.

\subsection{Information along a subspace}
Use $\nu$ throughout and abbreviate
$h_i=\HH_\nu(M_i\mid y_i,L)$. For $B\le Y$ write $y\bmod B$
for the quotient coordinate and put
\[
 \mathcal I_I(B)=\HH_\nu(M_I\mid y\bmod B,L)-\sum_{i\in I}h_i .
\]
For $\mathcal I_{[3]}$ we drop the subscript. Here and in the
following comparisons the informations are finite. The original
word entropies are bounded by the mean lengths, and a bounded
change of law preserves this finiteness.

At fixed $y,L$ the design law of the words is a product.
The relative entropy chain rule therefore gives
\begin{equation}\label{eq:conddefect}
 0\le\sum_{i\in I}h_i-\HH_\nu(M_I\mid y,L)\le d_* .
\end{equation}
Indeed the difference is the average conditional divergence to
the product of the new local kernels given $y_i,L$. Using the
old kernels can only increase that divergence.
Thus $\mathcal I_I(B)$ differs by at most $d_*$ from
$\mi_\nu(y;M_I\mid y\bmod B,L)$. Also
\begin{equation}\label{eq:localcharge}
    R_i^\nu=\HH_\nu(M_i\mid M_{<i},L)-h_i+O(d_*).
\end{equation}
In fact the nonnegative differences
$h_i-\HH_\nu(M_i\mid y,L,M_{<i})$ sum to the defect in
\eqref{eq:conddefect} for $I=[3]$.

We use $\mathcal I_i^{\rm loc}(A)=
\HH_\nu(M_i\mid y_i\bmod A,L)-h_i$ for $A\le U_i$. For any
$I$ the analogous expression using $y_I\bmod\pr_I B$ in place
of $y\bmod B$ differs from $\mathcal I_I(B)$ by $O(1+d_*)$.
Indeed the conditional mutual information of $y_I$ with $y\bmod B$
given $y_I\bmod\pr_I B,L$ is $O(1+d_*)$ by the prior fiber
calculation. The residual image in both conditionings is
$\pr_I B$. The extra dependence of $M_I$ after $y_I,L$ are
specified costs at most $d_*$ by the design kernels.

Define
\begin{equation}\label{eq:phi}
    \phi(B)=b\dim B-\mathcal I(B),\qquad
    \phi_i(A)=b\dim A-\mathcal I_i^{\rm loc}(A).
\end{equation}
Every increment for nested subspaces is at most $b$ times the
dimension increment. Both functions are supermodular up to the
allowed error, for example
\begin{equation}\label{eq:super}
       \phi(B)+\phi(B')\loe\phi(B+B')+\phi(B\cap B').
\end{equation}
In fact the two quotients conditioned on $y\bmod(B+B'),L$ have
prior mutual information $O(1+d_*)$ because the map from $B+B'$
to the two quotient fibers is onto their product. Together they
specify $y\bmod(B\cap B')$. Writing the quotients as $X,X'$ and the conditioning as $Z$,
we have
\[
  \HH(M\mid X,Z)+\HH(M\mid X',Z)-\HH(M\mid Z)
      -\HH(M\mid X,X',Z)=\mi(X;X'\mid M,Z)-\mi(X;X'\mid Z).
\]
The right side is bounded below by $-O(1+d_*)$, proving
\eqref{eq:super}. The local argument is identical.
Moreover,
\begin{equation}\label{eq:local}
                  \phi(B)\loe\phi(B\cap N).
\end{equation}
Indeed the difference is $b\dim\Sigma B-
\mi_\nu(M;\Sigma y\mid y\bmod B,L)$. Use the prior entropy on
$\Sigma B$, \eqref{eq:errorent}, and the decoder comparison.
In particular, for $B_i^*=n_i b-R_i^\nu$,
\begin{equation}\label{eq:budget}
        \sum_i B_i^*-Qb\equalc\phi(Y)\loe\phi(N).
\end{equation}

For $G\le N$ put
\begin{equation}\label{eq:loss}
 \begin{split}
  D_i(G)&=\phi_i(\pr_iG)-\phi(G)+\phi(G\cap K_i)\\
        &\equalc\mi_\nu(y_i;M\mid M_i,y\bmod G,L)\goe0 .
 \end{split}
\end{equation}
The dimensions cancel. Given $y\bmod G$, revealing $y_i$ specifies
$y\bmod(G\cap K_i)$. Subtract the information in the single
word using the projection comparison and \eqref{eq:conddefect}.

The next inequality applies to several products of local spaces.
Let $A_i'\le U_i$, $B=Y\cap\prod_i A_i'$, $G=B\cap N$, and
$q_B=\dim D(\sum_i A_i')$. If $\pr_iG=A_i'$ for every $i\notin I$,
then
\begin{equation}\label{eq:restrict}
 \sum_{i\in I}R_i^\nu\goe
 b\Big(\sum_{i\in I}\dim A_i'-q_B\Big)
 +(2-|I|)\phi(G)
 +\sum_{i\notin I}\big(D_i(G)-\phi(G\cap K_i)\big).
\end{equation}
To prove it, $\mathcal I(B)\goe b\dim B-\phi(G)$ by
\eqref{eq:local}. For each outside word the corrected entropy is
\[
     \mathcal I_{\{i\}}(B)\equalc
       b\dim A_i'-\phi(G)+\phi(G\cap K_i)-D_i(G)
\]
by \eqref{eq:loss}. Subtract these single-word quantities from
the joint one. The difference is at most
$\HH_\nu(M_I\mid M_{I^c},L)-\sum_{i\in I}h_i$, which is at most
$\sum_{i\in I}R_i^\nu$ by the chain rule and \eqref{eq:conddefect}.
This proves \eqref{eq:restrict}.

\subsection{Pair cancellations and the three coordinate tests}
We now apply \eqref{eq:restrict} to bound the savings
in \eqref{eq:savingrows}. The calculations also identify the
slack needed at a rational exception.

\begin{proof}[Proof of Theorem~\ref{th:charges}]
We bound $\phi$ on successively larger subspaces of $N$, and
then use the local words to obtain the remaining inequalities.

\pa{Step 1. Cancellations on pairs}
Put $\theta_i=\phi(K_i)$. With $I=\varnothing$,
\eqref{eq:restrict} implies
\begin{equation}\label{eq:empty}
        2\phi(G)-\sum_i\phi(G\cap K_i)\loe bq_B .
\end{equation}
Taking $A_i'=0$, $A_j'=A_l'=C_{jl}$ gives
$\theta_i\loe bq_{jl}$. The same argument with $C_0$ bounds
$\phi$ by $bq_0+O(1+d_*)$ on any pair copy of $C_0$.
For $(A_i',A_j',A_l')=(H_i,C_{ij},C_{il})$ one has
$G=K_j+K_l$, and $G\cap K_i$ is such a copy of $C_0$.
Since $K_j\cap K_l=0$, \eqref{eq:super} gives
$\phi(G)\goe\theta_j+\theta_l$. Thus
\begin{equation}\label{eq:theta}
 \theta_i\loe bq_{jl},\qquad
 \theta_j+\theta_l\loe b(q_i+q_0),\qquad
 \phi(K_H)\goe\sum_i\theta_i-bq_0 ,
\end{equation}
where the last inequality uses \eqref{eq:super} once more with
$K_i$. Next take all $A_i'=H_i$, then all $A_i'=N_i$.
By \eqref{eq:cancel} the respective spaces $G$ are $K_H,N$, so
\[
 2\phi(K_H)\loe bq+\sum_i\theta_i,\qquad
 2\phi(N)\loe b\kappa+\sum_i\theta_i .
\]
It follows that
\begin{equation}\label{eq:base}
 \sum_i\theta_i\loe b(q+2q_0),\quad
 \phi(K_H)\loe b(q+q_0),\quad
 \phi(N)\loe b(q+q_0+\ell/2).
\end{equation}

\pa{Step 2. One or two sensors}
For $I=\{i,j\}$ take $A_i'=U_i,A_j'=U_j,A_l'=N_l$.
For $I=\{i\}$ take $A_i'=U_i$, and use successively
$(0,0),(H_j,H_l),(N_j,N_l)$ at the other sensors. The last
three $G$ are $0,K_H,N$, by \eqref{eq:cancel}, and the outside
projections in \eqref{eq:restrict} are full. We obtain
\begin{equation}\label{eq:alloc}
\begin{aligned}
 B_i^*+B_j^*&\loe bQ+\theta_l-D_l(N),\\
 B_i^*&\loe bv_i,\\
 B_i^*&\loe bg_i-\phi(K_H)+\theta_j+\theta_l,\\
 B_i^*&\loe bw_i-\phi(N)+\theta_j+\theta_l-D_j(N)-D_l(N).
\end{aligned}
\end{equation}

\pa{Step 3. A fixed sensor coordinate}
First we show that
\begin{equation}\label{eq:coord}
      \phi(N)\loe b\kappa_i+\theta_i,\qquad
      \phi(N)\loe b(q+e_i+q_0).
\end{equation}
For $G=N\cap\ker(D\pr_i)$, the space $\pr_iG$ can be varied
at $i$ alone in $Y$. On that subspace the target is injective.
Thus $\phi_i(\pr_iG)\loe0$ by \eqref{eq:local} and the projection
comparison, since all other readings are fixed. By \eqref{eq:loss}
we have $\phi(G)\loe\theta_i$, and $\codim_N G=\kappa_i$.

For the second bound take
$(A_i',A_j',A_l')=(N_i,C_{jl},0)$. Their dimensions sum to
$\dim N$ and $q_B\le q+e_i$. We claim
\[
 \mathcal I(B)\loe
 \mathcal I_{\{i\}}(N)+\mathcal I_{\{j\}}(K_i)\loe\mathcal I(N).
\]
The first inequality follows by subadditivity, projection onto
$N_i,C_{jl}$, and monotonicity of conditional word entropy as the
space of variation increases. The last word has its reading fixed.
For the second inequality, $y\bmod K_i$ specifies $y\bmod N$
and $y_i$. At fixed $y_i,L$ the dependence of $M_i$ on the other
readings and words costs at most $d_*$ by the product design.
Thus conditioning $M_j$ also on $M_i$ at $y\bmod K_i,L$ costs
at most $d_*$. We can now use the chain rule on $N$, with any
remaining word contributing at least $-d_*$ after correction.
This proves the claim. Consequently
$\phi(N)\loe b(q+e_i)+\phi(B)$. But $B\cap N$ is a pair copy
of $C_0$, so \eqref{eq:local} gives the second inequality
in \eqref{eq:coord}.

\pa{Step 4. Assembly and tails}
The total bound follows from \eqref{eq:budget},
\eqref{eq:base} and \eqref{eq:coord}. The pair and single bounds
are in \eqref{eq:alloc} and \eqref{eq:theta}. For $211$ the last
two single bounds in \eqref{eq:alloc} give
\begin{align*}
 \phi(N)+B_i^*&\loe b(w_i+q_i+q_0),\\
 \phi(N)+B_i^*&\loe bg_i+\phi(N)-\theta_i+bq_0
                       \loe b(g_i+\kappa_i+q_0).
\end{align*}
Here we used the last inequality in \eqref{eq:theta} and
\eqref{eq:coord}. Lemma~\ref{lem:rank} proves \eqref{eq:robust}.

Finally
\begin{equation}\label{eq:payment}
 R_i^\nu\le \E_\nu j_i+d_*,\qquad
 R_i^\nu\le \HH_\nu(M_i)\le \E_\nu\ell_i .
\end{equation}
For the first inequality compare the two kernels in
\eqref{eq:charges} with those under $\nu$. The conditional divergence
in the numerator is at most $d_*$ and the denominator divergence
is subtracted. The last inequality is Kraft's inequality. Condition
$\gamma$ on either shortfall event in \eqref{eq:tails} when it
has positive probability. Its divergence is the negative log
probability. By \eqref{eq:robust} and \eqref{eq:payment},
$u\le O(1+d_*)$, proving \eqref{eq:tails}.
\end{proof}

In particular the converse already holds for each chain of
conditional informations $R_i^\gamma$. At a positive price at
which the outer cost is reached to within $o(b)$, little of the
length can be spent on private randomness or on redundant messages.
Indeed
\begin{equation}\label{eq:rigidity}
\begin{split}
 \sum_i(R_i-R_i^\gamma)={}&
 \sum_i(R_i-\HH_\gamma(M_i))+\sum_i\HH_\gamma(M_i\mid x_i)\\
 &+\sum_i\HH_\gamma(M_i)-\HH_\gamma(M)
                      +\mi_\gamma(M;L).
\end{split}
\end{equation}
Each $R_i-R_i^\gamma$ and each of the four grouped terms is
nonnegative. Weighting \eqref{eq:robust} by the coefficients of
\eqref{eq:price} and using $\min p_i>0$ proves that all four terms
are $o(b)$ in this case. A bounded excess gives bounded terms.

\section{Achieving the bounds}\label{sec:construction}

We next compute the cost of a family of codes. Its rational rank
conditions are those of \cite[Definition~2.3]{Lu}. We vary the
set of allowable coefficient lines to separate the price calculation
from the metric issue of distinguishing nearby real sums.

\subsection{Eliminating the auxiliary weights}
For $\mathcal L$ we take either the three lines
$\xi_1,\xi_2,\xi_3$ in $\R^2$, all rational lines, or all real
lines. Adjoining the zero subspace and the plane gives
$\widehat{\mathcal L}$.
For a member $B$ of this set use $E_B$ from \eqref{eq:pencil},
with $E_0=0$ and $E_{\R^2}=DN_+$. Define
\[
 t_{\mathcal L}=\min\{\ell/2,\min_{\xi\in\mathcal L}e_\xi\},
 \qquad m_{\mathcal L}=(\ell+c+f)/2-t_{\mathcal L}.
\]
Let $\cS$ be the seven nonempty subsets of $[3]$, and put
$U_S=\bigcap_{i\in S}U_i$, using $U_{\{i\}}=U_i$.
We seek eight nonnegative real weights $u,(z_S)_{S\in\cS}$ such that
\begin{align}
 B_i=n_i-a_i&\le u+\sum_{S\ni i}z_S,\label{eq:weights}\\
 (\dim B)u+\sum_{S\in\mathcal A}z_S
   &\le\dim\Big(E_B+\sum_{S\in\mathcal A}DU_S\Big)
    \quad(B\in\widehat{\mathcal L},\ \mathcal A\subseteq\cS).
       \label{eq:weightpoly}
\end{align}
For rational lines this is the earlier program, since the possible
pairs of contributions whose sum belongs to $U_3$ are precisely
$(\nu_1,\nu_2)$ for $\nu\in N$. In \cite[Proposition~B.1]{Lu}
and \cite[Corollary~9.10, (9.47), pp.~65--66]{Singular} the
same $z_*=u$ must work for all permutations of $100,110,211,111$
at a given budget. At vertices of the three-sensor cut polyhedron,
\cite[Theorem~9.9]{Singular} proves necessity of the program
even for subsequential attainment. To eliminate $u$ we
choose one value attaining all the bounds needed at a given
price, as in \eqref{eq:uchoice}. We do this for each of the
three choices of lines. The coordinate lines give $m_{\out}$
and the rational lines give $m_{\inn}$ by Lemma~\ref{lem:rank}.

\begin{proposition}\label{prop:eliminate}
The budgets in \eqref{eq:weights}--\eqref{eq:weightpoly} form
$\cP(m_{\mathcal L})$, with minimum price $C_{m_{\mathcal L}}(p)$
for every $p\ge0$.
\end{proposition}

\begin{proof}
At fixed $u$ put
\[
 [A]_u=\min_{B\in\widehat{\mathcal L}}
              \big(\dim(DA+E_B)-u\dim B\big),\qquad
 r_u(\mathcal A)=\Big[\sum_{S\in\mathcal A}U_S\Big]_u .
\]
Feasibility of $u$ alone means $[0]_u=0$. For such $u$ the function
$r_u$ is increasing and submodular. Indeed, for two minimizing
subspaces use their sum for the union of the collections and
their intersection for the intersection of the collections.
The image for the union is the sum of the two images, and the
image for the intersection is contained in the intersection of
the images. Dimensions of the subspaces $B$ satisfy the modular
identity. This proves the assertion.

Order $S$ by decreasing $p(S)=\sum_{i\in S}p_i$ and assign to
$z_S$ the successive increments of $r_u$ on prefixes. Submodularity
gives all subset inequalities, since each increment on a prefix
is at most the corresponding increment restricted to a subset.
All prefixes are tight. Summation by parts now proves optimality
for the weighted savings. This is the greedy calculation used
in \cite[Appendix~B]{Lu}. For $p_i\ge p_j\ge p_l$ the only further
comparison needed to order the subsets is $p_i$ versus $p_j+p_l$.
An order from the interior of either range remains valid on its
closure.

In the notation of \eqref{eq:savingrows} the fixed-$u$ maxima are
as follows.
\begin{equation}\label{eq:greedy}
\begin{array}{c|l}
 \text{saving}&\text{maximum}\\ \midrule
 B_i&\min(v_i,w_i-u)\\
 B_i+B_j&Q+[C_{ij}]_u\\
 \beta+B_i&g_i+\min(u,w_i-g_i)+[H_i]_u+[C_0]_u\\
 \beta&u+[H]_u+[C_0]_u
\end{array}
\end{equation}
To verify the table, for an integer price sum the values of
$r_u$ on $\{S:p(S)\ge d\}$ for $1\le d\le\sum_i p_i$, and add
$u\sum_i p_i$. Two singletons give $Q-2u$.
The thresholds with just one singleton in these computations
span either $U_i$ or $U_i+H$. Their brackets are respectively
$\min(v_i-u,w_i-2u)$ and $\min(g_i-u,w_i-2u)$, since $E_i\subseteq V_i$
and every other line completes $V_i$ to $V_i+DN_+$ by
\eqref{eq:pairspan}. The remaining thresholds for $110$ span
$C_{ij}$, those for $211$ span $H_i,C_0$, and those for $111$
span $H,C_0$. Subtraction of $Q$ where appropriate gives
\eqref{eq:greedy}.

The zero subspace gives $[A]_u\le\dim DA$. In addition,
\[
 [H_i]_u\le\min(q_i,\kappa_i-u),\qquad
 u+[H]_u=q+\min\{u,\ell-u,\min_{\xi\in\mathcal L}e_\xi\}.
\]
Thus \eqref{eq:greedy} implies \eqref{eq:savingrows} for
$t=t_{\mathcal L}$. It remains to attain the relevant three
bounds simultaneously. Put
\begin{equation}\label{eq:uchoice}
 c_i^*=w_i-g_i,\qquad z=\min(c_i^*,\kappa_i-q_i),\qquad
 u=\begin{cases}
 z,&p_i\ge p_j+p_l,\\
 \max(t,z),&p_i<p_j+p_l .
 \end{cases}
\end{equation}
The relations $DH_i\subseteq E_i\cap DH$, $E_i\subseteq V_i$ and
\eqref{eq:pairspan} imply
\begin{equation}\label{eq:easy}
 g_i\ge q+e_i,\quad e_i\le\kappa_i-q_i,\quad
 c_i^*\le\ell-e_i,\quad c_i^*\le e_\xi\quad(\xi\ne\xi_i).
\end{equation}
For the last two inequalities add $DN_+$ to $V_i+DH$ and measure
the dimension increase.

\pa{Case 1. $u\le t$}
Every $A\subseteq H$ has $[A]_u=\dim DA$, since the line
images add at least $e_\xi$ modulo $DH$ and the plane adds $\ell$.
This includes $[0]_u=0$. Also $\min(u,c_i^*)=z$, since
$z<c_i^*$ would imply $z\ge e_i\ge t$. The $110$ and $211$
maxima in \eqref{eq:greedy} therefore attain the corresponding
bounds in \eqref{eq:savingrows}. If $p_i\ge p_j+p_l$ we have
$u=z\le w_i-v_i$, giving the single bound. Otherwise $u=t$,
giving the total bound.

\pa{Case 2. $u>t$}
By \eqref{eq:easy} necessarily $u=z$ and $t=e_i<\ell/2$.
For every other line $e_\xi\ge\ell-e_i\ge u$, and
\[
        \kappa-2u\ge q+e_i-u\ge\kappa_i-u\ge q_i .
\]
Since $DH_i\subseteq E_i$, all brackets of subspaces of $H_i$
are unmodified, including $[0]_u,[C_0]_u,[C_{ij}]_u$.
Also $[H]_u=q+e_i-u$. Thus the same maxima are attained
in both price ranges.

The coefficients in \eqref{eq:price} decompose $p$ into the
three indicated normals in either range. The common greedy order
attains the needed bounds simultaneously, also in the presence
of ties by using an order from the appropriate closed cone.
The feasible weights are compact, since the constraints bound
each weight and only finitely many different rank values occur.
The corresponding budget set is closed, convex and upward closed.
Equality of minima for all nonnegative normals proves equality of
the two sets by separation.
\end{proof}

\subsection{From offsets to prefix words}
We use finite sets $\mathcal A_i\subset U_i$ of offsets of norm
$O(N_*)$, for a scale $N_*$ tending to infinity. For differences
$\delta_i$ of two offsets at sensor $i$ require
\begin{equation}\label{eq:separate}
          \|D\textstyle\sum_i\delta_i\|>1
                   \quad\text{or}\quad \sum_i\delta_i=0 .
\end{equation}
In particular distinct local offsets have distance bounded below
by a positive constant. The translate construction of
\cite[Section~3.1]{Lu} then gives uniform error $O(N_*^{-1})$ with
\begin{equation}\label{eq:prefix}
                  R_i\le n_i\log N_*-\log|\mathcal A_i|+O(1).
\end{equation}
We detail the argument because we will also use the code when the
discrepancy $D\Sigma y$ is known to the decoder and can vary.

The sensors use fixed coordinates. Each sends the integer floors
by signs and unary magnitudes and quantizes the fractional parts by
taking floors after multiplication by $N_*$. Dilate every offset by a common constant $C_1$ and
round in local coordinates. For sufficiently large $C_1$ the
rounded offsets are distinct. An integer translation from a box
containing all differences between possible indices and rounded
offsets hits a given index with probability at least
$c_i|\mathcal A_i|N_*^{-n_i}$ for fixed $c_i>0$. A greedy choice
of translations covers at least this fraction of the remaining
mass each time. The index of the first hit, starting from zero,
has mean $O(N_*^{n_i}/|\mathcal A_i|)$. The sensor transmits its
quotient by a power of two comparable to
$\max(1,N_*^{n_i}/|\mathcal A_i|)$ in unary with a terminator and
the remainder in fixed width. This is a nonempty prefix word after
concatenation with the integer report. Zero-mass indices can be
covered at the end. Bounded first moments of the readings suffice
for \eqref{eq:prefix}.

At equal words a difference of readings, multiplied by $N_*$,
has form $C_1(\delta_i)_i+O(1)$. If both discrepancies coincide,
or differ by at most a prescribed constant times $N_*^{-1}$,
then $\|D\sum\delta_i\|\le1$ by increasing $C_1$ once.
Equation~\eqref{eq:separate} gives target diameter $O(N_*^{-1})$.
One can quantize the given discrepancy at this same precision
and choose one representative for each nonempty class, so only
countably many choices are needed. With nonzero discrepancy we
use the sum in $P$ and, if necessary, apply a fixed linear map to it.

\subsection{A bounded overhead when the real ranks suffice}
For all real lines a uniform lower bound on the relevant singular
values is available by compactness. We use a fixed number of random
generators, with alphabet sizes depending on $b$.

\begin{lemma}\label{lem:offsets}
Assume \eqref{eq:weights}--\eqref{eq:weightpoly} for all real lines.
There are sets satisfying \eqref{eq:separate} at $N_*=2^b$ with
\[
     \log|\mathcal A_i|\ge b\Big(u+\sum_{S\ni i}z_S\Big)-O(1).
\]
\end{lemma}

\begin{proof}
Fix an integer $m>Q+3$ and a sufficiently large constant $A_*$.
Take
\[
        L_S=\lfloor 2^{bz_S/m}/A_*\rfloor,\qquad
        L_*=\lfloor 2^{bu/m}/A_*\rfloor,
\]
omitting any alphabet of size less than two.
For each $S$ choose $m$ independent vectors in $U_S$, uniformly
in a ball of radius $N_*/(mL_S)$. Each sensor in $S$ uses a
separate digit from $0$ to $L_S-1$ on each vector. Independently
choose $m$ vectors $\nu$ uniformly in the ball in $N$ of radius
$N_*/(mL_*)$. Each sensor uses its own digits from $0$ to $L_*-1$
on the corresponding components of these vectors. The offsets
are the local sums of these contributions. We estimate the probability
of a failure first for the subset generators, then in a quotient
for the two possible positive ranks of the relation coefficients.

In a difference of two offset sums the coefficients of type $S$
form an integer list of length $m$ bounded by $3L_S$ in absolute
value. For the relations we subtract the third coefficient from
the other two, using $\nu_3=-\nu_1-\nu_2$. We obtain $m$ integer
rows with two entries of magnitude at most $2L_*$. Zero lists
and rows give zero total difference. A change of digits at a
single sensor always gives at least one nonzero list or row.
It suffices to bound by less than one the probability of any
nonzero array with projected total in the unit ball.

\pa{Step 1. The nonzero subset lists}
Fix the collection $\mathcal A$ of types with nonzero lists,
$W'=\sum_{S\in\mathcal A}DU_S$, $d=\dim W'$ and
$w=\sum_{S\in\mathcal A}z_S$. Given all relation generators,
the following bound for the sum of probabilities in $W'$ is
uniform in the center of the ball.
\begin{equation}\label{eq:subsets}
         C N_*^{-d}\prod_{S\in\mathcal A}L_S^m
             \le C A_*^{-m|\mathcal A|} N_*^{w-d}.
\end{equation}
Here and throughout the proof $C$ may change and is independent
of $A_*,b$. To see the estimate, group the largest coefficient
of each list in absolute value into $[s_S,2s_S)$ with $s_S$ dyadic.
There are at most $\prod_S(C s_S)^m$ lists. Retain a generator at
a largest coefficient of each type, conditioning on the others.
Their combined linear map onto $W'$ from unit balls has least
output singular value at least a constant times
$N_*\min_S(s_S/L_S)$, by surjectivity before scaling.
Integration in singular vector coordinates therefore bounds the
probability by $C N_*^{-d}\prod_S(C L_S/s_S)^d$.
Summing the geometric series gives \eqref{eq:subsets}, since
$m>d$. The empty collection contributes one. If all rows vanish
then $w\le d$ suffices.

\pa{Step 2. Two independent rows}
Project the relation contributions modulo $W'$ and put
$k'=\dim((DN_++W')/W')$. For rows spanning the plane let
$[s,2s)$ contain the largest absolute two-row determinant,
again with $s$ dyadic. There are at most
$C L_*^4(Cs)^{m-2}$ arrays of this kind. Indeed, after choosing
a pair giving the largest determinant, all other rows have
coordinates in $[-1,1]^2$ in its basis. The number of integer
points in this parallelogram is at most nine times the determinant
in absolute value, by counting cosets of the lattice generated by
the pair. The product of the two singular values of the selected matrix
is at least $s$ and the larger is $O(L_*)$. Thus the smaller
is at least $c's/L_*$. The corresponding generators give
probability at most
$C(L_*^2/(sN_*))^{k'}$ in the quotient. Here we used the fixed
surjection from two copies of $N$ induced by the first and
second component maps. Since $m-2>k'$, summing for $s=O(L_*^2)$
gives at most
\[
          C L_*^{2m}N_*^{-k'}\le
                 C A_*^{-2m}N_*^{2u-k'}.
\]
Multiplication by \eqref{eq:subsets} is legitimate since we
tested the quotient first and the latter bound is uniform in
the translation in $W'$. Now $w+2u\le d+k'$ by
\eqref{eq:weightpoly}.

\pa{Step 3. Rows on a line}
Let $\rho$ be the minimum over real unit directions $(s,t)$
of the rank of $\nu\mapsto D(s\nu_1+t\nu_2)\bmod W'$.
Then $w+u\le d+\rho$. For $\rho>0$ the $\rho$th singular value
has a strictly positive minimum. Fix a primitive integer direction
of maximum absolute entry $H'$ and group the largest absolute
row multiplier in $[s,2s)$, now using $s$ for a dyadic magnitude.
There are at most $(Cs)^m$ choices of multipliers. The row at
that maximum gives probability at most
$C(L_* /(sH'N_*))^\rho$, also valid for $\rho=0$.
Since $s\le 2L_*/H'$ and $m>\rho$, summation gives
$C (L_*/H')^m N_*^{-\rho}$ per direction. There are $O(H')$
primitive directions at height $H'$. The total is at most
$C A_*^{-m}N_*^{u-\rho}$. After \eqref{eq:subsets} this is
$O(A_*^{-m})$.

The number of choices of $\mathcal A$ is fixed. Each nonzero
array falls under a bound with at least one factor $A_*^{-m}$,
so a sufficiently large $A_*$ works. Distinctness of local digit
strings gives the claimed logarithmic sizes, since omissions cost
at most $m\log(2A_*)$ bits per type.
\end{proof}

\subsection{The irrational case and the inner inclusion}
By Lemma~\ref{lem:rank} the real and rational choices in
Proposition~\ref{prop:eliminate} differ only at a strictly dominant
irrational point. In that case Corollary~\ref{cor:split} reduces the
remaining construction to one scalar problem.

\begin{lemma}\label{lem:irr}
If $\lambda$ is irrational, every $a\ge0$ with $a_i+a_j\ge1$ for
$i\ne j$ is attainable on $\cH_\lambda^1$ at every sufficiently
large precision with uniform error and lengths $a_i b+o(b)$ or less.
\end{lemma}

\begin{proof}
In the physical readings the discrepancy is $x'+y'-z'$.
We need offsets for which a discrepancy difference of magnitude
at most one implies zero target difference. The proof of
\eqref{eq:prefix} applies in these coordinates.
Set $d_i=(1-a_i)_+$ and order $d_i\ge d_j\ge d_l$.
Take $u=d_j$ and $z=d_i-d_j$. Thus $z+2u\le1$.

Fix $0<\eps<1$ and a large integer radix $B$. Use
$\lfloor(1-\eps) z\log_B N_*\rfloor$ generators only at sensor $i$,
and $\lfloor(1-\eps) u\log_B N_*\rfloor$ generators at all three
sensors. Each generator is an independent uniform scalar on
$[0,N_*/(B\log N_*)]$. At a shared generator the multipliers
in the original order are $-\lambda,1,1-\lambda$. Each local
digit ranges independently from $0$ to $B-1$. The offsets have
size $O(N_*)$.

For a shared generator with digit differences $a',b',c'$ the
coefficient in the discrepancy is
$-\lambda(a'-c')+(b'-c')$. It vanishes only for three equal
differences, which give zero target change. At fixed $B$ all
nonzero coefficients are bounded away from zero. Each nontrivial
list of discrepancy coefficients therefore has probability at
most $O_B((\log N_*)/N_*)$ of a sum of magnitude at most one.
The number of lists is at most
\[
             (4B)^{(1-\eps)(z+2u)\log_B N_*}.
\]
Choose $B$ so that $(1-\eps)\log_B(4B)<1$. For all large $N_*$
the union bound yields suitable generators, also giving injectivity
of each local digit map. The savings in \eqref{eq:prefix} are at
least $(1-\eps)d_i\log N_*-O_B(1)$ at each sensor, with the
corresponding local $d_i$. A diagonal choice of $\eps\downarrow0$
on successive precision intervals proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rates}, parts (1) and (2)]
\partp{1} The lower bounds on lengths in Section~\ref{sec:entropy}
give the outer inclusion even on sequences. For the inner inclusion,
if the real and rational programs agree we use
Proposition~\ref{prop:eliminate}, Lemma~\ref{lem:offsets} and
\eqref{eq:prefix} at $b+O(1)$ precision. Otherwise we use the
decomposition of Corollary~\ref{cor:split}, the same real construction
on the remainder and Lemma~\ref{lem:irr} on the scalar summands,
dividing each coordinate budget for those summands equally.
These policies work on the whole support. The other inclusions follow
from the definitions. Equality with the earlier program follows
from the rational choice in Proposition~\ref{prop:eliminate}.

\partp{2} The three-line and rational choices in that proposition
give \eqref{eq:price} by Lemma~\ref{lem:rank}. Applying the length
bounds to the corresponding price and the construction to a minimizing
inner budget proves \eqref{eq:cost}, including the bounded remainder.
\end{proof}

Theorem~\ref{th:rates}(3) now holds in the absence of an
exception. When the graph in \cite[(2.6)]{Lu} admits real
algebraic matrices, \cite[Theorem~2.4]{Lu} gives bounded overhead even
in the irrational case. For fixed real matrices our construction
gives bounded overhead when the rational and real choices of lines
give the same $t_{\mathcal L}$. The converse at an exception will
depend on relations between integer multiples of two posterior
samples.

\subsection{A strict uniform improvement at nonharmonic points}
The same reduction to one scalar cycle exhibits a difference between
the two kinds of rational exception. Write the coefficient after
permutation as $\lambda=P'/Q'>1$ in lowest terms, with $Q'>0$.
This is possible by the transformations preceding
Proposition~\ref{prop:factor}. Exactly the harmonic coefficients
give $P'=2$.

For $P'\ge3$ take integers $l_i\ge2$ with $l_2+l_3\le P'+1$ and put
\begin{equation}\label{eq:radix}
            B=1+P'(l_1-1)+Q'(l_2-1)+(P'-Q')(l_3-1).
\end{equation}
The scalar construction in the proof of
\cite[Theorem~13.1(3), (13.5)--(13.6)]{Singular} uses this radix
to bound the total length. Keeping the three digit counts
separate gives the uniform budgets
\begin{equation}\label{eq:digits}
                      a_i=1-\log_B l_i .
\end{equation}
Here is the verification for use with \eqref{eq:prefix}. The offsets
have $n$ base-$B$ digits from $\{0,\ldots,l_i-1\}$ and respective
multipliers $P',Q',P'-Q'$. With single digit differences $a',b',c'$,
\[
         P'a'+Q'b'-(P'-Q')c'\equiv0\pmod B
\]
implies equality to zero by \eqref{eq:radix}. Hence $P'$ divides
$b'+c'$, whose absolute value is less than $P'$. It follows that
$a'=c'=-b'$ and the target difference vanishes at this digit.
Successive reductions modulo $B$ give the same conclusion for
all digits at zero discrepancy. Nonzero integer discrepancies
are separated by a fixed dilation. Taking $n\log B=b+O(1)$
sufficiently large proves \eqref{eq:digits} with bounded overhead.

Choosing $l_2,l_3$ as equal as possible with sum $P'+1$ gives
$l_2l_3>P'$. For sufficiently large $l_1$ we obtain
$l_1l_2l_3>B$ and $a_\Sigma<2$. For example, the choice
$(4,2,2)$ at $\lambda=3$ gives $3-\log_{13}16$. This upper bound
and the lower bound $21/13$ for the scalar problem appear in
both \cite[Section~3.3 and Proposition~3.2]{Lu} and
\cite[p.~110]{Singular}. Using the $h$ cycles in \eqref{eq:split}
and a minimum-total code on the remainder proves the strict
improvement in Theorem~\ref{th:threshold}(1).

\section{Strict price gaps and the boundary of the region}\label{sec:rational}

Suppose there is an exception, and put $e=e_{[1:\lambda]}$.
We have $h=\ell-2e>0$. The constructions on the $h$ scalar
summands leave open the effect of mixing these summands with the
other observations. We show that any saving from the inner total
requires extra length at each pair. The key is to compare two
linear combinations of the same independent changes in the readings.
Their coefficients are determined by
\[
                         (c_1,c_2,c_3)=(-\lambda,1,\lambda-1).
\]
All three entries are nonzero and sum to zero.

\subsection{The common space of changes}
We first ensure that any two changes can be completed at the third
sensor. Put $O=DN_1\cap DN_2\cap DN_3$ and
\begin{equation}\label{eq:circ}
 N^\circ=\{\nu\in N:D(\nu_1+\lambda\nu_2)\in DH,\ 
                            D\nu_i\in O\ \text{for all }i\}.
\end{equation}
Here $\nu$ denotes a vector. Replace $C_{ij}$ by
$C_{ij}^\circ=C_{ij}\cap D^{-1}O$ in the definitions of the pair
copies $K_l$, their sum $K_H$, the spaces $H_i,H$ and the ranks
$q_{ij},q_i,q$. Use superscript $\circ$ for the resulting objects.
The triple intersection $C_0$ is unchanged. Set
$t_i=\dim(DN_i+DH)-\kappa_i$ and $t_*=\sum_i t_i$. We have
\begin{equation}\label{eq:circranks}
\begin{aligned}
 q_{jl}^\circ&=q_{jl}-t_i,& q_i^\circ&=q_i-t_j-t_l,&
                   q^\circ&=q-t_*,\\
 K_i^\circ&=K_i\cap N^\circ,&
 K_H^\circ&=K_H\cap N^\circ,&
              \codim_N N^\circ&=e+t_* .
\end{aligned}
\end{equation}
Indeed, in the map from $DH$ to the three quotients modulo $DN_i$
only $DC_{jl}$ contributes to output $i$. These maps have independent images in the product, and their
combined kernel on $DH$ is $DH^\circ=DH\cap O$.
The same calculation on $DH_i$ gives $q_i^\circ$. In a sum of
pair copies only $K_i$ contributes to $D\nu_j\bmod DN_i$.
This proves the two intersection identities and gives codimension
$t_*$ in $K_H$. The first test in \eqref{eq:circ} has codimension
$e$. The map $\nu\mapsto D(\nu_1+\lambda\nu_2)$ takes $K_H$ onto
$DH$ since $\lambda\ne0,1$. Its kernel already satisfies the
remaining tests, since on the kernel the three $D\nu_i$ are
proportional to the $c_i$. This proves the last codimension.

All three projections now give quotient maps onto the same space.
\begin{equation}\label{eq:quot}
 V^\circ=N^\circ/K_H^\circ,\qquad W_i^\circ=\pr_i N^\circ,\qquad
        \pi_i:W_i^\circ\to V^\circ,\quad \nu_i\mapsto[\nu].
\end{equation}
They are well defined by \eqref{eq:circranks}, with kernels
$H_i^\circ$. For the map $F_0:V^\circ\to DN_+/DH$ induced by
$\nu\mapsto D\nu_2\bmod DH$ we obtain
\begin{equation}\label{eq:physical}
                 Dz\bmod DH=c_i F_0\pi_i z\qquad(z\in W_i^\circ).
\end{equation}

\subsection{The cost of a saving in total length}
Here we allow a fixed change of input law with bounded density
relative to the design Gaussian and use the original kernels.
All comparisons $\loe,\goe,\equalc$ allow additive constants
depending on this bound, the model and the fixed subspaces, uniformly
in $b$ and the policy. In this section $R_i$ denotes expected length
under the law in use. We may take $B_i^*=bn_i-R_i$ in
\eqref{eq:alloc} and in the upper bound by $\phi(N)$ in
\eqref{eq:budget} by \eqref{eq:payment}.

Write $\theta_i^\circ=\phi(K_i^\circ)$. The calculations
\eqref{eq:theta}--\eqref{eq:base} for pair copies hold with
superscript $\circ$. In fact the same products of the smaller
pair spaces yield the indicated cancellations by
\eqref{eq:circranks}. Thus
\begin{equation}\label{eq:omega}
 \sigma=b(q^\circ+2q_0)-\sum_i\theta_i^\circ
     \goe\omega=b(q^\circ+q_0)-\phi(K_H^\circ)\goe0 .
\end{equation}
Define the saving $s$ and compare the joint and local increments by
\begin{equation}\label{eq:increments}
 \begin{aligned}
 s&=b(k+\tau+\mu)-\sum_i R_i,&
 U&=\phi(N^\circ)-\phi(K_H^\circ),\\
 a_i^*&=\phi_i(W_i^\circ)-\phi_i(H_i^\circ),&
 d_i&=a_i^*-U .
 \end{aligned}
\end{equation}
For a normal $z$ in Table~\ref{tab:rows} write
$x_z=z\cdot R-b\,b_z(m_{\out})$, using sensor order $i,j,l$
when specified. For example $x_{011}$ measures the excess for
the pair $j,l$.

\begin{lemma}\label{lem:slack}
The quantities in \eqref{eq:increments} satisfy
\begin{equation}\label{eq:slack}
 s\loe U-\omega,\qquad d_i\goe0,\qquad
                    \sum_i d_i\loe bh-2s .
\end{equation}
In the order $i,j,l$ we have
\begin{equation}\label{eq:rowexcess}
    x_{011}\goe d_i,\qquad x_{211}\goe d_j+d_l,\qquad
                            x_{100}\goe s+d_j+d_l .
\end{equation}
\end{lemma}

\begin{proof}
We have $\dim Y-q-q_0-e=k+\tau+\mu$ by Lemma~\ref{lem:rank}.
Hence $\phi(N)\goe b(q+q_0+e)+s$ and
$\phi(N^\circ)\ge\phi(N)-b(e+t_*)$, proving the first bound.
Write $\delta_i=bt_i-\theta_i+\theta_i^\circ\ge0$ for the increase
in conditional word entropy from $K_i^\circ$ to $K_i$.

For nested subspaces the increase in joint word entropy is at least
that of any single word, by the chain rule. From $K_H^\circ$ to
$N^\circ$ the projection at $i$ has the same dimension increment.
The projection comparison of Section~\ref{sec:entropy} gives
$d_i\goe0$. Moreover
\begin{align*}
 d_i&=D_i(N^\circ)-D_i(K_H^\circ)\loe D_i(N^\circ),\\
 D_i(N^\circ)-D_i(N)
 &=\phi_i(W_i^\circ)-\phi_i(N_i)+\phi(N)-\phi(N^\circ)
                           +\theta_i^\circ-\theta_i\loe\delta_i .
\end{align*}
For the last step apply the same comparison from $N^\circ$ to
$N$, with dimension increment $e+t_*-t_i$ at $i$.

Taking $A_i'=N_i$ and $I=\varnothing$ in \eqref{eq:restrict}
gives $2\phi(N)+\sum_i D_i(N)\loe b\kappa+\sum_i\theta_i$.
Adding $\sum_i\delta_i+\sigma$ to both sides yields
\[
     \sum_i(D_i(N)+\delta_i)+\sigma
       \loe b(\kappa+q+2q_0)-2\phi(N)\loe bh-2s .
\]
This proves \eqref{eq:slack}. By the smaller pair bounds,
\[
 bq_{jl}-\theta_i\goe\delta_i,\qquad
 b(q_i+q_0)-\theta_j-\theta_l\goe\delta_j+\delta_l .
\]
The pair estimate of \eqref{eq:alloc} now gives $x_{011}\goe d_i$,
and the last singleton estimate there gives
\[
                 B_i^*\loe b(w_i+q_i-q-e)-s-d_j-d_l .
\]
By \eqref{eq:easy} and \eqref{eq:pairspan},
$w_i-g_i\le e\le\kappa_i-q_i$. Thus $w_i+q_i$ is the minimum
in \eqref{eq:savingrows}, and $w_i+q_i-q-e\le v_i$ since
$DH_i\subseteq V_i\cap DH$. This proves both remaining assertions.
\end{proof}

For $p_i\ge p_j\ge p_l$ strictly balanced, substitution in
\eqref{eq:price} gives
\begin{equation}\label{eq:pricegain}
 b C_{\inn}(p)-p\cdot R\loe
       \alpha(p)s-(p_i-p_j)d_j-(p_i-p_l)d_l .
\end{equation}
To exploit these estimates we need a bound for $s$ when $d_i$
is small. We first treat a pair of small increments.

\subsection{Two linear combinations after observing the words}
Let $\Lambda=(y^0,L)$ be a nonsingular Gaussian center on the
original support in graph coordinates. A change of type $i$ is an
independent centered Gaussian $\zeta_i$ with full support on
$W_i^\circ$. Its word is drawn at the reading $y_i^0+\zeta_i,L_i$
using the original kernel. We use independent copies of any of the
changes and a fresh draw of the word for each copy. Write
$\mathsf Z_i=\pi_i\zeta_i$ and use primes to distinguish copies.
For linear combinations $A$ with values in $V^\circ$ put
\begin{equation}\label{eq:actual}
       H_b(A)=\diffh(A\mid\Lambda,\text{words of the changes})
                                             +b\dim V^\circ .
\end{equation}
We use fixed coordinates and nonzero forms on the list of copies.
Given the center and the words, the projected variables remain
independent because the changes are independent and each word
uses its own change and seed. Unused words do not affect \eqref{eq:actual}.

At two distinct types $i,j$ complete the changes to a supported
triple by a linear lift at $l$ in $N_l$ of $-D(\zeta_i+\zeta_j)$.
Such a lift exists by the definition of $O$. Let $\rho^l$ be the input law
of the sum of the center and the completed triple, with $L$
unchanged. We require this law to have
bounded density relative to the original input law. In particular
all word entropies are finite. One can arrange $\rho^l=\gamma$
on inputs for a specified pair. If the design covariance is
$\Sigma_0$ and the completed change has covariance $B_l$, we take
the independent center with covariance $\Sigma_0-B_l$. This is
positive definite on the support for sufficiently small fixed
covariances of the two changes.

\begin{lemma}\label{lem:twoforms}
For this experiment, evaluating \eqref{eq:increments} and
\eqref{eq:omega} under $\rho^l$, we have
\begin{align}
 H_b(\mathsf Z_i)&\equalc U+d_i,\qquad H_b(\mathsf Z_j)\equalc U+d_j,
                                                    \label{eq:letters}\\
 H_b(\mathsf Z_i-\mathsf Z_j)&\loe H_b(\mathsf Z_j)+d_i,                     \label{eq:close}\\
 H_b(c_i\mathsf Z_i+c_j\mathsf Z_j)&\goe H_b(\mathsf Z_i)+H_b(\mathsf Z_j)-\omega . \label{eq:far}
\end{align}
In \eqref{eq:letters} and \eqref{eq:far} one may instead use
any fixed input law of bounded density relative to the design law
with the same two separate marginals on $(y_i,L)$ and $(y_j,L)$.
\end{lemma}

\begin{proof}
Write $\zeta=(\zeta_i,\zeta_j)$, $M^\zeta$ for their two words,
$E=W_i^\circ\times W_j^\circ$, $\Pi=\pi_i\oplus\pi_j$ and
\[
 \psi(S)=b\dim S-\mi(\zeta;M^\zeta\mid\zeta\bmod S,\Lambda)
                                                  \qquad(S\le E).
\]
It is supermodular up to $O(1)$ as in \eqref{eq:super}. Given
$\Lambda$ the prior is a fixed full Gaussian on $E$. Thus for
any fixed nonzero scalar row $R$ of length two,
\begin{equation}\label{eq:psi}
      H_b(R\Pi\zeta)\equalc\psi(E)-\psi(\ker(R\Pi)).
\end{equation}
This follows by subtracting the information in the words from
the prior differential entropy, which is $O_R(1)$.

For a local subspace $A'\le W_i^\circ$, the analogue of $\psi$
using just $\zeta_i$ equals $\phi_i(A')+O(1)$. Indeed the extra
conditioning on the center beyond $(y_i\bmod A',L)$ costs $O(1)$
in word entropy. The prior differential entropy along $A'$ is
finite both before that conditioning and after it, when the
Gaussian change supplies the variation. The correction for the
kernel given the exact reading is identical. The same argument
holds for the pair with $S\le E$, comparing with word entropy
given $(y_i,y_j)\bmod S,L$ under $\rho^l$. Singleton comparison
and independence prove \eqref{eq:letters} and give
\begin{equation}\label{eq:kerpi}
    \psi(\ker\Pi)\equalc\phi_i(H_i^\circ)+\phi_j(H_j^\circ),
\quad
    \psi(E)-\psi(\ker\Pi)\equalc H_b(\mathsf Z_i)+H_b(\mathsf Z_j).
\end{equation}

Let $S=\pr_{ij}N^\circ$. Its image by $\Pi$ is the diagonal
and $S\cap\ker\Pi=\pr_{ij}K_H^\circ$. Supermodularity gives
\[
 \psi(\ker((1,-1)\Pi))-\psi(\ker\Pi)
       \goe\psi(S)-\psi(S\cap\ker\Pi)\goe U .
\]
For the second comparison use the pair projection under $\rho^l$
and then the projection comparison of Section~\ref{sec:entropy}.
The projection $\pr_{ij}$ is injective on $N$, and the entropy
increment of two words is at most the increment of all three.
Equations~\eqref{eq:psi} and~\eqref{eq:kerpi} now give
\eqref{eq:close}.

For $W'=\ker((c_i,c_j)\Pi)$, the image of $W'$ by
$D(\zeta_i+\zeta_j)$ lies in $O\cap DH$ by \eqref{eq:physical}.
Restricting to its kernel costs at most $bq^\circ$ in $\psi$.
On that kernel the completing reading is fixed, so the third
word provides no information beyond the quotient and center.
The target change is $\zeta_i+\zeta_j$. Applying
\eqref{eq:local} in this experiment, using bounded density for
the error estimate, gives
\begin{equation}\label{eq:sumkernel}
 \psi(W')\loe bq^\circ+\psi(\{(z,-z):z\in C_{ij}^\circ\})
                         \loe bq^\circ+\phi_i(C_{ij}^\circ).
\end{equation}
The displayed pair copy is the whole kernel of the sum on $W'$,
and the second inequality retains only word $i$.

The rest uses just the two local marginals on the right of
\eqref{eq:kerpi} and \eqref{eq:sumkernel}. Under any law as in
the last assertion of the lemma,
\begin{align*}
 \phi_i(H_i^\circ)-\phi_i(C_{ij}^\circ)
 &\goe\phi_i(C_{il}^\circ)-\phi_i(C_0)
                      \goe \theta_j^\circ-bq_0,\\
 \phi_j(H_j^\circ)&\goe\phi(K_H^\circ)-\theta_j^\circ .
\end{align*}
In the first line use supermodularity, then compare the single
word increment with that of the tuple on $K_j^\circ$ from its
pair copy of $C_0$. The second line is \eqref{eq:loss}. Thus
$\psi(W')-\psi(\ker\Pi)\loe\omega$, proving \eqref{eq:far}.
\end{proof}

\subsection{An exact range of prices}
In the finite-field converse of \cite[Theorem~7]{Sun},
Sun compares a difference with an integer combination by
repeated addition and reflection \cite[Appendix~A.2, Lemma~1]{Sun}.
Here we compare real changes conditional on the center and
the words. In the notation of \eqref{eq:actual}, for $A,B,C$
on disjoint copies,
\begin{align}
 0\le H_b(A+B+C)-H_b(A+C)
                    &\le H_b(A+B)-H_b(A),             \label{eq:diminish}\\
 H_b(A-C)+H_b(B)&\le H_b(A-B)+H_b(B-C).               \label{eq:triangle}
\end{align}
Indeed the right increment in \eqref{eq:diminish} is the conditional
information between $A+B$ and $B$, which decreases on adding
independent noise to $A+B$. This also proves monotonicity on
adding an independent summand. For the triangle inequality
(cf.~\cite{Tao} and \cite[Theorem~3.1]{KMdiff}) we will use the more general
observation
\begin{equation}\label{eq:retain}
 H_b(P_1')+H_b(P_2')\ge H_b(P_1'+P_2')+H_b(B)
\end{equation}
when the two forms in $A,B,C$ have coefficients $-1,1$ at $B$
and a nonzero sum as a form. Their joint entropy is unchanged
on replacing the first by the sum. Given the sum, further
conditioning on $A,C$ leaves exactly the entropy of $B$ in the
second. All these statements use conditional independence given
the center and all the words. Scaling any one form by a fixed
nonzero scalar changes its entropy by a constant.

For an integer $n>1$ put $\mathfrak l(n)=\min(2n-1,5\lfloor\log n\rfloor)$,
and set $\mathfrak l(1)=0$. For a pair $j,l$ write $|c_j/c_l|=u/v$ in
lowest terms. Define
\begin{equation}\label{eq:Kprice}
     K_{jl}^*=\one_{\{c_jc_l>0\}}+\mathfrak l(u)+\mathfrak l(v),\qquad
                        K^*=\min_{j<l}K_{jl}^* .
\end{equation}
No ratio is $-1$, so $K^*>0$.

\begin{theorem}\label{th:price}
At an exception every fixed $p\ge0$ satisfies
\begin{equation}\label{eq:strictprice}
 L_b(p)\ge b\left(C_{\out}(p)+
                \frac{\alpha(p)h}{4K^*+2}\right)-O_p(1).
\end{equation}
For $p_i\ge p_j\ge p_l$ with
$\alpha(p)K_{jl}^*\le p_i-p_j$, both price infima equal
$b C_{\inn}(p)+O_p(1)$.
\end{theorem}

\begin{proof}
For any one pair choose the center with $\rho^i=\gamma$ on
inputs. Write $X=\mathsf Z_j$, $Y'=\mathsf Z_l$, and use subscripts on $Y'$
for independent repetitions in the experiment. Put $E(u,v)=H_b(uX-vY')$ and
$g=H_b(Y'-Y_1')-H_b(Y')$. Then
\[
  0\le g\le 2E(1,1)-H_b(X)-H_b(Y')\loe d_j+d_l
\]
by \eqref{eq:triangle} through $X$ and
\eqref{eq:letters}--\eqref{eq:close}.

We give the integer comparison for these posterior distributions,
following the dilation argument in \cite[Appendix~C]{Lu}.
For $P(n)=H_b(nY'-Y_1')-H_b(Y')$ one has $P(1)=g$,
\[
       P(n+1)\le P(n)+2g,\qquad P(2n)\loe P(n)+P(2).
\]
For the first bound use \eqref{eq:retain} with
$nY'-Y_1'+Y_2'$ and $Y'-Y_2'$ for a new copy $Y_2'$.
The cost of adding $Y_2'$ to the first difference is at most
$g$ by \eqref{eq:diminish}. The second bound is
\eqref{eq:triangle} through $2Y_2'$, using a fixed scaling.
Starting at $2$ or $3$ and appending binary digits therefore
gives $P(n)\loe \mathfrak l(n)g$ for each fixed $n>1$.
A triangle through $uY_1'$ gives
\[
          E(u,v)-E(1,1)\loe H_b(uY_1'-vY')-H_b(Y').
\]
If $u,v>1$, a further triangle through $Y_2'$ bounds the right
side by $P(u)+P(v)$. With just one coefficient exceeding one
use its $P$ alone, and with $u=v=1$ the increment is zero.
Finally $E(u,-v)\le E(u,v)+g$ by adding $-vY_1'$ to the sum
and applying \eqref{eq:diminish} with initial variable $-vY_1'$.
It follows that
\begin{equation}\label{eq:paircost}
 s\loe U-\omega\loe H_b(c_jX+c_lY')-E(1,1)
                              \loe K_{jl}^*(d_j+d_l).
\end{equation}
The middle comparison uses both \eqref{eq:close} and
\eqref{eq:far}.

Taking the best pair and applying \eqref{eq:slack} gives
$s\loe K^*(bh-2s)$. Thus the excess over the outer total is
at least $bh/(4K^*+2)-O(1)$. The other nine bounds and
\eqref{eq:price} prove \eqref{eq:strictprice}. Under the stated
price condition, \eqref{eq:pricegain} and \eqref{eq:paircost}
give the inner lower bound for strictly balanced prices.
Theorem~\ref{th:rates}(2) supplies it in the other range and
gives attainment to bounded error throughout.
\end{proof}

For pure cycles the order of the excess as a function of height
was obtained in \cite[Theorem~13.1(3)]{Singular}. We give the
dependence on $h$ in the general model. After permutation
write $\lambda=P'/Q'>1$ as in \eqref{eq:radix}. For the total
cost the lower and upper limits of $L_b(\one)/b-C_{\out}(\one)$
are both of order $h/\log P'$ as $P'\to\infty$, with absolute
comparison constants. The same holds for the uniform cost.
Indeed $|c_i/c_j|$ has numerator and denominator at most $P'$,
and in \eqref{eq:radix} one can take $l_1=P'$ and $l_2,l_3$
balanced with sum $P'+1$. Then $B$ has order $(P')^2$ and
$l_1l_2l_3$ has order $(P')^3$. Use \eqref{eq:split} for the
remaining coordinates. The constants in the finite-precision
remainders can depend on the system.

\subsection{Two comparisons at a common sensor}
To bound the saving by a single $d_i$ we need both
\eqref{eq:close} estimates involving $i$ and the estimate
\eqref{eq:far} on the other pair. The centers used for distinct
pairs need not have the same law. We couple two of them.

\begin{lemma}\label{lem:joint}
Fix $i$ and write $X=\mathsf Z_i,Y_1=\mathsf Z_j,Y_2=\mathsf Z_l$. There is a joint
experiment with conditionally independent changes and their
words as in \eqref{eq:actual}, in which, for quantities evaluated
under the original law,
\begin{align}
 H_b(\mathsf Z_a)&\equalc U+d_a \qquad(a=1,2,3),              \label{eq:sim1}\\
 H_b(Y_a-X)&\loe H_b(Y_a)+d_i \qquad(a=1,2),         \label{eq:sim2}\\
 H_b(c_jY_1+c_lY_2)&\goe H_b(Y_1)+H_b(Y_2)-\omega .
                                                        \label{eq:sim3}
\end{align}
Independent repetitions of a change can be used throughout.
\end{lemma}

\begin{proof}
For each $a$ set $R_a'=N_a\cap D^{-1}O$ and choose a section
of $D$ on $O$ into $R_a'$. Fix the three small positive
covariances on $W_a^\circ$. Use the center design before
Lemma~\ref{lem:twoforms} separately for pairs $i,j$ and $i,l$,
with completions using the sections. Call the respective centers
$\Lambda^l,\Lambda^j$. Their projections to
\[
                       (L,y_i,y_j\bmod R_j',y_l\bmod R_l')
\]
have identical law. In fact the completed change in either
projection has only the $i$ component. Draw a common projection,
then draw the two centers independently given it. Their joint
Gaussian support consists of all center pairs with equal projection,
since both conditional laws are nonsingular on their fibers.
In particular this support contains the diagonal.

Use the common center at $i$, the $j$ component of $\Lambda^l$
and the $l$ component of $\Lambda^j$ as local centers, and condition
on both full centers. Independent changes and kernel draws give
\eqref{eq:sim1}--\eqref{eq:sim2} by Lemma~\ref{lem:twoforms},
since the additional center gives no further information about
the changes of a pair given its own center and words.

For $j,l$ the sum of the $D$ images of the three local centers
belongs to $O$, by agreement modulo $R_l'$ and support of
$\Lambda^l$. To complete these two changed readings, subtract
at $i$ the section of this discrepancy plus the two changes
in discrepancy. This is a Gaussian input on the original support.
It is nonsingular because on the diagonal with changes zero the
completion is the identity. Its relative entropy from the design
is therefore a fixed finite constant, though a density upper
bound is unnecessary here.

Specifically, in the proof of \eqref{eq:sumkernel} the completing
reading is fixed along the kernel being tested, and its word
is needed only for the estimate. The expected log error bound
follows from \eqref{eq:tilt} under finite divergence, by truncation.
The completing word can be simulated from the known reading,
so no entropy bound on it is needed. The two local comparisons
in \eqref{eq:kerpi} and \eqref{eq:sumkernel} use the exact design
marginals with $L$. The last two inequalities in the proof of
Lemma~\ref{lem:twoforms} now use the original joint law.
This proves \eqref{eq:sim3}.
\end{proof}

We summarize the laws used in Lemma~\ref{lem:joint}. Write
$\gamma$ here for the design input law and $\widetilde\rho$
for the last completion at $i$. A subscript $a$ on a law denotes
its marginal on $(y_a,L)$. We condition on both full centers
in $H_b$. The middle column identifies the local centers
used to generate the words.
\[
\begin{array}{@{}lll@{}}
\toprule
 \text{Estimate} & \text{Local centers} & \text{Input law}\\
\midrule
 \eqref{eq:sim1} &
 i\text{ common},\ j\text{ from }\Lambda^l,\ l\text{ from }\Lambda^j
     & \gamma_i,\ \gamma_j,\ \gamma_l\ \text{separately}\\
 \eqref{eq:sim2},\ a=1 & i,j\text{ from }\Lambda^l & \rho^l=\gamma\\
 \eqref{eq:sim2},\ a=2 & i,l\text{ from }\Lambda^j & \rho^j=\gamma\\
 \eqref{eq:sim3} & j\text{ from }\Lambda^l,\ l\text{ from }\Lambda^j
     & \widetilde\rho_j=\gamma_j,\quad\widetilde\rho_l=\gamma_l\\
\bottomrule
\end{array}
\]
In the last row $\KL(\widetilde\rho\Vert\gamma)<\infty$ suffices
for the log error estimate in \eqref{eq:sumkernel}. The two
marginal identities let us use the original law $\gamma$ in
the final comparison with $\omega$. Only the two difference
estimates use a joint completion with the design law.

\subsection{A bound when one pair approaches equality}
For the rest of this section rescale $c_1,c_2,c_3$ to relatively
prime integers. Fix a sensor $i$ as in Lemma~\ref{lem:joint} and put
\begin{equation}\label{eq:depth}
   t=\big\lceil\log\max(|c_j|,|c_l|)\big\rceil,\qquad
                       R'=|c_j|+|c_l|.
\end{equation}
Thus $t=0$ occurs just at the harmonic coefficient when
$|c_i|=2$. We call this the distinguished sensor there.

For a nonnegative integer $n$ define
\begin{equation}\label{eq:treeconstants}
 P_n=\sum_{v=0}^{t-1}2^{-v}\binom nv+2^{-t}R'\binom nt,\qquad
 Q_n=2^{-n}\sum_{v=0}^{t-1}\binom nv ,
\end{equation}
with empty sums zero and $\binom nv=0$ for $v>n$.
A finite sequence of sum and conditional entropy calculations
gives a family of inequalities. The basic chain rule is related
to the modulo-two transformation in source polarization
\cite[Section~II, Figures~1--2]{Arikan}. Here all sums are real,
and the number of conditional steps depends on the fixed integer
coefficients. Only independent variables in the converse are
replicated.

\begin{theorem}\label{th:tree}
For every $n\ge t$, at the design law,
\begin{equation}\label{eq:tree}
       (1-Q_n)s\loe (P_n-1)d_i+Q_n\min(d_j,d_l).
\end{equation}
In this estimate the additive constant may depend on $n$.
In particular $s\loe d_i$ at the distinguished harmonic sensor.
\end{theorem}

\begin{proof}
Use the experiment of Lemma~\ref{lem:joint}, retaining the
conditioning on centers and words in every entropy. For a vector
of $v$ forms let $H_b$ include the correction $vb\dim V^\circ$.
Use $\Delta=U-\omega$, $d_*'=\min(d_j,d_l)$ and
$D'=d_i+C$ with $C$ large enough that $D'\ge0$ and each increment
in \eqref{eq:sim2} is at most $D'$. By \eqref{eq:diminish},
subtracting any sum of $a$ distinct copies of $X$ from either
$Y_1$ or $Y_2$ costs at most $aD'$ in entropy. We will use this
fact even when conditioning further on linear forms of those
copies, by dropping that extra conditioning for the upper bound.

\pa{Step 1. Conditional sums}
A variable $W$ at level $v$ uses $L'=2^{u_0}$ copies of $X$ with
$0\le u_0\le n$ and has linear side information $T'$. The copies can be
partitioned into $2^v$ equal groups. The sum in each group
equals $W$ or $-W$ up to a linear function of $T'$. The sign
is fixed by the group, independently of the data.
At level zero use $W=X$ with no side information. Put
\[
               J(W)=\frac{H_b(W\mid T')-\omega}{L'} .
\]
All conditional entropies of forms used here are finite. Before
the words, the raw changes have full Gaussian variation, and
each retained form has full variation given the stated linear
data. This last fact also follows inductively from the invertible
two-block transformation below. Each finite list of words has
finite entropy.

For $v<t$ take $m'=2^n/L'$ independent repetitions of this
construction on fresh copies, conditionally on the centers.
Give all the corresponding side data, denoted $T_{\rm all}$,
and let $S_{m'}$ be the sum of the $m'$ variables $W$. Within
each consecutive dyadic block of $2^a$ repetitions, $1\le a\le
\log m'$, take the sum of its left half with the total on this
block added to the side data of the block. Denote this conditional
variable by $W_a$. Its law for entropy purposes is the same on
each such block. Its size is $2^a L'$, and it has level $v+1$.
Indeed combine corresponding groups of the repetitions in each
half. The left groups give the left sum up to sign and known
translation, and the right groups do so by the known total.

The change from two half sums to the total and the left sum
has determinant of magnitude one. Applying the chain rule at
each height gives
\begin{equation}\label{eq:recurse}
      J(W)=\frac{H_b(S_{m'}\mid T_{\rm all})-\omega}{2^n}
                                    +\sum_{a=1}^{\log m'} J(W_a).
\end{equation}
There are $m'/2^a$ blocks of size $2^a$, and
$1+\sum_{a=1}^{\log m'}m'/2^a=m'$, so the subtractions of
$\omega$ agree. At each height disjoint blocks use disjoint
raw changes, and conditioning on the other blocks' words and
side data leaves the entropy of a block unchanged.

Using the same group in every repetition represents $S_{m'}$
up to sign and translation by a sum of $2^{n-v}$ raw copies.
We may add an independent $Y_1$ or $Y_2$ to the negative of
this latter sum, then drop the side data. By \eqref{eq:sim1}
the first term of \eqref{eq:recurse} is at most
\begin{equation}\label{eq:branch}
                  2^{-v}D'+2^{-n}(\Delta+d_*'+O(1)).
\end{equation}

\pa{Step 2. An integer combination at level $t$}
Choose sums $E,F',G,I'$ of whole groups so that, modulo the
known side data,
\[
                E-F'=c_l W,\qquad G-I'=-c_j W .
\]
Indeed for the first difference take $|c_l|$ distinct groups
and assign each to the positive or negative side according to
its sign. Do the same for the second difference, allowing reuse
across the two choices. The total number of raw copies counted
with multiplicity is $R'L'/2^t$. Compare the two pairs
\[
        V'=(Y_1-E,Y_2-G),\qquad V''=(Y_1-F',Y_2-I').
\]
Given $T'$, their linear combinations with coefficients $c_j,c_l$
agree up to translation, since
$c_j(E-F')+c_l(G-I')$ depends only on $T'$. Denote the first
combination by $H'$.
The two pairs together recover $Y_1,Y_2,W$. Subadditivity given
$H',T'$ yields
\begin{align*}
 H_b(V'\mid T')+H_b(V''\mid T')\ \ge\
       &H_b(Y_1)+H_b(Y_2)+H_b(W\mid T')\\
       &+H_b(c_jY_1+c_lY_2).
\end{align*}
In detail, replace each pair by $H'$ and its first entry.
The absolute determinant is $|c_l|$ per scalar coordinate.
The three forms $H',Y_1-E,Y_1-F'$ have determinant of magnitude
$|c_l|^2$ on $Y_1,Y_2,W$, so the corrections cancel. Finally
$H_b(H'\mid T')\ge H_b(c_jY_1+c_lY_2)$ by conditioning also on
$W$. On the other hand, dropping $T'$ and bounding the four
individual shifts costs at most $R'L'D'/2^t$ above
$2H_b(Y_1)+2H_b(Y_2)$. By \eqref{eq:sim3},
\begin{equation}\label{eq:leaf}
                         J(W)\le 2^{-t}R'D'+O(1/L').
\end{equation}

\pa{Step 3. Counting the terms}
Starting from $X$ and iterating \eqref{eq:recurse}, each path
to level $v$ chooses $v$ strictly increasing log sizes from
$1,\ldots,n$. There are $\binom nv$ such paths. At levels
$v<t$ use \eqref{eq:branch}, and at $t$ use \eqref{eq:leaf}.
Since $J(X)\equalc\Delta+d_i$, we obtain
\[
                  \Delta+d_i\le P_n d_i+Q_n(\Delta+d_*')+O_n(1).
\]
For $n\ge t$ we have $Q_n<1$. Apply $s\loe\Delta$ from
\eqref{eq:slack} for the saving in \eqref{eq:increments}.
\end{proof}

In particular, for prices $p_a\ge p_{a'}\ge p_i$ where $p_a,p_{a'}$
are the two other prices, \eqref{eq:pricegain} and
\eqref{eq:tree} give the exact cost $bC_{\inn}(p)+O_p(1)$
for both criteria whenever some $n\ge t$ satisfies
\begin{equation}\label{eq:cones}
 (1-Q_n)(p_a-p_i)\ge\alpha(p)(P_n-1),\qquad
 (1-Q_n)(p_a-p_{a'})\ge\alpha(p)Q_n .
\end{equation}
At the distinguished harmonic sensor this includes $p_i=z$,
$p_j=p_l=1$ for $0\le z\le1/2$. At this coefficient
\eqref{eq:paircost} also gives $s\loe d_j+d_l$ since
$K_{jl}^*=1$. Thus $s\loe bh/4$ by \eqref{eq:slack} at all ranks.

For $t>0$ there is a different consequence when the two larger
prices tie. Write $p(z)$ for the price with $p_i=z$ and
$p_j=p_l=1$, $0<z\le1$. There is a constant $\gamma_0>0$ depending
only on the coefficient and order such that, for all sufficiently
small $z>0$,
\begin{equation}\label{eq:flat}
 0\le C_{\inn}(p(z))-\liminf_{b\to\infty}L_b(p(z))/b
                      \le h\exp(-\gamma_0 z^{-1/t}) .
\end{equation}
Indeed the finite saving in price is at most
$zs-(1-z)d_i+O(1)$. When $s\ge0$ the other $d$'s are at most
$bh+O(1)$ by \eqref{eq:slack}. Choose
$n=\lfloor c' z^{-1/t}\rfloor$ with $c'>0$ small enough that
$P_n\le(2z)^{-1}$, and $z$ small enough for $Q_n\le1/2$.
Using \eqref{eq:tree}, the coefficient of $d_i$ is then
nonpositive. For $s<0$ the price
saving is already at most $O(1)$. The upper limit of the normalized
saving is thus at most $zhQ_n/(1-Q_n)$. Here $z$ and hence $n$
are fixed as $b\to\infty$, so the constant in \eqref{eq:tree}
is harmless. Now $Q_n=O_t(2^{-n}n^{t-1})$ by
\eqref{eq:treeconstants}, proving \eqref{eq:flat}.

Finally, if $d_i=o(b)$ along any sequence, $\limsup s/b\le0$.
In fact on a subsequence with $s\ge0$ use $\min(d_j,d_l)\loe bh$
in \eqref{eq:tree}, divide by $b$ at fixed $n$, and then let
$n\to\infty$.

\begin{proof}[Completion of Theorem~\ref{th:rates}(3)]
At an exception the outer total is attained in $\cP_{\out}$
by part (2), and \eqref{eq:strictprice} excludes this total
operationally. It also proves \eqref{eq:strictclaim}.
For any budget in $\cR_{\seq}\sm\cP_{\inn}$, the only violated
inner inequality is the total, so its realizing policies have
$s\ge\eta b$ for some $\eta>0$ eventually. Each $d_i/b$ has
positive lower limit by \eqref{eq:slack} and Theorem~\ref{th:tree}.
Equations~\eqref{eq:rowexcess} and~\eqref{eq:strictprice} give
strictness of all ten inequalities for the budget. It is therefore
interior both to $\cP_{\out}$ and to the larger cut polyhedron.
The inclusions of part (1) give the asserted intersections.
\end{proof}

For instance, on $\cH_\lambda^1$ at a rational noncoordinate
coefficient the budgets with $a_2+a_3=1$ are feasible precisely
when $a_1\ge1$, for $a\ge0$. The budget $(3/4,1/2,1/2)$ is excluded
even at coefficients admitting strict uniform savings.

\subsection{The coefficient three}
The three pair comparisons give a short illustration at the
scalar example $X,Y',X+Y'$ with target $X+3Y'$. Here we need
all three difference estimates. The two-center construction is
unnecessary if one allows a vanishing loss in the normalized
rate.

\begin{proposition}\label{prop:three}
At any exception with coefficient three up to permutation,
\[
                \liminf_{b\to\infty}L_b(\one)/b
                              \ge k+\tau+\mu-h/3 .
\]
In particular the scalar lower bound is $5/3$.
\end{proposition}

\begin{proof}
We have $c=(-3,1,2)$. Take a common Gaussian center of covariance
$(1-\delta)$ times the original covariance in $(y,L)$ coordinates.
For each change in Lemma~\ref{lem:twoforms} use the marginal
of a centered Gaussian of small positive covariance on $N^\circ$.
Let $\rho^0$ be the law of the center plus this joint change,
and $\rho^a$ the law with independent changes completed at $a$.
Given any fixed $0<\eps<1$, first take $\delta$ sufficiently small
and then take still smaller changes. All four densities are at
most $1+\eps$ times the original density. Indeed the covariances
are between $1-\delta$ and one times the original in quadratic
form order, so the maximum density ratios are bounded by the
determinant factors.

Use independent changes of all three types with this center
and write $X=\mathsf Z_1,Y'=\mathsf Z_2,Z=\mathsf Z_3$. Denote $H_b$ by $H'$ and the
sum of the three individual values by $G'$. Lemma~\ref{lem:twoforms}
gives \eqref{eq:letters} and \eqref{eq:far} with quantities
under $\rho^0$, since the corresponding local marginals agree.
For the difference of types $i,j$ use \eqref{eq:close} under
$\rho^l$. Superscripts on $s,d_i,\omega$ indicate these laws.
By \eqref{eq:retain}, adding independent noise, and
\eqref{eq:diminish}, respectively,
\begin{align*}
 G'-\omega^0
 &\loe H'(Y'+2Z)+H'(X)\\
 &\le H'(Y'+Z-X)+H'(X+Z)\\
 &\le H'(Y'+Z-X)+H'(Y'-X-Z)\\
 &\le 2H'(X-Y')+H'(X-Z)+H'(Y'-Z)-H'(X)-H'(Y')\\
 &\loe H'(X)+H'(Z)+d_2^3+d_1^3+d_3^2+d_2^1 .
\end{align*}
For the last step take the two orientations for $X-Y'$ and
use $H'(X)$ and $H'(Z)$ as the respective starting terms for
the other two differences. Thus
\[
       s^0+d_2^0\loe H'(Y')-\omega^0\loe d_2^3+d_1^3+d_3^2+d_2^1 .
\]

The design law is a mixture with weight $t'=1/(1+\eps)$ on any
one of the four laws and a residual law of bounded relative
density. Each $d_i$ is affine up to $O(1)$ in such a mixture
since each conditional word entropy changes by at most one bit
on revealing the mixture label. By \eqref{eq:slack} on the
residual law, $t'd_i^a\loe d_i$. Also, under any of these laws,
$d_2$ is at most the total expected length. Indeed it is a joint
word entropy increment minus a nonnegative local increment, with
equal dimension terms. Thus $s+d_2\le b(k+\tau+\mu)$ on the
residual law. Applying this to the mixture with $\rho^0$ gives
\[
          s\le\sum_i d_i+(1-t')b(k+\tau+\mu)+O_\eps(1).
\]
Use \eqref{eq:slack}, divide by $b$ and let $\eps\downarrow0$
after the precision limit.
\end{proof}
\section{A necessary condition at each individual sensor}\label{sec:posterior}

The preceding section constrains the lengths of a code improving
on the inner total. We now ask what the readings consistent with
a single word must look like. The result concerns the original
stochastic encoders. It applies also to a selected part of the input
distribution, for example the samples on which the total payment
is small.

\subsection{A Gaussian test and a coupling on a grid}
Fix any sensor order, called $1,2,3$ in this section. Let
$\lambda\in\R\sm\{0,1\}$, $A=Z_{[1:\lambda]}$, $\mu=\dim A$,
$a=\mu-f$ and $d=f-\tau$. There is no dominance requirement yet.
Choose bases respecting $P_0\subseteq J\subseteq A$ and denote
the three injections, in descending order of these layers, by
\[
       B_a:\R^a\to A,\qquad B_d:\R^d\to J,\qquad B_\tau:\R^\tau\to P_0 .
\]
Their images sum directly to $A$. Consider the following table
of independent Gaussian parameters before taking the indicated sums.
All of $X,Y',R,S,T',V,U_1,U_2,U_3$ are standard Gaussian vectors,
the first two of dimension $a$, the next four of dimension $d$,
and the last three of dimension $\tau$.
\begin{equation}\label{eq:test}
\begin{array}{c|ccc|c}
 &1&2&3&\text{target coordinates}\\ \midrule
 A/J & X& Y'& X+Y'& D'=X+\lambda Y'\\
 J/P_0 &(R,S)&(T',V)&(R+T',S+V)& G=R+V\\
 P_0 & U_1& U_2& U_3& W=U_1+U_2+U_3
\end{array}
\end{equation}
There is a fixed local linear map from the table into the original
support giving target $B_aD'+B_dG+B_\tau W$. Use \eqref{eq:lift}
on each basis vector of the first row. For the second row use
the two coordinate pairs in $J^2\subseteq K$ with respective
targets $R,V$ in the chosen coordinates. For the last row lift
each private contribution separately. All lifts can have $L=0$
by using the sections of Section~\ref{sec:graph}.

Write $Z$ for the full list of independent parameters and
$\mathsf T Z$ for this lift. Realize the original input by
\begin{equation}\label{eq:testcenter}
                       x=\Gamma+\delta\mathsf T Z ,
\end{equation}
with $\delta>0$ fixed small and $\Gamma$ an independent nonsingular
Gaussian center on $\cX$, subtracting the test covariance from
the given one. This represents exactly the original experiment.
The center is used in the proof alone. In particular $L$ is a
function of $\Gamma$.

Let $\gamma$ include this representation and the original kernels.
Allow any law $\nu$ of bounded density relative to this extended
law and put $d_*=\KL(\nu\Vert\gamma)$. For $0\le t\le b$ set
\[
           \eta=(\Gamma,M_1),\qquad A_t=\lfloor 2^t X\rfloor
\]
with componentwise floor. We use the following choice of an auxiliary
variable. Given $A_t,\eta$, draw $A_t^\sharp$ so that the conditional
laws of the two endpoints given $\eta$ are identical under $\nu$.
In other words we choose any measurable coupling of this discrete
posterior with itself. Use the label
\begin{equation}\label{eq:label}
  B=\lfloor A_t-\lambda A_t^\sharp\rfloor
   \quad\text{or, for }\lambda=p'/q'\in\Q,\quad
             B=q'A_t-p'A_t^\sharp
\end{equation}
with fixed coprime integers $p',q'$ and $q'>0$. Draw the second endpoint independently
of the rest given $A_t,\eta$. All these grid variables have finite
entropy by their second moments at each precision.

\begin{theorem}\label{th:posterior}
For every policy, change of law and coupling just specified,
\begin{equation}\label{eq:posterior}
 \mi_\nu(y;M\mid L)
 \ge b(k+\tau+\mu)-a(b-t)-\mi_\nu(A_t;B\mid\eta)
                         -O(1+d_*).
\end{equation}
The constant depends only on the fixed model, coefficient and test.
In particular at a rational exception, for every price $p\ge0$,
\begin{equation}\label{eq:postprice}
 p\cdot\E_\nu(\ell_i)_i\ \ge\
 bC_{\inn}(p)-\alpha(p)\big[a(b-t)+\mi_\nu(A_t;B\mid\eta)\big]
                         -O_p(1+d_*).
\end{equation}
The latter bound holds also with the $j_i$ of any chain order
in place of lengths.
\end{theorem}

Only the posterior on the stated grid enters the loss.
In particular there is no regularity assumption on the kernel
inside a grid cell. The proof uses a second possible input at
sensor 1. We keep the second word and give the new sum readings to
a decoder. With the quantized original target, the new estimate
then resolves the first reading in the $A/J$ row.

\begin{proof}
Write $Q_b z=\lfloor 2^b z\rfloor$, $\bar D=Q_bD'$,
$\mathcal B=(\Gamma,\bar D,G,W)$ and
$\mathcal L=\mi_\nu(A_t;B\mid\eta)$. In the proof all entropies
are under $\nu$ and its specified extensions, and comparisons
allow additive $O(1+d_*)$ uniformly in $t$.

\pa{Step 1. The target and the first word}
The quantized target $Q_bFx$ in fixed target coordinates has
conditional entropy at least $kb-O(1+d_*)$ given $L$, by the
prior differential entropy and the volume of a grid cube.
Given $M,L$ its entropy is $O(1+d_*)$ by the integer error
estimate of Section~\ref{sec:entropy}, including the cost of
giving the decoder output. Also $\mathcal B$ determines
$Q_bFx$ to a bounded list, by \eqref{eq:testcenter}. Thus
\begin{equation}\label{eq:postreduce}
     \mi(y;M\mid L)\goe kb+\mi(Z;M_1,M_2\mid\mathcal B).
\end{equation}
Indeed in the information remaining after $Q_bFx$ we may replace
$y$ by $(\Gamma,Z)$ at cost at most $d_*$, by the design kernel
given the actual input. Conditioning also on $\mathcal B$, a
function of this enlarged input, can only decrease that information.
Dropping $Q_bFx$ then costs at most its bounded list entropy.

For $i=1,2$ let $Z_i'$ be the column in \eqref{eq:test} without
$U_i$. We will use
\begin{equation}\label{eq:privatebound}
                 \diffh(U_i\mid Z_i',\Gamma,M_i)\loe-\tau b .
\end{equation}
In fact giving all parameters outside that column, the remaining
words and the estimate, we can estimate $U_i$ by the $P_0$
coordinate of the target, subtracting the other contributions.
Use \eqref{eq:errorent} and the fixed factor $\delta^{-1}$.
Under the design law these extra data are independent of $U_i$
given $Z_i',\Gamma,M_i$, since $U_i$ enters only sensor $i$.
Their conditional information about $U_i$ under $\nu$ is at most
$d_*$, proving \eqref{eq:privatebound}.

The first column has full conditional Gaussian variation given
$\Gamma,D',G,W$ in the design. Its differential entropy under
$\nu$ given $\mathcal B$ is therefore bounded below by $-O(1+d_*)$.
Taking its information in the first word and dropping target
conditions from the posterior gives
\begin{equation}\label{eq:firstpost}
     \mi(Z;M_1\mid\mathcal B)\goe
              -\diffh(X,R,S\mid\eta)+\tau b .
\end{equation}

\pa{Step 2. A second reading with the same first word}
After drawing $A_t^\sharp$ restore
$(X^\sharp,R^\sharp,S^\sharp,U_1^\sharp)$ from the conditional
law of the first column given $\eta,A_t=A_t^\sharp$, using fresh
randomness. Thus the new first column together with $\eta$ has
its original marginal under $\nu$. Keep the second column and
$M_2$. Put
\begin{align*}
 C^\sharp&=(X^\sharp+Y',R^\sharp+T',S^\sharp+V),\\
 D^\sharp&=X^\sharp+\lambda Y',\qquad G^\sharp=R^\sharp+V .
\end{align*}
Given $\eta,M_2,C^\sharp$ one can simulate a fresh standard
$U_3^\sharp$, the third kernel at the new reading, and the decoder.
This estimates $D^\sharp,G^\sharp$ with expected
$\log(1+2^b\|\mathrm{error}\|)$ bounded by $O(1+d_*)$.

Here is the law comparison. Under the design, given $\Gamma$,
the first column with its word and the second column with its
word form a product. The divergence of the restored first marginal
with center and word from its design marginal is at most $d_*$.
The mean conditional divergence of the second column and word
from their design law given the center is also at most $d_*$
when conditioning on the old first column and word. Adding the
fresh draws at that column does not alter this latter conditional
law. Forgetting the old column and auxiliary labels can only
decrease the mean divergence by convexity. Thus the new experiment
with the two words has divergence at most $2d_*$ from the design,
also after applying the unchanged third and decoder kernels.
The assertion follows by \eqref{eq:tilt}. No success condition
is imposed on a particular translated point.

Set $\mathcal E'=(\mathcal B,M_1,B,C^\sharp)$. Given
$\mathcal E',M_2$, the simulated estimate of $D^\sharp$ and the
first entry of $C^\sharp$ determine $Y'$ to the same accuracy,
since $\lambda\ne1$. Now $\bar D$ gives $X$ to that accuracy.
Independent simulation given the available data supplies no
further information about the unknowns. Hence
\begin{equation}\label{eq:sharpupper}
          \diffh(X,G^\sharp\mid\mathcal E',M_2)\loe-(a+d)b .
\end{equation}

\pa{Step 3. Entropy before the second word}
We claim
\begin{equation}\label{eq:sharplower}
 \diffh(X,G^\sharp\mid\mathcal E')\goe
           \diffh(X,R,S\mid\eta)-\mathcal L-a(b-t).
\end{equation}
First, the identity
\[
            D'=\lambda(X^\sharp+Y')+X-\lambda X^\sharp
\]
and the label in \eqref{eq:label} locate $D'$ to within
$O(2^{-t})$ given $B,C^\sharp$. Conditioning on $\bar D$ thus
costs at most $a(b-t)+O(1)$. The joint differential entropy of
$G,W,C^\sharp$ given $\eta,B$ is bounded above by $O(1+d_*)$
by the second moments, including the restored marginal.
It remains to lower bound the entropy of $X,G^\sharp,G,W,C^\sharp$
given $\eta,B$.

Replace the three entries $(G,G^\sharp,S^\sharp+V)$ by
$(G,S^\sharp-R,S^\sharp-R^\sharp)$, with absolute determinant
one. Given $\eta,B$ the entropy of $X$ is
$\diffh(X\mid\eta)-\mathcal L$, since the conditional law of $B$
given $X,\eta$ depends only on $A_t,\eta$. For the next two entries
we have
\begin{align*}
 \diffh(S^\sharp-R^\sharp\mid X,\eta,B)
       &\ge \diffh(S-R\mid X,\eta),\\
 \diffh(S^\sharp-R\mid X,\eta,B,S^\sharp-R^\sharp)
       &\ge \diffh(R\mid X,\eta).
\end{align*}
For the first bound we condition also on $A_t^\sharp,X^\sharp$.
Given these variables and $\eta$, the law of $(R^\sharp,S^\sharp)$
does not depend on $X,B$, and the new column has the restored
marginal. For the second bound we give all fresh draws, which
are independent of the old $(R,S)$ given $X,\eta$.
The sum on the right is at least $\diffh(R,S\mid X,\eta)$ by
conditioning also on $R$ in the first term. For the remaining
entries
\[
                  (G,W,X^\sharp+Y',R^\sharp+T')
\]
condition further on both first columns. Their variable parts
are $V,U_2+U_3,Y',T'$. These have full independent Gaussian
variation before the change of law, even given the old first
column, center and first word. The mean conditional divergence
is at most $d_*$ and the draws use only first-column data.
This proves \eqref{eq:sharplower}. The lower bounds also justify
the differential entropy calculations for possibly irregular
posterior densities. They use only finite word and grid entropies,
fixed prior Gaussian densities and conditional draws with the
restored marginal.

\pa{Step 4. The second word}
The fresh first column and labels are conditionally independent
of $M_2$ given $Z,\Gamma,M_1$. We may therefore include them on
the input side of the second information in \eqref{eq:postreduce}.
Revealing $B,C^\sharp$ first and then using the chain rule gives
\begin{align*}
 \mi(Z;M_2\mid\mathcal B,M_1)
 &\ge \mi(X,G^\sharp;M_2\mid\mathcal E')\\
 &\quad+\mi(U_2;M_2\mid\mathcal E',X,G^\sharp,Y',T',V).
\end{align*}
The prior entropy of $U_2$ in the last term is bounded below by
$-O(1+d_*)$. Indeed, after revealing both first columns as well,
the only constraint on $U_2,U_3$ under the design is their sum.
Use the same conditional divergence comparison as in Step 3.
The posterior entropy is at most $-\tau b+O(1+d_*)$ by
\eqref{eq:privatebound}. Combining with
\eqref{eq:sharpupper}--\eqref{eq:sharplower}, the entropy
$\diffh(X,R,S\mid\eta)$ cancels with that in \eqref{eq:firstpost}.
Since $a+d+2\tau=\mu+\tau$, \eqref{eq:postreduce} proves
\eqref{eq:posterior}.

For \eqref{eq:postprice} use the other nine rows of
Theorem~\ref{th:charges} on the original variables under the
marginal of $\nu$, whose divergence is at most $d_*$. The total
has price multiplier $\alpha(p)$ by \eqref{eq:price}.
Equation~\eqref{eq:payment} proves both claims.
\end{proof}

The argument survives revelation of all four private seeds to the
analyst for the purpose of bounding actual lengths. In this version
adjoin them to $\Gamma$ in conditioning and in $\eta$, and keep
them fixed in the simulation. Under the design the independent
Gaussian columns still have their product law given this enlarged
center. For the total use $\mi(y;M\mid L,\text{seeds})$ in the
proof. For the other nine inequalities with lengths one can
condition throughout Section~\ref{sec:entropy} on the seeds,
using the Gaussian priors given them and the same mean divergence
bound. We use this version below at the design law only.

\subsection{A matching problem on the posterior}
At rational $\lambda=p'/q'$ take the integer label in
\eqref{eq:label}. For a discrete law $\pi$ of finite entropy on
$\mathcal A\subseteq\Z^a$ with positive masses, define
\begin{equation}\label{eq:costcouple}
    g_\lambda(\pi)=\inf\{\mi(A';q'A'-p'A''):
                     A',A''\text{ each have law }\pi\}.
\end{equation}
This is a problem about one distribution. The following dual
description will turn the information requirement into restrictions
on sets of possible readings.

\begin{proposition}\label{prop:dual}
The infimum in \eqref{eq:costcouple} is attained, and
\begin{equation}\label{eq:dual}
 g_\lambda(\pi)=\max_{f_1,f_2}
       \sum_{x\in\mathcal A}\pi_x
                   \log\frac{f_1(x)f_2(x)}{\pi_x},
\qquad
 \sup_z\sum_{q'x-p'y=z} f_1(x) f_2(y)\le1 ,
\end{equation}
where $0<f_i\le1$ on $\mathcal A$ and $f_i=0$ elsewhere.
The cost adds on independent products of the endpoint laws. For $\lambda=-1$ the
cost is zero precisely for centrally symmetric distributions.
\end{proposition}

\begin{proof}
On a fixed label either endpoint determines the pair. Thus the
cost is $\HH(\pi)$ minus the maximum conditional entropy of
the pair given the label. Couplings of fixed marginals are tight.
A pointwise convergent subsequence of a minimizing sequence retains
both marginals, and mutual information is lower semicontinuous
by taking finite partitions. For any feasible weights, the product
$f_1(x)f_2(y)$ on each label is a subprobability. Comparing the
conditional law to it bounds its entropy from above, proving
the lower bound by every objective in \eqref{eq:dual}.

On finite support consider the maximum conditional entropy at
arbitrary two marginal laws $u,v$. This is a finite concave
function of $(u,v)$, by mixing couplings and giving the mixture
index. At the relative interior point $(\pi,\pi)$ it has a
supporting affine majorant
$\sum_x u_x\alpha_x+\sum_y v_y\beta_y$ with equality there.
For a distribution on a single label this majorant must bound
its entropy. Applying it to masses proportional to
$2^{-\alpha_x-\beta_y}$ on that label shows their unnormalized
sum is at most one. Thus $f_1(x)=2^{-\alpha_x}$,
$f_2(y)=2^{-\beta_y}$ attain equality. Since every pair product
is at most one we can rescale reciprocally to make $f_i\le1$.

For finite $D\subseteq\mathcal A$ with mass $v>0$ write $\pi_D$
for the normalized restriction. Extending a coupling by the identity
off $D$ gives
\[
      g_\lambda(\pi)\le\HH(\pi)-v\big(\HH(\pi_D)-g_\lambda(\pi_D)\big).
\]
Extend the finite dual weights by $\pi_x$ off $D$ and divide
both by $\sqrt{1+2(1-v)}$. Each label is a matching, so the
additional weight before division is at most $2(1-v)$. The
extended objective falls short of the last upper bound by
\[
               2\sum_{x\notin D}\pi_x\log(1/\pi_x)+\log(1+2(1-v)).
\]
This tends to zero on exhaustion. Take a pointwise subsequence
in $[0,1]$ and use Fatou's lemma on both the matching sums and
the negative logarithms. The limit attains the maximum and is
positive at every point of positive mass.

For product distributions take independent couplings for the
upper bound and products of dual weights for the lower bound.
For the sum label, if the cost is zero then the first endpoint
is independent of the label. The two endpoint entropies conditional
on it agree, so the second endpoint is independent of it as well.
Any label of positive probability now gives a reflection preserving
$\pi$. Conversely reflection about a center of symmetry gives
a constant label.
\end{proof}

These optimizations can be used conditionally on $\eta$. To see
measurability, exhaust the lattice by finite boxes. Within each box
use the normalized positive support, treating a box of zero mass
by the identity coupling. Rational dual weights rounded down are
dense for the finite supremum. For couplings take rational tables
of mass at most one, reduce excessive rows proportionally and then
excessive columns, and fill the two missing marginals by their
product divided by the common deficit if positive. These operations
are measurable and the resulting tables are dense by approximation
from below. Finite entropy objectives on the finite tables are
continuous. Extend by the formulas in the proof and take the
first trial within any fixed positive accuracy of the countable
optimum. Consequently in \eqref{eq:posterior} one can use
$\E_\nu g_\lambda(\nu_{A_t\mid\eta})$.

\subsection{Restrictions on samples with small payments}
Take an exception and a strictly balanced price. For $v\ge0$ let
\begin{equation}\label{eq:payevent}
 \mathcal E_v=\{p\cdot(\ell_i)_i\le b C_{\inn}(p)-\alpha(p)v\},
 \qquad h_x(\eta)=\Prb_\gamma(\mathcal E_v,A_b=x\mid\eta).
\end{equation}
Consider any measurable array $\pi_\eta(x,y)\ge0$ whose row
and column sums are the same numbers $w_x(\eta)\le h_x(\eta)$.
Suppose that at each $\eta$ the array uses at most $L_*\ge1$
distinct labels $q'x-p'y$. Then
\begin{equation}\label{eq:matched}
             w:=\E_\gamma\sum_x w_x(\eta)
                 \le C_1\,2^{-c_1(v-\log L_*)}
\end{equation}
for positive constants independent of the policy and $b,v,L_*$.
Indeed if $w>0$, change the law by the density
$\one_{\mathcal E_v} w_{A_b}(\eta)/(w h_{A_b}(\eta))$, with
zero at a zero denominator. Its divergence is at most $\log(1/w)$.
The normalized array is now a coupling of the new conditional
law, with label entropy at most $\log L_*$. Apply
\eqref{eq:postprice}. For $\lambda=-1$ and one label this gives
\begin{equation}\label{eq:reflect}
   \E_\gamma\sup_z\sum_x\min\{h_x(\eta),h_{z-x}(\eta)\}
                                     \le C_1\,2^{-c_1v}
\end{equation}
by using the smaller mass in both directions. The countable
supremum can be approached measurably. In \eqref{eq:reflect}
one must use the selected subprobabilities, since the comparison
concerns the samples with low payment.

We next show what a saving of positive order requires at each
of the six sensor orders. In each order take the corresponding
coefficient and a fixed test \eqref{eq:testcenter}. The centers
for the six tests can be drawn conditionally independently given
the same original input, using the Gaussian conditional laws.
The encoders and their words remain unchanged.

\begin{corollary}\label{cor:sparse}
Fix $0<\eps<\beta$ and set $v=\beta b$. At each sensor order
write $\pi_x(\eta)=\Prb_\gamma(A_b=x\mid\eta)$. For all large $b$
one can choose, measurably in $\eta$, a family of $O_\eps(b)$
finite nonempty sets $S\subseteq[-b2^b,b2^b]^a\cap\Z^a$ satisfying
\begin{equation}\label{eq:sparse}
 \begin{aligned}
 \pi(S\mid\eta)&\ge 2^{-\eps b},&
       \max_{x,y\in S}\pi_x(\eta)/\pi_y(\eta)&\le2^{\eps b},\\
 \max_z|\{(x,y)\in S^2:q'x-p'y=z\}|&\le
                        2^{-(\beta-\eps)b}|S| .
 \end{aligned}
\end{equation}
Except on a set of absolute probability $O(2^{-c_\eps b})$,
every sample in $\mathcal E_v$ has its $A_b$ in the corresponding
union at all six orders. If the design probability of $\mathcal E_v$
is bounded below by a positive constant, a single set at each
order suffices on a common subevent of probability bounded away
from zero, and the mass lower bound there can be taken constant.
\end{corollary}

\begin{proof}
Fix one order. For a subevent $\mathcal B'\subseteq\mathcal E_v$
of probability at least $2^{-\kappa b}$, let $\nu$ be the
conditional law on it. Its marginal on the variables of this
test has divergence at most $\kappa b$. By \eqref{eq:postprice}
and Proposition~\ref{prop:dual},
\[
                 \E_\nu g_\lambda(\nu_{A_b\mid\eta})
                            \ge(\beta-C\kappa)b-O(1).
\]
Take $0<10\sigma<\eps$ and then $\kappa<\sigma/4$ sufficiently
small. Choose measurable dual weights within one bit of the
optimum at the new posterior, denoted $\nu_x$ given $\eta$.
Then
\[
    T_*=\log\frac{f_1(A_b)f_2(A_b)}{\nu_{A_b}}
         \le -\log\nu_{A_b},\qquad \E_\nu T_*\ge(\beta-\sigma)b
\]
for all large $b$.

The contribution to $\E_\nu[-\log\nu_{A_b}]$ from points outside
the stated box or with $-\log\nu_{A_b}>(a+1)b$ is $o(1)$,
uniformly in the subevent. Inside the box this follows by summing
at most $O((b2^b)^a)$ terms each at most
$(a+1)b2^{-(a+1)b}$. Outside the box, the Gaussian tail even
after multiplication by $2^{\kappa b}$ is $O(2^{-c b^2})$ for
some $c>0$. Compare the conditional masses there to trial masses
proportional to $(1+\|x\|)^{-a-1}$ on the lattice. This costs
at most the binary entropy of the outside probability plus the
outside expectation of $O(1+b+\log(1+\|X\|))$, also $o(1)$.
Consequently a fixed positive fraction under $\nu$ is in the
box with
\[
          T_*\ge(\beta-2\sigma)b,\qquad
                      -\log\nu_{A_b}\le(a+1)b .
\]
If the expectation bound precludes such a subevent altogether,
the exceptional probability assertion already holds.

On a still positive fraction we may require
$|\log(\nu_{A_b}/\pi_{A_b})|\le\sigma b$. Indeed the likelihood
ratio is
$\Prb_\gamma(\mathcal B'\mid A_b,\eta)/\Prb_\gamma(\mathcal B'\mid\eta)$.
The probability under $\nu$ of denominator below $2^{-\sigma b}$
is at most $2^{-(\sigma-\kappa)b}$. The opposite tail of the
ratio costs at most $2^{-\sigma b}$ by integration.

At each $\eta$ group the retained grid points according to
$-\log f_1,-\log f_2,-\log\nu_x$ in intervals of width $\sigma b$.
All three range from $0$ to $(a+1)b$, so the number of groups
is bounded. Choose one of largest conditional $\nu$-mass, using
a fixed order for ties. Discard choices of mass below a sufficiently
small fixed $c_2>0$. The resulting sets still cover a fixed
positive fraction under $\nu$. On each such $S$ the design mass
is at least $c_2 2^{-\sigma b}$ and its point masses vary by
a factor at most $2^{3\sigma b}$. Moreover, for $x,y\in S$,
\[
 f_1(x)f_2(y)\ge 2^{-\sigma b} f_1(x)f_2(x)
                    \ge c_2\,2^{(\beta-4\sigma)b}/|S| .
\]
Now \eqref{eq:dual} gives \eqref{eq:sparse}.

Starting with $\mathcal E_v$, remove the covered part and apply
the construction to the remainder. Its probability falls below
$2^{-\kappa b}$ in $O_\eps(b)$ steps. A union bound covers the
six orders. For a positive probability lower bound, keep the
covered part instead and repeat on it for the next order. There
are only six steps. At each step the likelihood ratio comparison
can use a sufficiently large constant factor since the conditioning
probability has a fixed lower bound. This gives constant design
mass for the chosen sets.
\end{proof}

For example, if the expected price is at most
$b C_{\inn}(p)-\alpha(p)\beta_0 b$ for $\beta_0>\beta$, the
event in Corollary~\ref{cor:sparse} has probability bounded below
by nonnegativity of the payments. Counting possible labels in
the box of \eqref{eq:sparse} also gives
\[
        2^{(\beta-\eps)b}\le |S|\le
                        C(b2^b)^a 2^{-(\beta-\eps)b}.
\]
The sets are properties of the conditional laws. Their selection
does not have to be possible at the encoders.

\subsection{A geometric obstruction at just one sensor}
The coupling also gives a condition directly on the encoder.
The other two encoders and the decoder remain arbitrary.

\begin{corollary}\label{cor:convex}
Suppose at one sensor each word cell at fixed seed is a union
of at most $K_b\ge1$ convex Borel sets, with a measurable choice
of these sets. The condition may hold up to marginal null sets
for almost every seed. For any fixed noncoordinate real coefficient
in the corresponding order,
\begin{equation}\label{eq:convex}
               \sum_i R_i\ge b(k+\tau+\mu)-2\log K_b-O(1).
\end{equation}
Suppose $\log K_b=o(b)$. At a rational exception the restriction
precludes any leading improvement on $\cP_{\inn}$. At a strictly
dominant irrational point it precludes attaining the outer total.
For a pure $\cH_\lambda^s$, the optimal leading cost under the
restriction at every price is $s$ times the sum of the two
smallest prices.
\end{corollary}

\begin{proof}
Take the specified sensor first, expose the seeds as described
after Theorem~\ref{th:posterior}, and set $t=b$. Partition the
first column of \eqref{eq:test} by its unit cube index $z$.
The index has bounded entropy. Given the center, seeds, first
word and cube, the column has its standard Gaussian density
restricted to a union of at most $K_b$ bounded convex sets by
affine inverse image. Null exceptions remain null by integration.
Partition this union by the first containing set, calling that
index $I$. Couple two independent samples within the same part,
averaging over the conditional law of $(z,I)$ given the enlarged
$\eta$. This gives an admissible coupling on the grid using its
conditional table given the first endpoint. Although the two
samples share the part index, we use only their joint grid law
given $\eta$ to draw the second endpoint in Theorem~\ref{th:posterior}.
The cost is at most
\[
 \HH(z,I\mid\eta)+\mi(A_b;B\mid\eta,z,I).
\]
The first term is at most $\log K_b+O(1)$.

Here are the volume estimates for the second. Work in a part
of positive probability and write $K'$ for the untrimmed convex
set inside its cube, $V'$ for its projection on $X$ and $\theta$
for the Gaussian mass fraction of $K'$ retained in the part.
The density of $X$ on this part is bounded above by
\[
                     2^{O(1+\|z\|)}/(\theta\,|V'|),
\]
where $|\cdot|$ denotes volume. Indeed the Gaussian density ratio
on the cube is at most $2^{O(1+\|z\|)}$. For uniform volume on
$K'$ any fiber of volume $w$ gives fibers of volume at least
$2^{-\dim(\text{fiber})}w$ on the half-sized copy of $V'$ toward
its base point, by convexity. Integration gives the asserted bound.

Set $\delta'=2^{-b}$, $Q'=[-1,1]^a$ and $D'=V'+\delta'Q'$.
For every $z'$ one has
\[
    |V'\cap(z'-\delta'Q')|\,|D'|\le 4^a |V'|\,|\delta'Q'| .
\]
Indeed the intersection volume as a function of the translation
is at least $2^{-a}$ times its value at $z'$ on $(z'+D')/2$,
again by convexity. Its integral is $|V'|\,|\delta'Q'|$.
The largest mass in a grid cell is consequently at most
$2^{O(1+\|z\|)}(\delta')^a/(\theta |D'|)$. In particular
\[
        \HH(A_b\mid\text{part})\ge
             \log\big(|D'|/(\delta')^a\big)+\log\theta-O(1+\|z\|).
\]

The label in \eqref{eq:label} has at most
$C |D'|/(\delta')^a$ possible values on this part. Indeed the
disjoint cubes of side $\delta'$ at the scaled labels lie in a
translate of a fixed multiple of $D'-D'$, by the formula for the
label and rounding. The volume of $D'-D'$ is at most $C_a |D'|$.
For this last fact take a simplex of maximum volume in the closure
of $D'$. In its affine coordinates every barycentric coefficient
has absolute value at most one, by replacing a vertex, so the
claim follows by comparison with a fixed box. Given $A_b,B$,
the other endpoint has only a bounded list of values since
$\lambda\ne0$. Thus within the part $\HH(B\mid A_b,\text{part})\ge
\HH(A_b\mid\text{part})-O(1)$ by independence. The conditional
information there is at most $-\log\theta+O(1+\|z\|)$.
The zero-dimensional case has zero cost directly.

On each cube the untrimmed masses total at most $K_b$ times the
union mass. Hence the average of $-\log\theta$ with the trimmed
mass weights is at most $\log K_b$ by Jensen's inequality.
The cube index has bounded first moment. This proves
\eqref{eq:convex} by \eqref{eq:posterior}. For the pure system
one has $\mu=k=s$, $\tau=0$, and all pair lower bounds are $s$.
With the total bound $2s$ these give the asserted minimum.
Sending two cheapest readings by ordinary box quantization
achieves it with convex cells and bounded overhead.
\end{proof}

\section{The harmonic coefficient and mean squared error}\label{sec:harmonic}

At a harmonic exception we take an order for which the scalar
target is a difference. Given two inputs, we exchange the readings
of sensor 2 between them. The resulting sums can agree while the
two new targets are far apart. This is the crossing used in the finite-field problem
of \cite[Theorem~4]{Sun} and in \cite[Proposition~2.6]{Lu}.
Uniform error bounds the separation of such points directly.
For mean squared error we need to control how often the crossed
points have large error, allowing the error to be concentrated
on a small subset.

\subsection{An integer experiment on the supported directions}
Use $\cD,P_i,L_0$ of \eqref{eq:private}, and put $m=m_0$,
$j=j_0$, $r_i=\dim P_i$. Let $B:\R^m\to A$ identify $\R^m$
with a complement of $L_0$. Then $B$ modulo $P_{\mathrm s}$
has rank $j$ and for a constant $c_*>0$,
\begin{equation}\label{eq:lowerdiff}
 \|2Bz+n_1-n_2\|\ge c_*\|z\|_\infty\qquad
                            (z\in\R^m,\ n\in\cD).
\end{equation}
Indeed $(n_1-n_2)/2$ belongs to $L_0$. This explains why the
dimension in this section can differ from the dimension in
Theorem~\ref{th:posterior}.

We replace the test in \eqref{eq:testcenter} by the following
one, displaying the three readings and the target.
\begin{equation}\label{eq:harmtest}
      (a,u_1),\quad (a',u_2),\quad (a+a',u_3),
      \qquad B(a-a')+u_1+u_2+u_3 .
\end{equation}
Here $a,a'\in\R^m$ and $u_i\in P_i$. The first part lifts by
\eqref{eq:lift} with $\lambda=-1$, and each variable $u_i$
lifts at its sensor alone. Take independent standard Gaussian
coordinates in fixed bases of the parameter spaces before lifting.
We choose the bases of $P_i$ to give a rational kernel $\cD$
for the sum map. In fact the kernels of the three projections on
$\cD$ are pair copies of $S_j\cap S_l$. A relation among these
three copies has cyclic signs on a common element of $P_0$,
by comparing components. Extend the same basis of $P_0$ in
the three intersections, taking two of the three pair copies
on each common vector and all the other basis vectors.
The resulting independent family extends to a basis of $\cD$
in which all three projection kernels are rational. The quotient
bases on the three images give the assertion. In these coordinates
the integer image of the private sum map is a lattice in its
span. Indeed a rational matrix of full row rank with this kernel
followed by an injection represents the map.

We condition on the center and all four seeds, denoting them
by $\Lambda$. The words are now deterministic. Since the seeds
are independent of the input, the prior target entropy and the
mean squared error imply
\begin{equation}\label{eq:hstart}
 \sum_i R_i\ge\HH(M\mid\text{seeds})
          \ge kb-O(1)+\HH(M\mid Fx,\text{seeds}).
\end{equation}
We next condition further in the last term, to obtain independent
uniform integer coordinates. This avoids any assumption that a
word is constant on a small cube.

We express the Gaussian density $g$ of the parameters in
\eqref{eq:harmtest} as a mixture on dyadic cubes. Set $g_{-1}=0$
and let $g_l$ equal the infimum of $g$ on each half-open dyadic
cube of side $2^{-l}$ for $l\ge0$. Choose a cube $D$ of level
$l$ with probability $\int_D(g_l-g_{l-1})$ and sample uniformly
there. This gives density $g$ since $g_l\uparrow g$ pointwise.
The random level $J'$ satisfies
$\Prb(J'>l)=\int(g-g_l)=O(2^{-l})$. Indeed the supremum of
$\|\nabla g\|$ in a fixed neighborhood of each point is integrable
as a function of that point.

For a chosen cube put $N_b=2^{(\lfloor b\rfloor-J')_+}$.
The parameter is an offset plus $2^{-\lfloor b\rfloor}$ times
independent uniform integers from $0$ through $N_b-1$. The offset
is uniform in the first subcube of side $2^{-\lfloor b\rfloor}$
if $J'\le\lfloor b\rfloor$, and equals the parameter itself
otherwise. Write $\Xi$ for $\Lambda$ together with the selected
cube and offset. Use $a,a',u_i$ henceforth for the integer
coordinates, identifying private coordinates with their images.
Then $\E\log N_b=b-O(1)$. Given $\Xi$ the remaining target in
units of $\delta 2^{-\lfloor b\rfloor}$ has the form in
\eqref{eq:harmtest}. In these units the mean squared error is
bounded, and the error is bounded almost surely for uniform accuracy.

Write
\[
       D_0=a-a',\qquad U_0=u_1+u_2+u_3,\qquad
                                     V_0=(a,a',u_1,u_2,u_3).
\]
We call $D_0,U_0$ the two marks. Together with $\Xi$ they
determine the target. They take
at most $C N_b^{m+\sum_i r_i-d_0}$ values by the lattice property
and the dimension of the private sum image. Since $V_0$ is
uniform on the product given $\Xi$, \eqref{eq:hstart} implies
\begin{equation}\label{eq:crosschain}
       \sum_i R_i\ge (k+m+d_0)b-O(1)
                           -\HH(V_0\mid\Xi,D_0,U_0,M).
\end{equation}
Indeed $\HH(M\mid Fx,\text{seeds})\ge\HH(M\mid\Xi,D_0,U_0)$.
The latter is the decrease in the entropy of $V_0$ on giving $M$,
since $M$ is determined by $\Xi,V_0$. Before giving $M$, the
entropy left in $V_0$ is at least $(m+d_0)\E\log N_b-O(1)$.
By \eqref{eq:chi}, $m+d_0=\mu+\tau$.

\subsection{Exchanging readings at fixed words}
Given $\Xi$, let $F_1(a,u_1)$ and $F_2(a',u_2)$ be the first
two words. The third depends only on $a+a',u_3$.
From $F_1,F_2,a+a'$ we can predict
\begin{equation}\label{eq:predict}
                         B(a-a')+u_1+u_2
\end{equation}
with bounded mean squared error, averaged over $\Xi$ as well.
Indeed we can simulate $u_3$, run the decoder, subtract the
known terms and average over this simulation. Likewise, given $F_1,a$ we average over $(a',u_2,u_3)$,
subtracting the contributions of $a,a',u_2,u_3$. Projection
onto $P_1$ gives an estimate of $u_1$. The same construction
estimates $u_2$ given $F_2,a'$. Denote the norms of
the three errors by $E,E_1,E_2$, using private coordinate norms
for the latter two. All are uniformly bounded in the uniform
problem. Conditional on almost every $\Xi$, an almost sure error
bound holds throughout the finite grid.

Give a pair of first and second entries the label
\begin{equation}\label{eq:crosslabel}
                    (a-a',\ (u_1+u_2)\bmod P_3).
\end{equation}
Two pairs of equal label differ by $(z,n_1,z,n_2)$ in the
order $(a,u_1,a',u_2)$, with $n\in\cD$. Suppose also that the
first two words agree. The original pairs lie on the diagonal
of the array below. Each entry gives the change in
\eqref{eq:predict} from the top left value.
\[
\begin{array}{c|cc}
 & (a',u_2)&(a'+z,u_2+n_2)\\ \midrule
 (a,u_1)&0&-Bz+n_2\\
 (a+z,u_1+n_1)& Bz+n_1&n_1+n_2
\end{array}
\]
The off-diagonal pairs have the same two words and sum $a+a'+z$.
By \eqref{eq:lowerdiff},
\begin{equation}\label{eq:large}
           \max\{E\text{ on the two off-diagonal pairs}\}
                                        \ge c_*\|z\|_\infty/2 .
\end{equation}

For uniform error all such $z$ are bounded. Equality of the marks
in \eqref{eq:crosschain} implies equality of \eqref{eq:crosslabel}.
Given $a$ the difference specifies $a'$, and the two private
predictions leave only boundedly many possibilities for $u_1,u_2$.
The sum $U_0$ specifies $u_3$. Thus the last entropy in
\eqref{eq:crosschain} is $O(1)$. The nine remaining bounds and
the inner construction prove uniform equality at harmonic points,
completing Theorem~\ref{th:threshold}(1).

Under mean squared error the two private prediction errors still
give a bounded entropy cost for $u_1,u_2$ once $a,a'$ are known,
by rounding the estimates and using the integer error bound of
Section~\ref{sec:entropy}. Thus it remains to bound the conditional
entropy of $a$ in \eqref{eq:crosschain}. When $m=0$ it vanishes.

\subsection{Lists of five pairs with prescribed crosses}
A point with a large prediction error can occur in many exchanges.
For small products of word cells we use an entropy argument for
ordered lists. It is related to the use of missing edges in
induced matchings in \cite[Section~3.2]{AMS}. We need only one
direction of each cross.

\begin{lemma}\label{lem:five}
Let $\mathcal A,\mathcal B$ be finite sets and
$\mathcal E\subseteq\mathcal A\times\mathcal B$. Suppose $K'>0$
ordered lists of five pairs $(A_i',B_i')_{i=1}^5$ have all
$5K'$ listed pairs distinct, and in each list
$(A_i',B_j')\in\mathcal E$ for $i<j$. Then, writing
$P=|\mathcal A||\mathcal B|$, $w=\log(P/K')$ and
$r'=\log(P/|\mathcal E|)$, we have
\begin{equation}\label{eq:five}
                         14r'\le \tfrac92\log P+21w .
\end{equation}
\end{lemma}

\begin{proof}
Choose a list uniformly. Write $s=\log|\mathcal A|$,
$t=\log|\mathcal B|$ and $l'=s+t$. Each pair has entropy $l'-w$,
so its entries have entropies at least $s-w$ and $t-w$.
For $i<j$, the cross has joint entropy at most $l'-r'$,
whence
\[
      \HH(A_i'\mid B_j')\le s-r'+w,\qquad
      \HH(B_j'\mid A_i')\le t-r'+w .
\]
For $i<j<k'$ this gives
\begin{align*}
 \HH(A_i',A_j')&\ge\HH(A_j',B_j')-\HH(B_j'\mid A_i')
                                                   \ge s+r'-2w,\\
 \HH(A_i',A_j',B_{k'}')&\le t+2(s-r'+w).
\end{align*}
Put $E'=l'-3r'+4w$. It follows that
$\HH(B_{k'}'\mid A_i',A_j')\le E'$ and
$\HH(A_i',A_j')\le s+r'+E'$. Reversing the order and interchanging
the sides gives $\HH(A_i'\mid B_j',B_{k'}')\le E'$. Thus
\begin{align*}
 l'-w&=\HH(A_3',B_3')\\
 &\le \HH(A_1',A_2')+\sum_{k'=3}^5\HH(B_{k'}'\mid A_1',A_2')
                              +\HH(A_3'\mid B_4',B_5')\\
 &\le s+r'+5E'.
\end{align*}
The same estimate holds with $t$ in place of $s$. Taking the
average and substituting for $E'$ proves \eqref{eq:five}.
\end{proof}

\subsection{The two counts at a fixed scale}
Assume $m>0$ and $2m-j\le8$. We show that at every large
dyadic scale $R$ we can remove a set of probability $O(R^{-c'})$
for some $c'>0$. In each pair of cubes of side $R$, a bounded
number of smaller cubes will then contain all remaining possibilities
for $a$ at fixed marks and words.
Lemma~\ref{lem:five} will apply to products of size at most
$R^\theta$, and a count using the third word will apply above
that size. The two ranges overlap precisely as needed here.
Choose
\[
 6<\theta<56/9,\qquad c_0=j+\sum_i r_i ,
\]
and a sufficiently small $\eta>0$ so that
\begin{equation}\label{eq:eta}
 14(2-4\eta)>\tfrac92\theta+21\eta,\qquad
           2m-j-2+(c_0+5)\eta<\theta .
\end{equation}

At scale $R$ we remove nothing when $R>N_b$. All probability
estimates at this scale are unconditional and include the test
$R\le N_b$ in the event being bounded. For $R\le N_b$ we
partition the ranges of $a,a'$ separately into aligned cubes of
side $R$. Fix $\Xi$ and a pair of these cubes,
called a parent. Write $x'=(a,u_1)$, $y'=(a',u_2)$ and
$T_i=N_b^{r_i}$. The full domain $(x',y',u_3)$ in the parent
consists of $R^{2m}T_1T_2T_3$ equiprobable points.
On the first side retain only $x'$ for which
\begin{equation}\label{eq:tests}
 E_1(x')\le R^{\eta/(1+r_1+r_2)},\qquad
           \frac{\sum_{y'}E(x',y')^2}{R^m T_2}\le R^\eta ,
\end{equation}
summing over the full second side. Use the corresponding tests
on the second side, summing over the full first side.
The probability removed, averaged over $\Xi$ and parents, is
$O(R^{-c'})$ by the second moment bounds. Here and below $c'$
can decrease while remaining positive. At fixed first two words
the survivors form a product $\mathcal A\times\mathcal B$.
Discard products in which the mean of $E^2$ exceeds $R^\eta$,
at a further probability cost $O(R^{-\eta})$. We call two points
separated if their $a$ coordinates differ by at least $R^{1-\eta}$
in maximum norm.

\pa{Products of size at most $R^\theta$}
For $P=|\mathcal A||\mathcal B|>0$ let $\mathcal E$ consist of
pairs with $E\ge c_*R^{1-\eta}/2$. Then
$|\mathcal E|\le CP R^{-2+3\eta}$.
Choose a maximal family of disjoint lists as in Lemma~\ref{lem:five},
requiring also that each list have a common label
\eqref{eq:crosslabel} and pairwise separated points.
If there were at least $P R^{-\eta}$ lists, then
$r'\ge(2-4\eta)\log R$ for large $R$ and $w\le\eta\log R$.
This contradicts \eqref{eq:five} by \eqref{eq:eta}. Remove
the listed pairs with all their $u_3$ extensions, a relative
cost of at most $5R^{-\eta}$.

At a given label, any $16$ mutually separated pairs would admit
an orientation of each edge toward a large-error cross by
\eqref{eq:large}. More precisely, direct the edge from one pair
to the other if the first entry of the former and the second
entry of the latter give a pair in $\mathcal E$, resolving
ties arbitrarily. A tournament on $2^{l-1}$ vertices contains
$l$ vertices ordered with every edge forward. This follows by
induction on the larger of the in- and out-neighborhoods of
one vertex. Taking $l=5$ contradicts maximality. Thus at most
$15$ balls of radius $R^{1-\eta}$ cover all the $a$ coordinates
at any one label, by a maximal separated selection.

\pa{Products of size greater than $R^\theta$}
In this range retain only full points whose actual decoder
error in grid units is at most $R^\eta$. This costs probability
$O(R^{-2\eta})$ overall. We now count separated pairs with
equal $D_0,U_0$ and all three words equal.

Fix a displacement $z$ with $\|z\|_\infty\ge R^{1-\eta}$.
Consider $x',\widetilde x'$ on the first side with parameters
$a,a+z$ and the same first word, and $y',\widetilde y'$ on
the second side with parameters $a',a'+z$ and the same second
word. Here the individual entries need only pass the respective
tests \eqref{eq:tests}. Write
\[
  U=Bz+\widetilde u_1-u_1,\qquad V=-Bz+\widetilde u_2-u_2 .
\]
We claim that at most
\begin{equation}\label{eq:shiftcount}
                         C R^{m-2+4\eta}T_1
\end{equation}
first entries $x'$ can occur with some choices of the other
three entries for which $\|U-V\|\ge c_*R^{1-\eta}$. This separation
holds in particular for the full pairs being counted, by
\eqref{eq:lowerdiff}.

For fixed $y',\widetilde y'$ the crosses
$(\widetilde x',y')$ and $(x',\widetilde y')$ have the same
two words and sum. Their true values in \eqref{eq:predict}
differ by $U-V$. Even for a fixed positive multiple of the
claimed separation, one error must be at least a constant times
$R^{1-\eta}$. The two column tests on the second side bound the
number of such $\widetilde x'$ or $x'$ by
$O(R^{m-2+3\eta}T_1)$. At fixed $\widetilde x'$ we know $a$
and the first word, so \eqref{eq:tests} leaves $O(R^\eta)$
choices for $u_1$. Indeed $u_1$ lies within
$R^{\eta/(1+r_1+r_2)}$ of a fixed prediction in its integer
coordinates. To account for all possible second entries we
choose a minimizing and a maximizing pair for each coordinate
of $V$ among second-side pairs passing their tests with the
specified displacement and equal second words. If any pair witnesses separation, one
of these finitely many extrema does so up to a fixed norm factor.
The comparison of the crosses requires no equality of marks at
the extrema. This proves \eqref{eq:shiftcount}.

For each third word $w$ write $c_w$ for the number of entries
$(a+a',u_3)$ in the parent sum range giving $w$. We have
$\sum_w c_w\le C R^m T_3$. Fix two such entries. Since $D_0$
is unchanged, $z$ is half the difference of their sums.
For a separated pair, \eqref{eq:shiftcount} bounds the number
of $x'$. Then $a'$ is fixed by the first sum and there are at
most $T_2$ possibilities for $u_2$. The two other private
coordinates $\widetilde u_1,\widetilde u_2$ have together
$O(R^\eta)$ choices by \eqref{eq:tests}. The number of ordered
separated pairs at $w$ with equal words and marks is therefore
at most
\begin{equation}\label{eq:fullpairs}
                  C c_w^2 R^{m-2+5\eta}T_1T_2 .
\end{equation}

At this $w$ group the points by their first two words and the
two marks $D_0,U_0$. The number of groups is at most
\begin{equation}\label{eq:groups}
              C R^{2m-\theta}T_1T_2\, R^{m-j+c_0\eta}.
\end{equation}
Indeed the disjoint products each use more than $R^\theta$
pairs. At fixed words the target is within $R^\eta$ of the
decoder output. Projection modulo $P_{\mathrm s}$ restricts
$j$ independent linear coordinates of $D_0$ to this accuracy
up to a constant. By an invertible minor there are at most
$O(R^{m-j+j\eta})$ choices for $D_0$ in its range. For each
choice there are at most $O(R^{\eta\sum_i r_i})$ possibilities
for $U_0$ by the lattice property.

In a group of size $v$ with $f'$ ordered separated pairs, a ball
of radius $R^{1-\eta}$ about one of its $a$ coordinates covers
all but at most $f'/v\le\sqrt{f'}$ points, by averaging over
the center. Discard the uncovered points. By Cauchy--Schwarz,
\eqref{eq:fullpairs} and \eqref{eq:groups}, the loss at $w$ is
at most
\[
              C c_w T_1T_2 R^{(4m-j-\theta-2+(c_0+5)\eta)/2}.
\]
Summing in $w$ and dividing by $R^{2m}T_1T_2T_3$ gives a negative
power of $R$ by \eqref{eq:eta}. This proves the claimed per-scale
estimate in both ranges.

\subsection{Conditional entropy across the scales}
It remains to count the possible readings of a sample that
survives above a given scale. We fix a threshold beyond which
the preceding estimates hold and break ties on finite sets in
a fixed order to ensure measurability. For a sampled point let $J_*$ be
the largest $\log R$ above the threshold at which it was removed,
or zero if there is none. Summing the probability bounds over
dyadic scales gives an exponential tail for $J_*$, and hence
$\E J_*+\HH(J_*)=O(1)$.

Given $\Xi,D_0,U_0,M,J_*$, we start with the full pair of cubes
of side $N_b$. At a current side $R$ above the threshold with
$\log R>J_*$, all candidates have survived this scale. In each
parent the first two words specify one product. For a small
product the marks specify the label \eqref{eq:crosslabel}, and
for a large one the marks and words specify the group used in
\eqref{eq:groups}. Thus the $a$ coordinates lie in at most
$15$ balls of radius $R^{1-\eta}$. The same knowledge determines $a'=a-D_0$ from
$a$. Thus only a bounded number of pairs of dyadic cubes of side
$2^{\lceil(1-\eta)\log R\rceil}$ need be followed per parent.
Taking the fixed threshold sufficiently large, there are
$O(\log(2+\log N_b))$ generations. Each terminal cube costs
$O(1+J_*)$ bits to specify $a$ within it. The resulting conditional
entropy bound is
\[
       \HH(a\mid\Xi,D_0,U_0,M)=O(\log(2+b)).
\]
Adding the private prediction costs and using \eqref{eq:crosschain}
proves the inner lower bound on the sum up to $O(\log(2+b))$.
Applying the nine other inequalities and \eqref{eq:price}
completes Theorem~\ref{th:threshold}(2).

\section{Joint coding and the dependence on prices}\label{sec:separation}

We now construct mean squared error codes that improve on the
inner total in large dimension, including at the harmonic coefficient.
Throughout this section there is a rational exception.
The number of scalar summands $r$ available for the construction
can greatly exceed the number $h$ accounting for the gap between
the two polyhedra. We use all $r$ summands at fine precision.
This will also show that no uniform bound on algebraic complexity
is possible for the price functions.

\subsection{Moving digits between scalar coordinates}
Write $\lambda=v/u$ with coprime integers $u>0,v$ and use
the rescaled scalar target $ux'+vy'$. A bounded version of
the coding problem has readings $a_1,a_2,a_3\in[-1,1]^r$,
demand $ua_1+va_2$ and discrepancy $a_1+a_2-a_3$ available
at the decoder. We use this version only on digits whose
discrepancy the original decoder can calculate.

\begin{lemma}\label{lem:pack}
Suppose that for every law on these bounded readings, deterministic
mean squared error codes are available at all large precisions
$B'$ with separate lengths at most
$r L_i B'+o(B')$ and root mean squared error $O(2^{-B'})$,
uniformly over the laws. The codes may depend on the law.
Then for each $p\ge0$ the original model admits an all-precision
budget $a\in\cR$ satisfying
\begin{equation}\label{eq:pack}
 p\cdot a\le C_{\inn}(p)-
            h\left(\textstyle\sum_i p_i-\max_i p_i-\sum_i p_iL_i\right).
\end{equation}
\end{lemma}

\begin{proof}
Split off the $r$ scalar summands of Proposition~\ref{prop:factor},
with readings $x',y',x'+y'$. Putting back $s'=r-h$ summands
gives the remainder with polyhedron $\cP'$ in
Corollary~\ref{cor:split}. We use $s'$ positions of coarse
digits to fill these $s'$ summands, and $h$ positions of fine
digits for the bounded code.

Fix an integer $D'>|u|+|v|+1$ and take a large integer radix $M'$
coprime to $D'$. For each scalar entry $w$ transmit $\lfloor w\rfloor$
and the residues $\lfloor (M')^j w\rfloor\bmod D'$ for
$1\le j\le s'$, at bounded expected cost. Thus the decoder knows
all the carries
\[
 c_{ij}=\lfloor(M')^j(x'_i+y'_i)\rfloor
          -\lfloor(M')^jx'_i\rfloor-\lfloor(M')^jy'_i\rfloor
               \in\{0,1\}\qquad(0\le j\le s')
\]
and all digits
$d_j(w)=\lfloor(M')^j w\rfloor-M'\lfloor(M')^{j-1}w\rfloor$
modulo $D'$.

For each $j=1,\ldots,s'$ we put the $j$th digits of the $r$
coordinates into one number
\[
    V_j(x')=\sum_{i=1}^r(M')^{-i}d_j(x'_i),
\]
and likewise at the other two sensors. The decoder knows
\[
  V_j(x'+y')-V_j(x')-V_j(y')
       =\sum_{i=1}^r (M')^{-i}(c_{ij}-M' c_{i,j-1}).
\]
We give these triples together with the unsplit readings to the
remainder code at scale $C(M')^r$, with a fixed minimum-price
budget of $\cP'$. The real rank construction
applies on this remainder, since no point is strictly dominant.
For the $j$th triple, subtracting the known difference from
the third reading alone would restore the support and leave
the packed demand unchanged. This changes the sum in $P$ of
\eqref{eq:graph} by a vector known at the decoder. Hence the
decoder can use \eqref{eq:separate}--\eqref{eq:prefix} on the
shifted inputs, since two tuples with the same shifts and words
have supported difference.
The expected lengths still obey \eqref{eq:prefix}, by bounded
first moments and the use of the actual marginal laws in the
covering step.

For sufficiently large fixed $C$ this recovers
$uV_j(x')+vV_j(y')$ exactly since it belongs to $(M')^{-r}\Z$.
Multiplying by $(M')^r$ gives the last digit combination
$ud_j(x'_r)+vd_j(y'_r)$ modulo $M'$. Its residue modulo $D'$
is already known. The possible interval has width less than
$M'D'$, so the combination is unique by coprimality.
We subtract it and divide by $M'$ to recover the previous
combination, continuing down to $i=1$. Together with the floors
sent initially, this recovers
$u\lfloor(M')^{s'}x'\rfloor+v\lfloor(M')^{s'}y'\rfloor$,
also when $s'=0$.

Finally the fractional parts at scale $(M')^{s'}$ have
discrepancy $(c_{i,s'})_i$. Apply the bounded code at
$B'=h\log M'$ and rescale by $(M')^{-s'}$. The total root
mean squared error is $O((M')^{-r})$, including the unsplit
target. The reports concatenate in prefix order. Dividing
lengths by $r\log M'$, the budget is the fixed remainder budget
plus $(h L_i)_i$. The scalar inner price per copy in
\eqref{eq:split} is $\sum_i p_i-\max_i p_i$. This proves
\eqref{eq:pack}, taking at every precision the next admissible
$M'$ with $r\log M'\ge b+C'$ for a fixed sufficiently large
$C'$. Its excess in precision is bounded since gaps between
admissible radices are bounded.
\end{proof}

\subsection{Real projections of finite alphabets}
The proof of \cite[Theorem~14.1, pp.~114--115]{Singular} uses
the coding criterion of \cite[Theorem~14.3]{Singular} with a
parity test on digits in base $2^{16}$ and a ternary sum.
Here we project finite sets of strings by a common real matrix
and use a ternary measurement when the projected sum leaves
an ambiguity. We bound each of the three rates for every input
law in the bounded problem of Lemma~\ref{lem:pack}. The parameter
$n$ indexes digits of one sample.

Take three fixed finite sets of distinct integers and independent
letters $w_i$ in them with positive rational probabilities on their
supports. Set
\begin{equation}\label{eq:letters2}
       S=w_1+w_2-w_3,\qquad T'=uw_1+vw_2,\qquad H_i'=\HH(w_i).
\end{equation}
For each sensor use either all strings of length $n$ of the
prescribed empirical distribution, or, for uniform probabilities,
the full product. Denote these sets by $\mathcal W_i$. We take
$n$ through multiples of the denominators.
Then $\log|\mathcal W_i|=n H_i'+O(\log n)$ by the multinomial
formula. Uniform strings in these sets have the distribution of
independent letters conditioned on the specified counts when
imposed. This conditioning costs only a polynomial factor in
probability, by Stirling's bounds.

In the applications either $T'$ is determined by $S$, or we
recover an auxiliary $D'$ taking three consecutive integer values
such that $S,D'$ determine $T'$. In the latter case $D'$ is a
sum or difference of two local integer functions. Each of the
two corresponding sensors sends a linear measurement of its
function string modulo three. The matrix is common to both,
so its product with the desired string is known. This use of
a common linear code for a function is related to the modulo-two
construction of K\"orner and Marton \cite{KM}.

\begin{lemma}\label{lem:score}
Choose $g>\max_i H_i'$, and a rate $R>0$ for each of the two
measurements if used. Otherwise take $R=0$. Write $R_i'$ for
the measurement rate paid at sensor $i$, zero if unused.
For $0<\beta\le1$ let
\[
  L_S(\beta)=\beta^{-1}\log\E\,\Prb(S)^{-\beta},\qquad
  L_D(\beta)=\beta^{-1}\log\E\,\Prb(D'\mid S)^{-\beta},
\]
where each mass is evaluated at the sampled letters. If
\begin{equation}\label{eq:exponents}
 \beta_1(g-L_S(\beta_1))>2g/r,\qquad
              \beta_2(R-L_D(\beta_2))>2g/r
\end{equation}
for some $0<\beta_1,\beta_2\le1$, omitting the second test when
unused, the hypothesis of Lemma~\ref{lem:pack} holds with
\begin{equation}\label{eq:letterrates}
                 L_i=1-(H_i'-R_i')/g .
\end{equation}
In each expectation one may multiply the integrand by any
positive function of the letters whose product over the $n$
positions is one on the chosen sets.
\end{lemma}

\begin{proof}
We first choose random translations, then analyze the probability
of decoding the needed integer combination. All randomness will
be fixed at design time.

\pa{Step 1. The translation lists}
Set $N_*=\lceil 2^{ng/r}\rceil$. Choose a real $r$ by $n$ matrix
$G_*$ with independent entries uniform on
$[-N_*/n^3,N_*/n^3]$. For any nonzero integer vector $z$ and
fixed $C$,
\begin{equation}\label{eq:probmat}
      \Prb\{\|G_*z\|_\infty\le C\}\le n^{O(1)}2^{-ng}
\end{equation}
by conditioning on all but one column. For a string $w_i^n$
use its rounded offset $[G_*w_i^n]$ in $[-N_*,N_*]^r$, for all
large $n$. The expected number of pairs colliding at a sensor
is $o(|\mathcal W_i|)$ by \eqref{eq:probmat} since $g>H_i'$.
With probability tending to one all rounded images therefore
have size $M_i'\ge|\mathcal W_i|/2$. Keep one representative
per image point.

Conditional on such a matrix take independent lists at the sensors
of $\lceil n^2(4N_*+1)^r/M_i'\rceil$ independent uniform integer
translations in $[-2N_*,2N_*]^r$. The sensor sends the index of
the first translation $A_i'$ with
\[
                 \lfloor N_*a_i\rfloor=A_i'+[G_*w_i^n].
\]
The index costs $n(g-H_i')+O(\log n)$ bits in fixed width,
where $r$ is fixed as $n$ increases.
A specified grid point is missed with probability at most
$\exp(-n^2)$, so complete coverage at all sensors has probability
tending to one by a union bound over the grid.

For fixed readings and matrix the offset at the first hit,
conditional on a hit, is uniform on the image. Thus on the large
image event, counting only three hits, the subprobability of
any triple of representative strings is bounded by eight times
the product of the uniform probabilities on $\mathcal W_i$.
This comparison is made before conditioning on complete coverage.
It allows us to bound the mean failure probability using independent
uniform strings and an independent projection matrix.

\pa{Step 2. Decoding the sums}
Rounding to nearest integers in $[\,\cdot\,]$ and taking the
floors of the scaled readings imply
\[
     y_*=N_*(a_1+a_2-a_3)-(A_1'+A_2'-A_3'),\qquad
                         \|y_*-G_*S^n\|_\infty\le5 .
\]
Among possible strings passing this test choose one of highest
product mass for the letter $S$, resolving ties by a fixed order.
For fixed $S^n$, a rival of mass at least its mass must be one
of at most
$\prod_{j=1}^n\Prb(S_j)^{-1}$ strings. For a different string
$S^{\prime n}$ to pass requires
$\|G_*(S^n-S^{\prime n})\|_\infty\le10$. This necessary condition
depends only on the strings and the matrix. Use the union bound
with \eqref{eq:probmat}, capped at one, and then
$\min(1,x)\le x^{\beta_1}$. Averaging over strings as justified
in Step 1 gives the failure bound
\[
                         n^{O(1)}2^{-n\beta_1(g-L_S(\beta_1))}.
\]
In passing from prescribed counts to the independent letter
expectation we may insert the indicated multiplicative weight,
since it has product one before removing the count constraint.

When needed, use $\lceil nR/\log 3\rceil$ independent uniform
rows over $\F_3$ for the two measurements, independently of the
other design choices. With $S^n$ correct, maximize the product
conditional mass for $D'$ subject to the measured residue.
Distinct feasible strings differ modulo three, so a given false
string passes with probability at most $2^{-nR}$. Testing rivals
at the true $S^n$ without conditioning on first-stage success
gives the same calculation with bound
$n^{O(1)}2^{-n\beta_2(R-L_D(\beta_2))}$. Each measurement costs
$nR+O(1)$ bits. Both reports and translations use nonempty
fixed-length words, padding if necessary.

Correct recovery gives the estimate
$(uA_1'+vA_2'+G_*T^{\prime n})/N_*$ to error $O(N_*^{-1})$.
We clip the estimate to the bounded target box. The probability estimates and
\eqref{eq:exponents} bound the mean squared error on the event
of large images and complete coverage by $O(N_*^{-2})$ after
averaging over designs. This event has probability tending to
one, so some fixed design has that error bound for the given
input law. The constants are uniform in the law. Choosing the
next admissible $n$ with $\log N_*\ge B'$ gives
$\log N_*=B'+O(1)$ and the rates \eqref{eq:letterrates}.
\end{proof}

\subsection{Savings with one cheap sensor}
We return to the prices $p_i=z$, $p_j=p_l=1$ of
\eqref{eq:flat}. The distinction between $t=0$ and $t>0$
in \eqref{eq:depth} has operational consequences.

\begin{theorem}\label{th:cheap}
Fix a rational noncoordinate coefficient and an order with $t>0$.
For each fixed $0<z\le1$ there are $\delta_z>0$ and $r_z<\infty$
such that every exceptional system at that coefficient with
$r\ge r_z$ has an all-precision mean squared error budget $a$
with
\[
                    p(z)\cdot a\le C_{\inn}(p(z))-h\delta_z .
\]
The constants can be chosen independently of the coefficient.
\end{theorem}

\begin{proof}
Use independent bits $B_1,B_2,B_3$ with probabilities of one
equal to $\rho$ at $i$ and $1-q$ at the other two sensors.
Take offset letters
\[
         (w_1,w_2,w_3)=(-vB_1,uB_2,(u-v)B_3).
\]
Then $S=\sum_l c_lB_l$ with $c=(-v,u,v-u)$, and
$T'=uv(B_2-B_1)$. The eight patterns have outputs zero twice
and $\pm c_l$ once each, counted with multiplicities.
The entropy lost by combining the two constant patterns is
\begin{equation}\label{eq:Jbits}
 J'=(a'+b')H_2(a'/(a'+b')),\qquad
       a'=(1-\rho)q^2,\quad b'=\rho(1-q)^2 ,
\end{equation}
where $H_2$ is binary entropy. Both constant patterns have
$T'=0$.

For a nonharmonic coefficient the three absolute coefficients
are distinct, so $S$ gives $T'$ and we put $A'=0$. For the
harmonic case take $\lambda=-1$ and $i=1$ by symmetry, as
$t>0$ excludes the distinguished sensor. Now $c=(1,1,-2)$.
The ambiguity at $S=\pm1$ can be resolved by the two measurements
at sensors $1,2$ of Lemma~\ref{lem:score} for $D'=B_1-B_2$.
Writing $m'=(1-\rho)(1-q)+\rho q$, its conditional entropy is
\[
                  A'=\HH(D'\mid S)=m'H_2(\rho q/m').
\]
Indeed the ambiguity occurs when $B_1\ne B_2$, and the sign of
$S$ in this case specifies $B_3$. In both cases
$\HH(S)=\sum_l H_l'-J'-A'$.

Conditioning on all letters but one shows
$\HH(S)\ge\max_l H_l'$. By differentiation at zero the two
moment expressions in Lemma~\ref{lem:score} tend to
$\HH(S)$ and $A'$ as their arguments decrease to zero.
Thus for any fixed $g>\HH(S)$ and, if needed, $R>A'$, the
code works for all sufficiently large $r$. Taking $g,R$ down
to their respective thresholds, the saving per $h$ in
\eqref{eq:pack} tends to
\begin{equation}\label{eq:margin}
                \frac{J'-(1-z)H_2(\rho)-z A'}{\HH(S)} .
\end{equation}
Here the two measurements when used have combined price $1+z$.

Take $\rho=2^{-l'}$, $q=1/l'$ for a large positive integer $l'$.
Then
\[
 H_2(\rho)\sim \rho l',\qquad J'\sim\rho l',\qquad
                             A'=o(\rho l').
\]
These follow directly from $H_2(x)=x\log(1/x)+O(x)$ at zero
and $b'/a'\to0$ in \eqref{eq:Jbits}. The numerator in
\eqref{eq:margin} is therefore asymptotic to $z\rho l'$.
For fixed $z$ choose $l'$ and then $g,R$ with positive margin.
There are only the two coincidence patterns just considered.
The information densities in Lemma~\ref{lem:score} depend on
these patterns and the bit probabilities, so a common rank
threshold and positive margin suffice.
\end{proof}

Taking $z=1$ gives a strict saving for sufficiently large $r$.
For every fixed $0<z\le1/2$, the inner price can remain exact
at arbitrarily large splitting rank only for a harmonic coefficient
with the distinguished sensor cheapest. In that case it is exact
at every rank by \eqref{eq:cones}.

\subsection{An explicit rank bound for the harmonic coefficient}
Here is a finite choice for use in examples, without an optimization
of the rank threshold. At $\lambda=-1$ take
\[
    w_1=B_1,\quad w_2=-B_2,\quad w_3=-2W,\qquad
              S=B_1-B_2+2W,\quad D'=T'=B_1+B_2 .
\]
The two independent bits each have probability $p'=1/10$ of one.
Use the exact counts for both. The independent $W$ is uniform on
$0,\ldots,M'-1$ with $M'=16$, using the full product.
Write $e'=p'(1-p')$, $a'=1-2e'$. Use
\[
      \beta_1=1/2,\quad \beta_2=1/10,\quad
      z_1=1/2,\quad z_2=19/20,\quad g=4.718,\quad R=0.108.
\]
In the two moment bounds multiply by $z_i^{B_1+B_2-2p'}$ for
$i=1,2$, respectively. The two modified expectations are
\begin{equation}\label{eq:witness}
\begin{aligned}
 E_S={}&z_1^{-2p'}\bigg[
 ((1-p')^2+(p'z_1)^2)(M'/a')^{\beta_1}\\
 &\hspace{3em}+2e'z_1\left(
     \frac{(M'/e')^{\beta_1}}{M'}+
     \left(1-\frac1{M'}\right)(M'/(2e'))^{\beta_1}\right)\bigg],\\
 E_D={}&z_2^{-2p'}\big[
    (p'^2)^{1-\beta_2}(a')^{\beta_2} z_2^2
     +((1-p')^2)^{1-\beta_2}(a')^{\beta_2}+2e'z_2\big].
\end{aligned}
\end{equation}
In fact an even $S$ has mass $a'/M'$ and leaves two possibilities
for $D'$. An odd $S$ determines $D'$ and has mass $2e'/M'$
except at the two endpoints of mass $e'/M'$.
The inequalities needed are
\begin{equation}\label{eq:exactcert}
       E_S^{1000}<2^{2357},\qquad E_D^{10000}<2^{91},\qquad
                              4+2H_2(p')>4.937 .
\end{equation}
For a direct integer check replace each positive rational power
$x^{a/b'}$ in \eqref{eq:witness} by
$10^{-12}\min\{m'\in\Z_{\ge0}:(m')^{b'}\ge10^{12b'}x^a\}$
before testing the first two inequalities. The third is equivalent
to $(10^{10}/9^9)^{200}>2^{937}$. The supplied exact check
\texttt{tests/witness.py} also enumerates the one-letter masses.

Thus $L_S<4.714$, $L_D<0.091$ for the modified moments.
Both exponents in \eqref{eq:exponents} exceed $2g/6000$ and
$g+2R<4+2H_2(p')$. By \eqref{eq:letterrates},
$\sum_i L_i<2$. Consequently $r\ge6000$ is one explicit
sufficient condition for a strict saving at unit prices, proving
Theorem~\ref{th:threshold}(3). The saving divided by $h$ exceeds
$3/4718$ since $4.937-g-2R=0.003$.

\subsection{Equal bounds on the same observations}
The following two targets show why the decision at a harmonic
exception needs more data than the inequalities in
Table~\ref{tab:rows}. They even have the same target dimension.
Take $1\le H\le8$, $R\ge6000$, $L'=R-H$, and $n=H+2L'$.
Let $X,Y'$ be $n$-vectors and $A_1,A_2,A_3$ be $L'$-vectors.
Use a nonsingular centered joint Gaussian law, for instance
independent standard coordinates. Both problems have readings
\[
                    (X,A_1),\quad(Y',A_2),\quad(X+Y',A_3).
\]
Use blocks $0,-,+$ of sizes $H,L',L'$, and set
$\Gamma'=\diag(-I_H,-I_{L'},3I_{L'})$ and $T'=X+\Gamma'Y'$.
Compare the two demands
\begin{equation}\label{eq:twins}
 \begin{aligned}
    F_{\rm I}&=(T',A_1,A_2,A_3),\\
    F_{\rm II}&=(T',Y'_- -Y'_+,A_1-A_3,A_2-A_3).
 \end{aligned}
\end{equation}

For both, $k=n+3L'$ and the single and pair cut ranks are $L'$
and $n+2L'$. Indeed when one reading is zero the remaining free
nonprivate parameter is mapped injectively into $T'$, since
$\Gamma'$ and $I-\Gamma'$ are invertible. The private changes
at any two sensors are independent as target directions. Thus
$\tau=0$ and the $S_i$ have pairwise zero intersections.

We compute $C,J,A$ at $\lambda=-1$ by separating the nonprivate
and private target coordinates. In the nonprivate part the
coefficient relation for I is the graph of $\Gamma'$. For II
its pairs are
\[
                 ((z,0),(\Gamma'z,z_- -z_+)),\qquad z\in\R^n .
\]
This follows from the common scalar multipliers of a cycle map
in the proof of Theorem~\ref{th:simulation}. In either case
$J=0$ on this part. For I the three pair spaces are full and
$A$ has dimension $R$. For II a vector in $C$ has form $(z,0)$
and must satisfy
\[
          -z_- -z_+/3=0,\qquad z_-/2+z_+/2=0
\]
by the other two pair spaces, using $\Gamma'^{-1}$ and
$(I-\Gamma')^{-1}$, respectively. Hence $C=A$ on this part
and has dimension $H$.

In the private part $K=K_0$ and $J=0$ in both cases, since
the $S_i$ have pairwise zero intersections. For I both $C$ and $A$ are
zero here. For II all three pair spaces are the entire private
target of dimension $2L'$, and
$\cD=\{((w,0),(0,w),(-w,-w)):w\in\R^{L'}\}$ in private
target coordinates. Consequently $A=L_0$ on this part, of
dimension $L'$, by solving $(z,-z)\in K_0$.

In total both systems have $c=n$, $f=0$, $\mu=R$ and $h=H$.
For each $i$ the two incident pair spaces together span the full
target, so their intersection has dimension $n+L'$.
By the comparison of the two $211$ terms in the proof of
Corollary~\ref{cor:split}, writing $a_i'=a_i-L'$, the common
outer polyhedron is
\[
                    a_i'\ge0,\qquad a_i'+a_j'\ge n\quad(i\ne j).
\]
The common inner polyhedron adds only $\sum_i a_i'\ge2n-L'$.
For II we found $m_0=j_0=H$, so all four regions equal that
inner polyhedron by Theorem~\ref{th:threshold}(2). For I the
first two blocks split off $R$ scalar cycles and $r=R$, so
both mean squared error regions strictly contain it. The
uniform regions coincide for the two targets. In particular,
even with $H=1$ the mean squared error decision differs.

There is also strict subadditivity. In I take independent blocks,
separate the $H$ harmonic coordinates, and keep the other
coordinates together. The first system has exact inner cost by
the low-dimensional converse. The remainder has no exception
by Corollary~\ref{cor:split}. Their unit prices add to the inner
total in \eqref{eq:twins}, which the combined system strictly
improves. This explains why achievability on summands alone
does not determine the optimum.

\subsection{No bound on the algebraic degree of prices}
We finish the comparison of prices near $z=0$. By
\eqref{eq:flat} the normalized improvement tends to zero
faster than any power of $z$. By Theorem~\ref{th:cheap}, for
each fixed positive $z$ the same improvement stays positive
uniformly as $r$ increases. A compactness argument turns these
two facts into a restriction on any exact description of the prices.

\begin{theorem}\label{th:degree}
Fix a rational noncoordinate coefficient and an order with
$t>0$ in \eqref{eq:depth}. For a model with this exception,
let $C(z)$ denote any of the following costs at $p(z)$.
\begin{itemize}
\item the infimum of the linear price over $\cR$ or $\cR_{\seq}$,
\item $c^-(p(z))$ or $c^+(p(z))$.
\end{itemize}
For every integer $D\ge1$ there exists $r_D$ such that, whenever
$r\ge r_D$, none of these graphs on $0<z\le1$ satisfies any
nonzero real polynomial equation of total degree $\le D$.
The same holds for $L_b(p(z))/b$ at every sufficiently large
$b$ in each such model. These conclusions apply even with
$h=1$ fixed.
\end{theorem}

\begin{proof}
On this interval $C_{\inn}(p(z))$ is affine by \eqref{eq:price}.
Subtract $C(z)$ from it and divide by $h$, calling the result
$G(z)$. This invertible affine change of the two graph coordinates
preserves the degree question. All four choices satisfy, for
sufficiently small fixed $z>0$,
\begin{equation}\label{eq:twobounds}
               \delta_z\le G(z)\le \exp(-\gamma_0 z^{-1/t})
                         \qquad(r\ge r_z).
\end{equation}
Indeed the budget of Theorem~\ref{th:cheap} bounds all four costs
from above. The lower limiting price bounds them from below by the definitions.
Indeed $c^-(p(z))$ even equals the infimum over $\cR_{\seq}$.
Positivity of all prices bounds each normalized length on an
asymptotically minimizing sequence, and any convergent subsequence
realizes its limit as a budget. For the finite-precision function the same
bounds hold with $\delta_z/2$ and $\gamma_0/2$ for sufficiently
large $b$ at any fixed finite list of these prices.

Suppose graphs of degree at most $D$ in the stated sense exist
for arbitrarily large $r$. Choose a sequence $z_l\downarrow0$
in the indicated range. At step $n$ choose a counterexample
with $r\ge\max_{l\le n}r_{z_l}$, and in the finite-precision
case also take a violating precision large enough for the
relaxed bounds at the first $n$ points. This last choice is
possible under failure of eventual exclusion. Normalize the
coefficient vector of each polynomial to Euclidean norm one.
Pass to a subsequence on which the vectors converge and the
values of $G$ at every $z_l$ converge. The nonzero limiting
polynomial $P$ vanishes at $(z_l,y_l)$, with
\[
                  0<y_l\le\exp(-\gamma_0 z_l^{-1/t}/2).
\]
Remove all factors of the second variable. The resulting
polynomial $P_0'$ still vanishes at these points and
$P_0'(z,0)$ is a nonzero univariate polynomial. Yet
$|P_0'(z_l,0)|=O(y_l)$, impossible by its first nonzero
coefficient at zero.

For existence at fixed $h=1$ take $r$ copies of the specified
scalar cycle and $r-1$ copies at a different noncoordinate
coefficient, with separate demands. Then $c=2r-1$, $f=0$,
$\mu=r$ and the splitting rank is $r$ by
Proposition~\ref{prop:factor}.
\end{proof}

In particular no uniformly bounded number of affine functions
can give these prices by taking their minimum. Otherwise the
product of the corresponding affine equations would vanish
on each graph. More generally a description of the graph by a
Boolean combination of boundedly many polynomial sign tests of
bounded degree is impossible. After deleting identically zero
tests, at every point of the graph at least one test must vanish,
since the graph has empty interior. Again take the product.
The theorem concerns a family in increasing dimension. It does
not decide whether a particular fixed model has a polyhedral
region.

\section{Extremal systems with prescribed target data}\label{sec:extrema}

The examples in \eqref{eq:twins} leave a different classification
question. Among all systems with prescribed values of the rate
bounds, which ones suffice to attain the largest possible savings?
We give a finite set of representatives, even when the scalar
splitting rank $r$ is specified as well. The comparison is sharp
over a class of systems. It uses local simulation in one direction
and does not assert equality for each system in the class.

\subsection{Keeping the cut spaces and a flag}
We first fix a real noncoordinate coefficient $\lambda$ and
prescribe the following subspaces of the target.
\begin{equation}\label{eq:flag}
             S_i,\quad S_{ij},\quad J\subseteq A\subseteq C ,
        \qquad C=\bigcap_{i<j}S_{ij},\quad S_i+S_j\subseteq S_{ij}.
\end{equation}
Here $A$ is to be $Z_{[1:\lambda]}$. At an exception these data
specify every row of the two polyhedra, by the comparison of
$211$ terms in Corollary~\ref{cor:split}. They need not specify
the whole relation $K$.

Every admissible relation must contain
\begin{equation}\label{eq:minrel}
     K_{\min}=K_0+J^2+\{(z,\lambda z):z\in A\}.
\end{equation}
This space satisfies \eqref{eq:compatible}. Thus it suffices to
check that its common space and its $\lambda$ space are exactly
$J$ and $A$. Indeed a failure of either equality persists in
every enlargement, and if both hold Theorem~\ref{th:simulation}
realizes \eqref{eq:minrel}. When the check succeeds, this least
relation attains the smallest price limits for all prices at
once by Proposition~\ref{prop:compare}. With a common zero-target
scalar added, it also attains the largest regions of all four
kinds.

To prescribe $r$ as well, put
\begin{equation}\label{eq:VD}
 \begin{aligned}
 V&=C/J,& U&=A/J,& W&=C/A,& \pi&:V\to W,\\
 E_i'&=((S_i\cap C)+J)/J,& D_0'&=\textstyle\sum_i E_i',&
          v&=\dim U,& w&=\dim W .
 \end{aligned}
\end{equation}
Let $(l_1,l_2,l_3)=(-1/\lambda,0,1/(1-\lambda))$, which are
pairwise distinct.

\begin{proposition}\label{prop:flags}
Given the inclusions in \eqref{eq:flag}, these data occur if and
only if the prescriptions
\begin{equation}\label{eq:g0}
  g_0:D_0'\longrightarrow W,\qquad
                g_0|_{E_i'}=l_i\pi|_{E_i'}
\end{equation}
define one linear map and this map is injective on
$R_0=D_0'\cap U$. In this case the attainable splitting ranks
are all integers in
\begin{equation}\label{eq:rflags}
             \max(0,v-w)\le r\le v-\dim R_0 .
\end{equation}
\end{proposition}

\begin{proof}
The intersection $K_0\cap C^2$ equals
$\sum_i\iota_i(S_i\cap C)$. Indeed if $x_1+x_3,x_2+x_3\in C$
with $x_i\in S_i$ then $x_3\in S_{12}$ by subtraction of
$x_1$. Hence $x_3\in C$, and then both other vectors belong
to $C$. Work in $V^2$ with the image of $K\cap C^2$ modulo $J^2$.
Its $\lambda$ space must be $U$. Writing $d'=y-\lambda x$
for the differences of its pairs, we must have
\begin{equation}\label{eq:reducedrel}
 K'=\{(x,\lambda x+d'):d'\in D',\ \pi x=g(d')\}
\end{equation}
for a subspace $D'\le V$ and a linear $g:D'\to W$. Indeed
$\pi x$ is uniquely determined by $d'$ since the zero-difference
pairs have $x\in U$, and all translates by such pairs are allowed.
The three required inclusions for $S_i$ are precisely
$D'\supseteq D_0'$ and $g|_{D_0'}=g_0$.

There is no further common coefficient space exactly when
$U\cap\ker g=0$. A common vector in $V$ belongs to $U$, and for
$z\in U$ one only needs $(0,z)$ in addition to $(z,\lambda z)$
to realize both coordinate pairs. Equation~\eqref{eq:reducedrel}
contains $(0,z)$ exactly for $z\in\ker g$. Conversely, given
such an extension, take the inverse image of $K'$ in $C^2$
and add $K_0$. Its intersection with $C^2$ stays as prescribed,
and \eqref{eq:compatible} holds. This proves the test, taking
$D'=D_0'$ for the least relation.

In these coordinates $(D_\lambda\cap C)/J=D'$ by the computation of
$D_\lambda\cap C$ in Proposition~\ref{prop:factor}. Thus by
\eqref{eq:rdef},
\[
                            r=v-\dim(U\cap D').
\]
Since $g$ is injective on this intersection, \eqref{eq:rflags}
is necessary. Conversely extend $R_0$ to any space $R\le U$
of dimension $v-r$, and extend $g_0|_{R_0}$ to an injection
$R\to W$. Together with $g_0$ it defines a map on $D_0'+R$,
whose intersection with $U$ is $R$. This realizes every stated
rank.
\end{proof}

In particular, at a prescribed feasible rank one can always
decrease $K$ by using only $D_0'+(U\cap D')$ in
\eqref{eq:reducedrel}, restricting $g$, and adding only $K_0$
outside $C^2$. This leaves all the data in \eqref{eq:flag}
and $r$ unchanged. We use this reduction twice below.

\subsection{One representative for six integers}
Suppose that we prescribe just $\lambda$ at an exception and
the six integers $k,c,f,\mu,\tau,r$. These determine the two
total bounds. A single product of elementary systems suffices
for comparison at all prices.

\begin{theorem}\label{th:six}
The possible integer data are exactly those satisfying
\begin{equation}\label{eq:sixfeasible}
 0\le\tau\le f,\quad v=\mu-f,\quad h=2\mu-c-f,\quad
                  1\le h\le r\le v,\qquad c\le k .
\end{equation}
Among all systems with these data, the representative in
Table~\ref{tab:six} minimizes $c^-(p),c^+(p)$ at every price
for both error criteria. With one further scalar observed by
all three sensors and absent from the target it contains in
each of its four regions every corresponding region in the class.
\end{theorem}

\begin{table}[htb]
\caption{A representative at fixed $k,c,f,\mu,\tau,r$ and $\lambda$.}
\label{tab:six}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Readings & Target & Copies\\ \midrule
$x,y,x+y$ & $x+\lambda y$ & $r$\\
$X,Y',X+Y'$ in dimension two &
 $X+\left(\begin{smallmatrix}\lambda&1\\0&\lambda\end{smallmatrix}\right)Y'$
   & $v-r$\\
$(x,y),(z,w),(x+z,y+w)$ & $x+w$ & $f-\tau$\\
$x,y,z$ & $x+y+z$ & $\tau$\\
$(x,y),(x,z),(y,z)$ & $x+y+z$ & $r-h$\\
$x,x,x$ & $x$ & $k-c$\\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:six} every row uses its own free parameters and
different copies have separate targets. All parameters together
have any centered Gaussian law nonsingular on their full space.

\begin{proof}
Necessity follows from the flag inclusions and
Proposition~\ref{prop:factor}. In a given system replace each
$S_i$ by $P_0$ and each $S_{ij}$ by $C$. In $C^2$ keep the old
relation first, then restrict \eqref{eq:reducedrel} as above.
Here $D_0'=0$ so just an injection of a $(v-r)$-space in $U$
into $W$ remains. All the smaller spaces are contained in the
original ones and the six integers are preserved.

Choose bases for the injection and its image and use lifts
through the flag. A source direction $z$ and its image with
lift $x$ supply the coefficient pairs $(z,\lambda z)$ and
$(x,\lambda x+z)$. These give the two-dimensional row of
Table~\ref{tab:six}, which uses $v-r$ directions in $W$.
The unused directions of $U$ give $r$ scalar cycles.
The unused directions of $W$ number
$w-(v-r)=r-h$ and require only that all pair cuts be full
on each such line. The fifth row has this property and zero
coefficient relation. The $J$ part has full coefficient relation
$J^2$, with the three private spaces equal to $P_0$. This
gives the third and fourth rows. Outside $C$ only common
coordinates are needed. This construction also realizes every
choice in \eqref{eq:sixfeasible}. The comparisons follow from
Theorem~\ref{th:simulation} and Proposition~\ref{prop:compare},
using the inclusion into the original data.
\end{proof}

At unit prices this representative attains the largest possible
saving from the inner bound since it preserves the total. For
unequal prices it still minimizes the costs themselves, but the
replacement can change other rows of the polyhedra. We next keep
all the row values.

\subsection{A finite family preserving every row}
For a fixed coefficient we now give a list of small systems
whose direct sums suffice for sharp comparisons even when the
entire flag and the splitting rank are imposed. All constructions
use the representative in Theorem~\ref{th:simulation}, applied to
explicit target subspaces.

\begin{theorem}\label{th:catalogue}
At each fixed rational noncoordinate coefficient there is a list
of $41$ labelled constructions with target dimension at most
five each. They can all be realized on at most twenty input
dimensions each, with rational data. For any system with this
exception, some direct sum from the list has, up to an isomorphism
of targets, the same data \eqref{eq:flag}, the same $r$, and
a coefficient relation contained in the original one.

Consequently, if the values of all ten rows of both polyhedra
and the exceptional coefficient are fixed, the union over such
models of each operational region equals the union over the
finitely many qualifying sums, with one common zero-target scalar
added. The minima of either normalized price limit, for either
error criterion, are attained among the qualifying sums. One may
also prescribe any of $k,c,f,\mu,\tau,r$ in these conclusions.
\end{theorem}

Here a labelled construction specifies which sensors play each
role. We give the list and the proof together. We will use
Lemma~\ref{lem:triple} also for a triple of subspaces in an
ambient vector space. Its proof gives one-dimensional pieces
belonging to any specified subset of the three spaces, and
planes with three distinct lines. A complement to the span
gives the pieces belonging to none.

\begin{proof}
In Steps 1--3 we classify the data of \eqref{eq:flag}, with
relation \eqref{eq:minrel}. We use $31$ constructions for these data.
In Steps 4--5 ten further constructions account for the rank
constraint. We use $U,V,W$ in the sense of \eqref{eq:VD}
throughout this proof.

\pa{Step 1. Outside the common pair space}
We decompose $S_{12},S_{13},S_{23}$ by Lemma~\ref{lem:triple}.
Their common part is $C$. Modulo $C$ a single $S_i$ can occur
only in the intersection of the two incident pair spaces. Choose
a basis there adapted to its image and take lifts in $S_i$ on
that image. Changing any lift by an element of $C$ preserves
membership in the incident pair spaces. We thus obtain the following $11$ pieces outside $C$.
\begin{itemize}
\item one line in none of the pair spaces, and three choices
of a line in just one pair space,
\item a line in the two pair spaces incident to $i$, with
$S_i$ either zero or the whole line, giving six choices,
\item a plane with three different pair lines.
\end{itemize}
Unspecified single spaces vanish on each piece. We now work
inside $C$, so every pair space is full.

\pa{Step 2. The quotient by $J$}
With \eqref{eq:VD}--\eqref{eq:g0}, $E_i'\cap U=0$ because
$g_0$ vanishes on this intersection. Also $E_i'\cap E_j'=0$,
since the $l_i$ are distinct. Set $F_i'=\pi E_i'\le W$ and let
$e_i':F_i'\to E_i'$ be the inverse of the projection. On the
space of relations $\sum_i x_i=0$ with $x_i\in F_i'$ put
\[
                R(x)=\sum_i e_i'(x_i)\in U,\qquad
                          L(x)=\sum_i l_i x_i\in W .
\]
Then
\begin{equation}\label{eq:RL}
          \im R=R_0,\qquad g_0 R=L,\qquad \ker R=\ker L .
\end{equation}
Conversely the kernel identity gives precisely the consistency
and injectivity in \eqref{eq:g0}. For the same triple $F_i'$
and dimension of $U$, the lifts satisfying \eqref{eq:RL} are
equivalent. Indeed the common kernel determines an isomorphism
between the two images of $R$, which extends to an isomorphism
on $U$. Once the maps $R$ agree, differences in the lifts vanish
on relations and so are restrictions of a single map
$\sum F_i'\to U$. Extend this map to $W$ and use the corresponding
shear in $V= W\oplus U$, with a chosen splitting.

We may thus decompose the three $F_i'$ in $W$ and for each
piece supply exactly $\rank L$ independent directions of $U$.
These ranks add on a direct sum. The explicit possibilities
modulo $J$ are as follows.
\begin{itemize}
\item A line of $W$ used by none or by just one of the $F_i'$
requires no $U$ direction. This gives four choices.
\item A line used by exactly two of them requires one $U$
direction. For each of the three choices use the two lines
$(1,l_i)$ in coordinates $(w',u')$ with $U$ the second axis.
\item A plane of $W$ with three distinct lines requires one
$U$ direction. Its one relation has nonzero weighted sum since
the $l_i$ are distinct. In coordinates $(w_1',w_2',u')$ the
three lifted generators may be taken as $(1,0,0),(0,1,0),(1,1,1)$.
\item A common line of $W$ requires one $U$ direction.
Take all three lines $(1,l_i)$ in the plane with axes $W,U$.
The two-dimensional relation space in $W$ has weighted sum
of rank one.
\item Any remaining direction of $U$ gives a line with no
$E_i'$ and $W=0$.
\end{itemize}
The common line case has two possible lifts at the next step.
Counting those separately gives eleven choices in this step.

\pa{Step 3. Lifting through $J$}
Set $B_i'=S_i\cap C$, $J_i=S_i\cap J$ and $J_*=\sum_i J_i$.
By Lemma~\ref{lem:triple}, the triple of subspaces $J_i$ in $J$
uses the eight line choices (including an unused line) and the
plane with three distinct lines.
This supplies nine pieces. We must also determine how $B_i'$
lifts $E_i'$.

On the space of relations among the $E_i'$ the sum of the
lifts to $B_i'$ gives a well-defined linear map to $J/J_*$.
This space of relations is $\ker R$ in \eqref{eq:RL}.
It has one dimension per common line of $W$ and no others.
Its projection into each $E_i'$ is injective, since any two
of the $E_i'$ meet only at zero. Arbitrary basis changes among the
common lines act by the same changes on this relation space.
Together with basis changes on unused $J$ directions they put
the map into rank normal form. Thus on each common line either
there is no addition, or we attach one unused $J$ line.
In the latter case take the generators
\[
             (1,l_1,0),\quad(1,l_2,0),\quad(1,l_3,1)
\]
in coordinates $(w',u',z')$ with last axis in $J$.

For completeness, after this choice any discrepancies in the
relation sums in $J_*$ can be corrected by the three separate
lift choices in $J_i$. Indeed take a linear section of addition
onto $J_*$ and extend the three corrections from the injective
projections of the relation space. Any remaining differences
vanish on relations and can be removed by one shear from $V$
into $J$. This accounts for all the lifts. The count so far
is $11+11+9=31$. This includes arbitrary intersections of the
original $S_i$ in $J$.

\pa{Step 4. A subspace specifying the extension}
Use the reduction after Proposition~\ref{prop:flags}. Thus
$D'=D_0'+R'$ with $R'=D'\cap U$ and $\dim R'=v-r$.
Write $W_0=g_0 R_0$ and $Q'=W/W_0$. The complement to $R_0$
in $U$ in Step 2 consists of the unused $U$ lines, and $R'$
contains $R_0$. Changes of basis on these unused lines and
shears from them into $R_0$ preserve the $E_i'$. It follows
that the only additional datum up to these changes is
\begin{equation}\label{eq:markspace}
                 G=g(R')/W_0\le Q',\qquad
                 \dim G=v-r-\dim R_0 .
\end{equation}
Indeed we may choose the corresponding unused $U$ directions,
map them to any basis of $G$ modulo $W_0$, and change the lifts
by elements of $W_0$ using the shears. Each such change extends
to the flag since all $E_i'$ are in the other summands.

By \eqref{eq:RL}, $W_0$ contains every line piece of $W$ used
by at least two of the $F_i'$. In each plane of three different
lines it is the line spanned by the weighted sum of the one
relation, distinct from all three lines. For example with
directions $(1,0),(0,1),(1,1)$ this vector can be written
$(l_1-l_3,l_2-l_3)$. Thus
\begin{equation}\label{eq:markdecomp}
         Q'=Q_{\rm p}\oplus Q_1\oplus Q_2\oplus Q_3\oplus Q_{\rm o},
      \qquad \im(F_i'\to Q')=Q_{\rm p}\oplus Q_i .
\end{equation}
Here the five summands come respectively from the planes, the
three kinds of exclusive lines, and unused lines of $W$.

For reducing $G$ we can perform independent basis changes on
the five summands, shears from $Q_i$ into $Q_{\rm p}$, and
shears from $Q_{\rm o}$ into all the other summands. To see
that these changes lift to the original flag, use simultaneous
basis changes on the copies of a plane, and lift a shear out
of $Q_i$ through the line $F_i'$ in each receiving plane.
Shears out of the unused part of $W$ are unrestricted.
These maps preserve the triple in $W$ and act identically on
the common lines. They lift through $U$ by \eqref{eq:RL},
using the induced map on $R_0$ and correcting the lifts by
a shear as in Step 2. They intertwine $g_0$ by \eqref{eq:g0}.
They can be taken to act identically on the common-line pieces,
hence do not affect the attachments to $J$ in Step 3.

\pa{Step 5. The last ten constructions}
We first separate the projection of $G$ to $Q_{\rm o}$ by the
shears out of that space. We then split off the intersection with
$Q_{\rm p}$ by the shears from $\bigoplus_i Q_i$ into $Q_{\rm p}$.
More explicitly, the first operation subtracts the other
components of a linear section of the projection. The second
subtracts the $Q_{\rm p}$ component of a section over the
projection to $\bigoplus_i Q_i$. It remains to classify
$G'\le\bigoplus_i Q_i$ by independent changes in these three
spaces. This is the triple of kernels of the projections on
$G'$. An isomorphism on $G'$ matching the kernels induces
isomorphisms on the images that extend over the $Q_i$. The
three kernels have zero intersection. The three-subspace
decomposition therefore leaves seven labelled line choices
and one plane.

In all, the extra pieces in \eqref{eq:markspace} are
\begin{itemize}
\item a line in $Q_{\rm o}$, or a line in $Q_{\rm p}$,
\item one line with nonzero projections to any nonempty subset
of the three $Q_i$, with coefficients one on that subset,
\item a plane $z_1+z_2+z_3=0$ using one line in each $Q_i$.
\end{itemize}
For each piece we take the underlying blocks of Step 2 and
as many unused $U$ lines as the dimension of the indicated
subspace. We choose a basis of the subspace and lift it to $W$
within these blocks. For a plane contributing to $Q_{\rm p}$
we can use its first line, since that line meets $W_0$ only
at zero. By Step 4 the images of the new $U$ directions under
$g$ can be taken to be these particular lifts.
We lift them further to vectors $x\in C$ in the same blocks.
Changing an $x$ by a vector of $A$ only adds a pair already
in \eqref{eq:minrel}. For the corresponding unused directions
with representatives $z\in A$, we adjoin to \eqref{eq:minrel}
the pairs
\begin{equation}\label{eq:attachment}
                             (x,\lambda x+z).
\end{equation}
This is exactly the injection in \eqref{eq:reducedrel}. These
ten extra constructions have target dimension at most five,
the last one using three exclusive lines and two $U$ lines.
All choices in the list admit rational coordinates at rational
$\lambda$.

The direct sum thus obtained has the same flag and rank and
a relation contained in the given one after identifying targets.
Theorem~\ref{th:simulation} realizes each piece on at most
twenty dimensions. At an exception the $211$ terms use the
first branch, so the full row values are preserved. Apply
Proposition~\ref{prop:compare} and supply one common scalar for
the region comparison. Conversely each qualifying sum with that
scalar belongs to the prescribed class. There are only finitely
many sums up to multiplicities since each piece has positive
target dimension and the inner total bounds $k$ from above.
\end{proof}

\subsection{Finitely many minimal patterns for a strict saving}
We describe one consequence for classes in unbounded dimension.
It separates the finite rank calculations from an unresolved
operational question. Fix the rational coefficient, a price $p$,
and one error criterion. For the cost take either the lower or upper
normalized limit, or the infimum over the corresponding
all-precision or subsequence region.

For a piece in the proof of Theorem~\ref{th:catalogue} compute
$h'=2\dim Z_{[1:\lambda]}-c-f$ even if it is nonpositive.
The only piece with positive $h'$ is the unused $U$ line,
a scalar cycle with $h'=1$. Indeed inside $C$ this number is
$v-w$. Among the first $31$ pieces the only negative contributions
are a line of $W$ used at most once, or a plane of $W$ with
three distinct lines. Each contributes $-1$. Each additional
piece attaches no more $U$ directions than the number of such
negative pieces it uses. Group every piece with negative $h'$
with $-h'$ scalar cycles. This leaves $h>0$ ungrouped scalar
cycles and otherwise only systems with $h'=0$. We use $41$
multiplicities, one for the free scalar cycles and one for
each of the other constructions after this grouping.

\begin{corollary}\label{cor:patterns}
Fix a nonnegative real threshold $\Delta$. Among the integer
data consisting of $k,c,f,\mu,\tau,r$ and all row values of both
polyhedra, those admitting some system with a saving strictly
greater than $\Delta$ from $C_{\inn}(p)$ form a finite union
of sets
\begin{equation}\label{eq:semi}
                    b_0+\sum_{j=1}^{41}\Z_{\ge0}\,d_j' .
\end{equation}
Here double the row values to use integer coordinates. The
period vectors $d_j'$ are explicit contributions of the grouped
constructions. The proof does not compute all possible starting
vectors $b_0$.
\end{corollary}

\begin{proof}
At the fixed coefficient the data add on these products.
For the splitting rank this follows from \eqref{eq:rdef}.
For a grouped summand with $h'=0$, the specified slope attains
the half-dimension threshold and no point exceeds it by
\eqref{eq:majority}. The first $211$ branch applies here too.
The row values therefore add, using the same branch and the
same total formulas also for a free scalar cycle. Formula
\eqref{eq:price} gives additivity of the inner prices.

Use one common zero-target scalar on the whole product, with
independent nonsingular laws on the pieces. In any of the
interpretations, adjoining a grouped summand or a free scalar
cycle cannot reduce the saving. Indeed a code for the enlarged
product can concatenate the original reports and an inner code
of minimum price for the added summand. Only a fixed shift
in precision is required, which preserves each of the limits
and the two budget conventions. The original common scalar
remains available. Thus the set of multiplicity vectors with
first coordinate positive and saving greater than $\Delta$ is
upward closed.

An upward closed subset of $\Z_{\ge0}^{41}$ has finitely many
minimal elements. Otherwise an infinite sequence of different
minimal elements would contain an infinite coordinatewise
nondecreasing subsequence, by successively extracting such a
subsequence in each coordinate. For a sequence of nonnegative
integers we may take a constant subsequence if it is bounded
and a strictly increasing one otherwise. Every element dominates a
minimal one by descent in the sum of coordinates. Taking the
linear image of these finitely many translated orthants gives
\eqref{eq:semi}, and Theorem~\ref{th:catalogue} makes the
existence test exact over the prescribed class.
\end{proof}

At unit prices and threshold zero, absence of such a saving
for a budget region is exactly equality of that region with
$\cP_{\inn}$, since only the total can distinguish the two
bounds. If just the six integers are retained, Theorem~\ref{th:six}
gives the same finite-pattern conclusion using the six coordinates
$(h,r-h,v-r,f-\tau,\tau,k-c)$. In particular an increase of
$r-h$ adds a scalar cycle together with the fifth row of
Table~\ref{tab:six}. In either statement, finite generation
alone gives no algorithm for deciding the remaining individual
coding problems.

\section{Conclusions and remaining questions}\label{sec:discussion}

For a fixed Gaussian support and target, the comparison of
$A_\lambda/J$ with $C/J$ in \eqref{eq:intro} decides exactness
of the ten outer bounds. Even at an exception the attainable
part of each proper face of either the outer or the cut polyhedron
is its intersection with $\cP_{\inn}$. The remaining question is
which budgets in $\operatorname{int}(\cP_{\out})\sm\cP_{\inn}$
are attainable. Some are, as point $P$ in Figure~\ref{fig:slice}
shows. At the harmonic coefficients the almost sure error problem
is fully determined. For other exceptions even that requirement
permits gains from integer
digit sets. Weighted sums can have an exact answer at some
strictly balanced prices while the total cost remains undetermined.

The scalar example of Figure~\ref{fig:slice} gives a concrete
remaining problem. The arguments here yield
\[
 \frac53\le\liminf_{b\to\infty}\frac{L_b(\one)}b
          \le\limsup_{b\to\infty}\frac{L_b(\one)}b
          \le3-\log_{13}16 .
\]
Proposition~\ref{prop:three} gives the lower endpoint and
\eqref{eq:digits} gives the upper one. These estimates leave both the value and the existence of the
limit open. A bound on the number of pairs per label at
each sensor, such as \eqref{eq:sparse}, still leaves the issue
of realizing the three sets simultaneously with one decoder.

In mixed systems joint coding uses all $r$ split summands even
when $h=1$. The targets in \eqref{eq:twins} show that the cut
ranks and both polyhedra can agree while only one target admits
a saving over the inner total under mean squared error.
For the pure difference $X-Y$ with readings
$X,Y,X+Y$ and $(X,Y)$ nonsingular, Theorem~\ref{th:threshold}
places the first dimension with a strict gain between $9$ and
$6000$, inclusive. The upper endpoint comes from one choice of
alphabet and rates. The first dimension remains open.

In general a restriction to several scalar cycles need not
split off as a direct summand. Theorem~\ref{th:catalogue} reduces
a question about the best realization of given bounds to finite
products, but evaluating those products remains an operational
problem. The strict subadditivity example rules out evaluating
them by simply adding the costs of the pieces.

Two further questions concern the operational region itself.
Do the all-precision and subsequence definitions always agree?
Can changing the covariance on a fixed support change the
simultaneous budgets? Proposition~\ref{prop:compare} answers
the second question when a nonconstant common linear reading
is present. In general it compares only weighted costs, and
the convexity of the unrestricted region is unknown here.

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.


\end{document}